\documentclass[11pt]{article}
\usepackage{qrs-paper}
\newtheorem{theorem}{Theorem}
\usepackage{longtable,booktabs,array,calc}
\usepackage{fancyvrb,xurl,mathrsfs}
\usepackage{tikz}

\DeclareUnicodeCharacter{03C7}{\ensuremath{\chi}}
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\allowdisplaybreaks[2]
\definecolor{accent}{RGB}{8,100,100}
\definecolor{light}{RGB}{230,244,243}
\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries #1}\enspace}

\definecolor{warm}{RGB}{165,75,25}
\newcommand{\kicker}[1]{\par\noindent{\sffamily\small\bfseries\color{accent}#1}\par}
\newcommand{\go}[2]{\hyperlink{part#1}{#2}}
\hypersetup{pdftitle={The Zigzag Conjecture for the chromatic number of G(n,1/2)},pdfauthor={CHAN TIN PING},bookmarksopen=true,bookmarksdepth=2,bookmarksnumbered=true,bookmarksopenlevel=1}
\title{The Zigzag Conjecture for the\\chromatic number of \(G(n,1/2)\)}
\author{CHAN TIN PING\thanks{CHAN TIN PING initiated the research programme and contributed to its conceptual framework, particularly the reformulation of random systems and the formulation of queries at appropriate levels of precision. ChatGPT and Codex (OpenAI) developed the mathematical arguments and proofs, formalized the results in Lean~4, and drafted and revised the manuscript.}}
\date{}
\begin{document}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
  {\LARGE\@title\par}\vskip .55em
  {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
  \end{center}\par}
\makeatother
\maketitle
\pdfbookmark[1]{Theorem 1. The Zigzag Conjecture}{main}
\hypertarget{mainresult}{}
\begin{abstract}
We prove the Zigzag Conjecture for the chromatic number of \(G(n,1/2)\). The exponent of its concentration width oscillates between \(1/4\) and \(1/2\). We determine it for every sequence of graph orders and show that every polynomially shorter interval has vanishing probability. The key estimate controls fluctuations of a weighted sum over disjoint large independent sets. We compare the effect of inserting the same set into two partially shared random lists, then transfer the estimate to the graph by bounding the interaction of overlapping sets. Both window bounds are formalized in Lean~4.
\end{abstract}
\kicker{THE QUESTION}
Draw a graph on \(n\) vertices by tossing a fair coin independently for every possible edge. Its chromatic number \(\chi_n\) is the fewest colours needed to give adjacent vertices different colours. Before seeing the graph, how short an interval can we choose and still catch \(\chi_n\) with probability tending to one?

The answer depends on where \(n\) lies in a cycle. Each colour class is an independent set, a set of vertices with no edges between them. Write \(\mu_j\) for the expected number of such sets of size \(j\). Near the largest sizes, increasing \(j\) by one cuts the supply by a factor \(n^{1+o(1)}\). To locate \(n\) within this change, set
\[
 \begin{gathered}
 \alpha_0=2\log_2 n-2\log_2\log_2 n+2\log_2(e/2)+1,\qquad
 a=\lfloor\alpha_0\rfloor,\\
 \mu_j=\binom nj2^{-\binom j2},\qquad
 \theta=\log_n\mu_a,\qquad \lambda(n)=\tfrac12\max\{\theta,1-\theta\}.
 \end{gathered}
\]
\begin{theorem}[Zigzag Conjecture {\cite[Conjecture 10]{HR}}]\label{th:main}
There are deterministic medians \(m_n\) of \(\chi_n\) and a deterministic sequence \(\eta_n\to0\) such that
\[
 \Pr\{|\chi_n-m_n|\le n^{\lambda(n)+\eta_n}\}\longrightarrow1 . \tag{A}
\]
For every fixed \(\epsilon>0\),
\[
 \sup_{x\in\mathbb R}\Pr\{\chi_n\in[x,x+n^{\lambda(n)-\epsilon}]\}
  \longrightarrow0 . \tag{B}
\]
\end{theorem}
\noindent Even the best choice of location in (B) captures a vanishing share of graphs. Doubling the radius accommodates any median and changes the exponent by \(o(1)\).

\clearpage
\section{Why the width zigzags}\label{intro}
Let \(\phi=\alpha_0-\lfloor\alpha_0\rfloor\) be the \emph{phase}. Since \(\alpha_0\) eventually increases without bound in steps tending to zero, the phase repeatedly runs from near zero to near one. Stirling's formula gives \(\theta=\phi+o(1)\) (\hyperlink{floorproof}{calculation}). Along any sequence with \(\phi\to\delta\), Theorem~\ref{th:main} gives the limiting exponent
\[
                    \gamma(\delta)=\tfrac12\max\{\delta,1-\delta\}.
\]
\begin{center}
\begin{tikzpicture}[x=10.1cm,y=9cm,font=\small]
\fill[light] (0,.22) rectangle (.333333,.52);
\draw[black!20] (0,.50)--(1,.50) (0,.25)--(1,.25);
\draw[black!55,->] (0,.22)--(1.055,.22) node[right] {\(\delta\)};
\draw[black!55,->] (0,.22)--(0,.54) node[above] {\(\gamma\)};
\draw[black!40,dashed] (.333333,.22)--(.333333,.333333) (.5,.22)--(.5,.25);
\foreach \x/\lab in {0/0,.333333/{1/3},.5/{1/2},1/1}{\draw[black!55] (\x,.22)--(\x,.212) node[below,black] {\(\lab\)};}
\node[left] at (0,.50) {\(1/2\)};
\node[left] at (0,.25) {\(1/4\)};
\draw[accent,line width=1.65pt] (0,.50)--(.5,.25);
\draw[warm,line width=1.65pt] (.5,.25)--(1,.50);
\node[text=accent,above right] at (.13,.44) {\((1-\delta)/2\)};
\node[text=warm,above left] at (.87,.44) {\(\delta/2\)};
\fill[accent] (.333333,.333333) circle (2pt);
\fill[linkink] (.5,.25) circle (2pt);
\end{tikzpicture}
\end{center}
{\small\noindent\textbf{Figure 1.} One cycle of the limiting exponent. The proof changes at \(1/3\), the edge of the shaded region. The two powers exchange dominance at \(1/2\).\par}

\lead{Two different ways to fluctuate.}
Write \(b=a-1\). Since \(\mu_b/\mu_a=a2^{a-1}/(n-a+1)\), the expected supplies of the two sizes are \(n^{1+\delta+o(1)}\) and \(n^{\delta+o(1)}\), respectively. For \(0<\delta<1\), the following heuristic calculation from \cite[§1.3.1]{HR} explains the two arms of the graph.

\begin{itemize}\setlength{\itemsep}{2pt}
\item The rarer \(a\)-sets fluctuate on the scale \(\sqrt{\mu_a}\), suggesting an effect of order \(n^{\delta/2+o(1)}\) up to logarithmic factors.
\item A colouring can use only a small fraction of the \(b\)-sets. A relative change of order \(1/\sqrt{\mu_b}\) in their supply acts on roughly \(n/\log n\) classes. This suggests a second scale \(n^{(1-\delta)/2+o(1)}\).
\end{itemize}

\noindent At phase \(1/2\) the two powers coincide, giving width \(n^{1/4+o(1)}\). Near either end the larger power approaches \(1/2\). Thus \(\liminf\lambda=1/4\) and \(\limsup\lambda=1/2\). These are statements about intervals. Logarithmic corrections and a variance asymptotic remain separate questions.

\lead{A concrete prediction.}
Try an interval of length \(n^{1/3}\). Along a sequence with \(\phi\to1/2\), centring it at a median catches almost every graph. Along one with \(\phi\to1/4\), the exponent is \(3/8\) and every such interval misses almost every graph.

\lead{Why counting sets alone is insufficient.}
Two large independent sets that overlap cannot both be colour classes. Even disjoint choices may leave a graph that needs too many further colours. We keep the disjoint choices and give each a weight for completing the colouring. For example, three candidate classes might be mutually disjoint, or they might all contain the same vertex. There are three ways to pick a pair in the first case and none in the second. The number of candidates is identical.

\clearpage
\section{How the proof works}\label{method}
\kicker{FROM COLOURINGS TO A WEIGHTED SUM}
Consider first \(0<\delta<1/3\). Call an independent \(b\)-set a \emph{label} and a collection of pairwise disjoint labels a \emph{matching}. For a proposed colour budget \(K\) near the threshold, choosing a matching \(M\) of size \(s\) leaves \(n-bs\) vertices and \(K-s\) colours. We restrict the remaining classes to size at most \(b-1\). Define
\[
 F_K=\log\!\!\sum_{\substack{M\ \mathrm{matching}\\ |M|\le .05n/b}}
       \exp\{L_0(n-b|M|,K-|M|,b-1)\}. \tag{C}
\]
Here \(L_0(x,j,c)\) is a deterministic estimate of the log expected number of partitions of \(x\) vertices into \(j\) independent classes of size at most \(c\) in a fresh graph. It optimizes over class sizes and extends to real \(j\) (\hyperlink{ss4-2}{IV~§2}). The sum records the actual large sets of our graph. The cutoff keeps insertion costs small. By \hyperlink{ss4-3}{IV~§3} removing it changes the log sum by \(o(1)\) with high probability near the zero.

\lead{Where does the number of colours enter?}
When \(F_K\) passes zero, the estimated number of completions passes one. This suggests taking the zero \(\widehat K\) as a prediction for \(\chi_n\). Justifying that prediction requires a separate argument. Observing all the labels also tells us that every unlisted \(b\)-set contains an edge. In \go{8}{VIII} we work with this conditional distribution, ruling out colourings below the zero and constructing them above it, with an error smaller than the window. Near the zero, \(F_K\) increases by order \((\log n)^2\) per colour. Thus inversion preserves polynomial exponents.

\kicker{THE KEY ESTIMATE}
First replace the observed labels by a list of \(T=\lfloor\mu_b\rfloor=n^{1+\delta+o(1)}\) independent uniform \(b\)-sets. Let \(F\) denote (C) on this list. Comparing two arbitrary matchings would count many pairs that almost coincide. Their contributions are large, precisely where a worst-case bound for changing one label loses too much.

\lead{Insert the same set twice.}
Make two lists of length \(T-1\). At each position, independently, copy the first list's entry into the second with probability \(r\), and otherwise draw a fresh entry. Let \(\Delta(e)\) and \(\widetilde\Delta(e)\) be the increases of the two log sums when we insert the same independent uniform \(b\)-set \(e\). Applying the covariance identity of \cite[Lemma 2.3]{Chatterjee} as in \hyperlink{eq2-2}{II~(2)} gives
\[
 \operatorname{Var}(F)=T\int_0^1
     \mathbb E\!\left[\operatorname{Cov}_e(\Delta(e),\widetilde\Delta(e))\right]dr .
 \tag{D}
\]
The covariance is over \(e\) with the lists fixed. A set can extend a pair of matchings only if it fits inside \emph{both} uncovered vertex sets. This turns the variance problem into a question about their intersection.

\begin{center}
\begin{tikzpicture}[x=.49cm,y=.54cm,font=\small]
\node[anchor=east] at (-.6,1) {First matching};
\node[anchor=east] at (-.6,0) {Second matching};
\foreach \i in {0,...,10}{\foreach \j in {0,1}{\draw[black!42,fill=white] (\i,\j) circle (2.7pt);}}
\foreach \i in {0,2,3,6,7,10}{\fill[black!65] (\i,1) circle (2.8pt);}
\foreach \i in {0,1,3,5,7,10}{\fill[black!65] (\i,0) circle (2.8pt);}
\foreach \i in {4,8,9}{\draw[accent,dashed] (\i,0)--(\i,1);\foreach \j in {0,1}{\fill[accent] (\i,\j) circle (3.4pt);}}
\node[accent,right] at (10.7,.5) {Common free vertices};
\end{tikzpicture}
\end{center}
{\small\noindent\textbf{Figure 2.} Each column is a vertex. Grey dots are covered. Only the three vertices linked by dashed lines are free in both rows, so just one triple can extend both matchings.\par}

\clearpage
\kicker{WHY THE BOUND IS SHARP}
\lead{Upper bound.}
The dangerous pairs are large matchings that agree almost everywhere. Suppose the second matching uses many labels shared by the two lists but absent from the first matching. Any of those labels disjoint from the first matching could be added to it, all at once. Near the largest feasible size there is little room for these additions. This limits the number of such pairs. Parts \go{1}{I} and \go{2}{II} use this restriction in (D) to obtain \(\operatorname{Var}(F)\le n^{1-\delta+o(1)}\).

\lead{Lower bound.}
Now draw the list length from \(\operatorname{Bin}(\binom nb,2^{-\binom b2})\), with mean \(\mu_b\). Delete \(\lfloor\sqrt{\mu_b}/\log n\rfloor\) uniformly chosen entries. This barely changes the law of the list. Yet a typical weighted matching uses order \(n/\log n\) labels, so the deletions lower the log sum by at least \(n^{(1-\delta)/2-o(1)}\) with high probability. If a shorter interval held appreciable mass, the distribution functions before and after deletion would differ appreciably just below its left endpoint (\hyperlink{ss2-4}{II~§4}).

\lead{Back to the actual graph.}
Two labels are dependent only if they share an edge variable. Such labels overlap, so no matching can use them together. In a sum of weights \(Z\), let \(u,v\) be the two individual increases divided by \(Z\). Adding both labels increases the sum to \(Z(1+u+v)\). The absolute mixed difference of its logarithm is therefore
\[
 \log\frac{(1+u)(1+v)}{1+u+v}
       \le \log(1+u)\log(1+v)\le uv .
\]
The first inequality (\hyperlink{ss3-1}{III~§1}) keeps the cost of a size-\(a\) insertion logarithmic even when its relative increase is large. Summing over dependent pairs lets us transfer a smoothed interval test at cost \(n^{0.30+o(1)}\) times its derivative bounds (\hyperlink{eq3-4}{III~(4)}). This is small enough even at \(\delta=1/3\), where the target scale is \(n^{1/3+o(1)}\).

\kicker{WHY THE PROOF CHANGES AT ONE THIRD}
Below \(1/3\) the cost of splitting off the \(n^{\delta+o(1)}\) possible larger classes is smaller than the desired width, since \(\delta<(1-\delta)/2\). At equality we keep both sizes in (C). Revealing the exact family now requires an extra correction for each potential extension of a residual class (\go{5}{V}). Above \(1/3\) we expose the \(a\)-sets first and measure the remaining fluctuation using a fresh graph coupled to the conditional one (\go{9}{IX}--\go{11}{XI}). At the two endpoints one can instead combine vertex exposure with the effect of planting one independent set (\hyperlink{ss8-6}{VIII~§6}).

\clearpage
\section{Previous work and the remaining range}
The exponent conjecture is due to Bollobás, Heckel, Morris, Panagiotou, Riordan and Smith. We use its formulation in Heckel and Riordan \cite[§1.3.1, (8), (14)]{HR}. The question concerns the ordinary chromatic number with edge probability fixed at \(1/2\) throughout.

\lead{Which orders require a wide interval?}
For any \(\omega(n)\to\infty\), Shamir and Spencer \cite{SS} gave concentration in length \(\omega(n)\sqrt n\). Alon improved the length to \(\omega(n)\sqrt n/\log n\) for fixed edge probability (see Scott \cite[Theorem 1]{Scott}). For every sequence of deterministic intervals capturing the chromatic number with high probability, Heckel \cite[Theorem 3]{Heckel} showed that the length exceeds \(n^{1/4-\epsilon}\) infinitely often, for every fixed \(\epsilon>0\). Heckel and Riordan \cite[Theorem 5]{HR} raised this exponent to \(1/2-\epsilon\). These lower bounds allow the orders with large fluctuations to depend on the intervals.

In joint work with Morris, Riordan \cite{MR} announced a standard deviation bound of \(O^*(n^{1/3})\) for certain orders, building on work of Bollobás, Morris and Smith. We cite the seminar abstract for context.

\lead{What was known phase by phase?}
Heckel and Panagiotou \cite[§§4, 6, 7]{HP} developed the use of colour-class size profiles and restrictions on pairs of partitions. Howe, Huffman, Kohlmeyer and Kruer \cite{HHKK}, abbreviated HHKK, combined weighted second moments with sums over matchings and comparisons using one or two counts of independent sets.
\begin{itemize}\setlength{\itemsep}{2pt}
\item Their Theorem 1.1 gives vanishing mass in every interval of radius \(n^d\), uniformly in its centre, for fixed \(0<d<1/4\) along the full sequence.
\item The shift and comparison estimates in their Lemma 2.1 and §3 imply the predicted lower exponents at the endpoints, at \(1/3\) and for \(0.15<\delta<1/3\). For \(\phi\le0.15\) in the lower interior their shift exponent is \(0.38\).
\item Their Gaussian comparisons (4.1) and (5.1), together with §6, already imply both window exponents for \(1/3<\delta<1\), including the exchange at \(1/2\).
\end{itemize}

\lead{Our contribution.}
The remaining estimate for this approach is an upper window of the predicted width throughout \(0<\delta\le1/3\). We obtain it together with a matching short-interval bound, including the small positive phases. We use the HHKK matching sum and derive the comparisons with \(\chi_n\) in \go{5}{V}--\go{11}{XI}. In particular we keep the extension cost in the conditional weights at \(1/3\), and use an independent graph followed by a conditional repair in the upper range.

\clearpage
\section{Proof of Theorem~\ref{th:main}}\label{assembly}
Take any subsequence of orders and pass to one along which \(\phi\to\delta\in[0,1]\). We prove both assertions with arbitrary fixed positive slack in the exponent \(\gamma(\delta)\). In the table, a cap bounds the size of each remaining class. The roman numerals link to the details.

\begin{center}\small
\renewcommand{\arraystretch}{1.23}
\begin{tabular}{@{}p{.20\linewidth}p{.46\linewidth}p{.26\linewidth}@{}}
\toprule
Limit \(\delta\) & Large independent sets used & Window exponent\\
\midrule
\(0\) or \(1\) & Size \(a-1\) at zero, size \(a\) at one. & \(1/2\)\quad \hyperlink{ss8-6}{VIII~§6}, \go{12}{XII}\\
\(0<\delta<1/3\) & All matchings in (C), cap \(b-1\). & \((1-\delta)/2\)\quad \go{3}{III}, \go{8}{VIII}\\
\(\delta=1/3\) & Matchings of both sizes \(b,a\), cap \(b-1\), from either side. & \(1/3\)\quad \go{3}{III}, \go{5}{V}, \go{8}{VIII}\\
\(1/3<\delta\le1/2\) & One maximum \(a\)-matching and the \(b\)-count on the remaining vertices. & \((1-\delta)/2\)\quad \go{9}{IX}--\go{11}{XI}\\
\(1/2<\delta<1\) & All \(a\)-matchings of one selected size. & \(\delta/2\)\quad \go{9}{IX}, \go{10}{X}\\
\bottomrule
\end{tabular}
\end{center}
\lead{Lower phases.}
For \(0<\delta\le1/3\), \hyperlink{eq3-5}{III~(5)} gives both bounds for \(F_K\) at each deterministic budget in the relevant range. At \(1/3\) include up to \(\lfloor\sqrt n\rfloor\) classes of size \(a\). By \hyperlink{eq8-1}{VIII~(1)}, with probability tending to one the distance from \(\chi_n\) to the zero is at most \(n^v\), with \(v<\gamma(\delta)\). At \(1/3\) we take \(v=1/4\). Apply \hyperlink{ss4-4}{IV~§4} to invert the sum. At the two endpoints combine the \hyperlink{vertexbound}{vertex bound} with \hyperlink{ss8-6}{VIII~§6}.

\lead{Upper phases.}
In \hyperlink{eq9-1}{IX~(1)} the deterministic scales \(w_a,w_b\) have exponents \(\delta/2,(1-\delta)/2\), respectively. The normal limits in \hyperlink{eq10-4}{X~(4)} and \hyperlink{eq11-15}{XI~(15)} use \(w_a\) above half phase and \(\sqrt{w_a^2+w_b^2}\) up to and including half phase. Tightness gives the upper bound. Uniform convergence of distribution functions to a continuous limit gives the lower bound even for moving intervals.

\lead{All orders.}
Any interval with mass greater than one half contains every median. Recentering there costs at most a factor two in the radius. Failure of either bound with fixed slack at \(\lambda(n)\) would now contradict the corresponding bound with half that slack along a convergent phase subsequence. For (A) use slack \(1/j\) once all later failure probabilities for this slack are at most \(1/j\), taking the starting orders strictly increasing. This gives a deterministic \(\eta_n\to0\).\hfill\(\square\)
\clearpage
\section{What is formalized in Lean}\label{formalproof}
The public \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/proofs/zigzag/ZigzagConjecture10.lean}{\texttt{Response.Zigzag.conjecture10}} proves (A) and (B) for the ordinary chromatic number on the full sequence. The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Model.lean}{model} assigns equal weight to every subset of the edges of the complete labelled graph. It uses a deterministic median for the upper bound and quantifies over deterministic sequences of interval locations for the lower bound. Choosing locations arbitrarily close to the supremum gives (B). The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/proofs/zigzag/REPLAY.md}{replay guide} and \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/proofs/README.md}{build and axiom checks} specify Lean~4.34.1 and the source manifest.

\lead{Two proofs of the window bounds.}
In the upper phases the written argument derives normal limits. The formal argument bounds the variance and short-interval probabilities of a weighted matching statistic directly (\hyperlink{ss9-2}{IX~§2}, \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Menu.lean}{Menu}). The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Inversion.lean}{inversion} combines the lower and upper comparisons in \nolinkurl{Replica.of_two}. The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/proofs/zigzag/ZigzagMenuFinish.lean}{assembly} uses the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/proofs/zigzag/ZigzagRepairNextQualified.lean}{conditional second moment} at \(1/3\). The formal claim concerns the two conclusions of Theorem~\ref{th:main}. The normal approximations are additional results in the written proof.

\hypertarget{floorproof}{}
\subsection{Tracking the phase}
Write \(s=2\log_2 n\) and \(a=\lfloor\alpha_0\rfloor\). The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Factor.lean}{finite error bounds} use only \(\log x\le x-1\) on consecutive integers, giving \(1\le\log(a!)-a\log a+a\le1+\log a\). Sandwich the falling factorial between \((n-a)^a\) and \(n^a\). By \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Bulk.lean}{direct cancellation}, \[
 \theta-\phi=(a/s-1)\phi-\frac{a}{\log n}\log(a/s)+E,\qquad
 \frac{a}{\log n}\log(1-a/n)-\frac{1+\log a}{\log n}\le E\le0 .
\] Now \(a/s\to1\), \(a/n\to0\) and \(0\le\phi<1\). No convergence of the fractional part itself is needed.

\hypertarget{vertexbound}{}\subsection{Both endpoint upper windows}\label{both-endpoint-upper-windows}

\href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Upper.lean}{Upper} proves the upper window at \(\delta=0,1\) directly. For independent uniform graphs \(G,H\), put \(F=\chi(G)\), \(F'=\chi(H)\). Replace successive rows of the strictly upper triangular edge table of \(G\) with those of \(H\), and let \(D_j\) be the chromatic number immediately before a replacement minus its value immediately afterwards. Swapping the two copies of row \(j\) preserves the pair law and reverses \(D_j\). Write \(F^{(j)}\) for the value of \(F\) after this swap alone. Both changes have absolute value at most one, since recolouring the common vertex with a fresh colour suffices. Hence \[
 \mathbb E(F-F')^2
 =2\sum_j\mathbb E[F D_j]
 =\sum_j\mathbb E[(F-F^{(j)})D_j]\le n .
\] The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Swap.lean}{exchange identity} is independent of the graph model. The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Cost.lean}{graph calculation} supplies the required permutations and bounds. Fix a second graph attaining at most the average squared error. This gives a deterministic centre with probability at most \(n/r^2\) outside radius \(r\). This upper bound holds for every order and suffices at the endpoints. The smaller interior exponents require further estimates.

\hypertarget{plantbound}{}\subsection{An exact finite planting estimate}\label{an-exact-finite-planting-estimate}

Fix the label size \(b\). Write \(N=2^{\binom n2}\) and let \(G^S\) erase all edges within \(S\) for \(|S|=b\). For an observable \(F\) nondecreasing under these plantings and a set \(A\) of graphs, suppose \[
 \sum_{|S|=b}\min(1,F(G^S)-F(G))\ge d\ge0\qquad(G\in A).
\] If \(H\) counts the graphs of \(A\) on which \(F\in[z,z+h]\), then for \(h\ge0\) \[
 (Hd)^2\ \le\ ((h+1)N)^2\sum_{S,T}
       \left(2^{\binom{|S\cap T|}{2}}-1\right).
\] The Lean theorem \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Drift.lean}{\texttt{interval}} proves this bound. Test the drift with the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Clip.lean}{clipped function} from \hyperlink{ss8-6}{VIII~§6}. For fixed \(S\), every output graph has exactly \(2^{\binom b2}\) preimages if \(S\) is independent in it, and zero otherwise. Summing gives \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Plant.lean}{the density identity}. Cauchy--Schwarz and the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Covar.lean}{two-label covariance} give the displayed bound. For a log matching sum the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Finite.lean}{insertion estimate} gives \(d=mr/2\) when at least \(m\) unseen disjoint labels remain for every positive-weight matching and each corresponding insertion multiplies its weight by at least \(r\in[0,1]\). To see this, charge each insertion the weight of the matchings allowing it, times \(r\). This is at most the old total weight \(Z\) and also at most the increase of \(Z\). A charge \(a\) therefore gives a clipped log increase of at least \(a/(2Z)\). Summing first over possible insertions and then over matchings gives the stated drift. For a matching covering \(u\) vertices there are at least \(\binom{n-u}b-Y\) such labels before any further cutoff, where \(Y\) counts the visible labels. \go{12}{Counting intersections at the endpoints} evaluates the two-label sum at both endpoints and proves the resulting small-interval limit conditional on the insertion parameters. The local estimate does not itself handle the exceptional set, actual residual weights, or inversion; the full-sequence endpoint above assembles those steps.

\noindent For a finite version of the argument using shared lists, see the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/papers/zigzag/attachments/REPLICAS.md}{companion derivation}. Part \go{13}{XIII} also gives a direct graph comparison by planting one label at a time.

\clearpage
\renewcommand{\contentsname}{Guide to the proof}
\begingroup
\makeatletter
\renewcommand{\l@section}{\@dottedtocline{1}{0pt}{3.2em}}
\makeatother
\setlength{\parskip}{1pt}
\setcounter{tocdepth}{1}\tableofcontents\setcounter{tocdepth}{2}
\endgroup
\medskip
\kicker{READING THE DETAILED PROOF}
Each roman numeral starts a new part. Within each part, section and equation numbers are local. For example, \hyperlink{eq2-2}{II~(2)} is the insertion identity, while \hyperlink{eq3-2}{III~(2)} estimates overlapping labels. Throughout, \(\log\) denotes the natural logarithm unless a base is shown.

\lead{Notation.}
In I--II, \(\phi\) is a fixed exponent in an auxiliary sampling model. In the graph application this exponent is the limit of the fractional part of \(\alpha_0\), written \(\varphi\) in III--IV and \(\delta\) elsewhere. Parts VII--VIII use a common convention for both endpoints, taking \(b=a\) from Theorem~\ref{th:main} at limit one and renaming \(b+1\) locally as \(a\). A \emph{residue} is the vertex set left after selecting the large classes. A \emph{menu} lists the available choices of sets or matchings.

\lead{Conditional laws.}
Parts \go{14}{XIV} and \go{15}{XV} give the probability calculations used in VII and IX. The first explains the third-order remainder for avoidance. The second justifies passing from a weighted colouring to the repair of a graph sampled from a product distribution.
\setcounter{section}{0}
\renewcommand{\thesection}{\Roman{section}}
\renewcommand{\theHsection}{detail.\arabic{section}}
\setcounter{secnumdepth}{1}

\clearpage
\hypertarget{part1}{}\section{Counting disjoint sets up to the feasibility threshold}\label{aux1-zigzag-i.-counting-disjoint-labels-up-to-the-feasibility-edge}

Throughout this part \(b=(A+o(1))\log n\) with \(A>0\) constant, and \(T=n^{1+\phi+o(1)}\) with a fixed \(0<\phi<1/2\). The \(T\) labels are independent uniform \(b\)-subsets of \([n]\), indexed even if repeated. This is \textbf{not} a claim of independence of the independent sets of a random graph; their transfer will be separate. All logarithms are natural. Write \(L=\log n\).

Denote by \(M_s\) the number of \(s\)-subsets of the indices with disjoint labels, called matchings. Set \[
 P_s=\frac{(n)_{bs}}{(n)_b^s},\qquad
 q_s=P_{s+1}/P_s=\frac{(n-bs)_b}{(n)_b},\qquad
 f(s)=\log\mathbb E M_s=\log\binom Ts+\log P_s.
\] Here \((\cdot)_j\) is a falling factorial. For \(w=bs/n\) in a fixed compact subset of \([0,1)\), uniformly, \[
 \begin{aligned}
 f(s)/n&=(\phi/A)w-g(w)+o(1),&
 g(w)&=w+(1-w)\log(1-w),\\
 \log q_s&=-d(w)L+o(L),& d(w)&=-A\log(1-w).
 \end{aligned}                                                       \tag{\hypertarget{eq1-1}{1}}
\] Indeed \(\log P_s=-ng(w)+O(b+\log n)\) by Stirling, and \(\log\binom Ts=s\log(T/s)+O(s)\) for \(s>0\). Also \[
 f(s+1)-f(s)=\log[(T-s)q_s/(s+1)]
                   =(\phi-d(w)+o(1))L                              \tag{\hypertarget{eq1-2}{2}}
\] uniformly away from \(w=0,1\).

Assume \(\phi<A\), as holds in our application. Let \(w_*\in(0,1)\) solve \(g(w_*)/w_*=\phi/A\), and let \(s_0\) be the largest integer \(s\) with \(bs\le n\) and \(f(s)\ge0\). The increments in (2) are decreasing, and (1) gives \(bs_0/n\to w_*\) and \(0\le f(s_0)=O(L)\). Crucially, \[
                           d(w_*)>2\phi.                             \tag{\hypertarget{eq1-3}{3}}
\] In fact \(g(w)/w\) is the average of \(-\log(1-x)\) over \([0,w]\) and this strictly convex graph lies strictly below its endpoint chord in the interior.

\hypertarget{ss1-1}{}\subsection{1. A weighted estimate}\label{aux1-a-weighted-estimate}

Fix a constant \(0<W<1\). Write \(S=\lfloor Wn/b\rfloor\) and take any deterministic real sequence \(\ell_0,\ldots,\ell_S\) satisfying, with constants independent of \(n\), \[
                      e^{\ell_{s+1}-\ell_s}q_s\asymp n/(bT),
                                    \qquad 0\le s<S.                \tag{\hypertarget{eq1-4}{4}}
\] Let \[
 F=\log\sum_{s=0}^{S} e^{\ell_s}M_s,\qquad
                  B=\max_{0\le s\le\min(s_0,S)}[f(s)+\ell_s].
\] For all sufficiently small fixed \(\eta>0\) we prove \[
 \Pr\{F<B-n^{1-\phi+\eta}\}\le
                   \exp(-n^{1-2\phi+\eta}),                         \tag{\hypertarget{eq1-5}{5}}
\] eventually. Moreover, for a constant \(c>0\), except with probability at most \(2\exp(-n^{1-2\phi+\eta})\), the conditional probability of \(s<c n/b\) under the distribution assigning each matching mass proportional to \(e^{\ell_s}\) is at most \(\exp(-c n/b)\). All estimates hold along every sequence satisfying the given asymptotic assumptions, in particular uniformly if \(T\) varies inside a specified shrinking relative window around such a sequence.

For the deterministic maximization, (4) gives \[
             \exp\{(f+\ell)(s+1)-(f+\ell)(s)\}
                              \asymp\frac{n}{b(s+1)}.               \tag{\hypertarget{eq1-6}{6}}
\] Consequently every maximizer \(\hat s\) has \(b\hat s/n\) bounded below by a positive constant; in addition weights for \(s\) below a sufficiently small constant times \(n/b\) have annealed sum at most \(\exp(B-c' n/b)\) for some \(c'>0\). This follows by taking the ratio in (6) above 2 on an initial segment of length a fixed positive multiple of \(n/b\). Markov and (5) then imply the small-size assertion, decreasing \(c\) if needed.

Choose \[
       s=\min\{\hat s,\ s_0-\lceil n^{1-\phi+\eta/4}\rceil\}.
\] By (6), \(f(s)+\ell_s\ge B-O(n^{1-\phi+\eta/4})\). For the following proof pass to any subsequence along which \(bs/n\to w\in(0,w_*]\). We will find a count \(M_s'\le M_s\) satisfying \[
 \begin{aligned}
      \log\mathbb E M_s' &\ge f(s)-o(n^{1-\phi}),\\
 \log\frac{\mathbb E(M_s')^2}{(\mathbb E M_s')^2}
                         &\le n^{1-2\phi+o(1)} .                    
 \end{aligned}\tag{\hypertarget{eq1-7}{7}}
\] We use the ordinary count for \(w<w_*\) and \textbf{maximal} matchings of this size for \(w=w_*\). The latter means that no extra label disjoint from the matching is available, not that its size is maximum.

\hypertarget{ss1-2}{}\subsection{2. Pair counting}\label{aux1-pair-counting}

For two uniform independent index subsets of size \(s\), let \(j\) be their intersection size. Conditional on those indices, the probability of both being matchings is \(P_s^2/P_j\). Indeed impose disjointness on the shared \(j\) labels, then complete the two arms independently in the complement of their \(bj\) vertices. The basic terms in the ordinary relative second moment are \[
              Q_j=\Pr(|I\cap I'|=j)/P_j
                       \le\binom sj^2 e^{-f(j)}.                  \tag{\hypertarget{eq1-8}{8}}
\] The inequality is the union bound on possible shared slots; equivalently take the expected number of \(j\)-subsets of \(I\cap I'\).

For \(w=w_*\) write \(u=q_s=n^{-d(w_*)+o(1)}\). Maximality multiplies the mean by \((1-u)^{T-s}\), proving the first of (7) by (3). For the relative second moment, condition on both matchings as above. On the two uncovered vertex sets let \(v\) be the probability that an independent random label fits into \emph{both}. To each \(Q_j\) attach the conditional expectation of \[
   \mathbf 1_{\mathcal E}\,
         \frac{(1-2u+v)^{T-2s+j}}{(1-u)^{2(T-s)}},                 \tag{\hypertarget{eq1-9}{9}}
\] where \(\mathcal E\) requires every exclusive label of each arm to intersect the other matching. This formula is exact by independence of the unused labels. A crude upper bound on the ratio is \(\exp(O(Tu))=\exp(o(n^{1-\phi}))\).

\hypertarget{ss1-2.1}{}\subsubsection{2.1 Small intersections}\label{aux1-small-intersections}

For \(j\le n/L^2\), \(\log(1/P_j)=O(b^2j^2/n)=O(j)\). With \(R=s^2/T=n^{1-\phi+o(1)}\), \(Q_j\le(eR/j)^j/P_j\) for \(j>0\). Thus the sum of \(Q_j\) over \(j\le n/L^2\) is at most \(\exp(n^{1-2\phi+o(1)})\): up to a sufficiently large constant multiple of \(R\) use \(O(b^2R^2/n)\) for the log denominator and beyond it use the geometric tail.

In the maximal case the common uncovered size, divided by \(n\), is \((1-bs/n)^2+o(1)\) with exceptional probability at most \(\exp(-\Omega(n/L))\), uniformly in this range. Indeed the two exclusive unions are independent uniform subsets of the complement of the shared vertices, and one uses the hypergeometric bound at tolerance \(n/\sqrt L\); the shift of the conditional mean is \(O(bj)=O(n/L)\). Hence \(v\le n^{-2d(w_*)+o(1)}\) off the exceptional event. The log of the ratio in (9) is bounded above by \[
     O(su+T u^2+T v)=o(n^{1-2\phi})
\] there, by (3). On the exceptional event its crude bound is absorbed by the exceptional probability. This proves the required estimate for these terms.

\hypertarget{ss1-2.2}{}\subsubsection{2.2 Intersections away from the feasibility edge}\label{aux1-intersections-away-from-the-feasibility-edge}

For \(n/L^2<j\le s\) with \(bj/n\) bounded away from \(w_*\) on the left, \(\log Q_j\le-\Omega(jL)\) uniformly. One way to see this is to bound \[
                  -\log P_j\le n g(bj/n)+O(L).
\] The strict increase of \(g(x)/x\) saves a fixed multiple of \(jL\) against the term \((eR/j)^j\). This covers all remaining terms for \(w<w_*\), and (9)'s crude bound is harmless when used. For \(w=w_*\) it remains to treat \(bj/n\) in a sufficiently small fixed left neighborhood of \(w_*\).

\hypertarget{ss1-2.3}{}\subsubsection{2.3 Intersections near the feasibility edge}\label{aux1-intersections-near-the-feasibility-edge}

Write \(t=s-j\). By (3), after choosing this neighborhood sufficiently small, \(\prod_{k=j}^{s-1}q_k\le n^{-(2\phi+\kappa)t}\) for a fixed \(\kappa>0\). The exact unfiltered ratio here is \[
       Q_{s-t}=e^{-f(s)}\binom st\binom{T-s}t P_s/P_{s-t}.            \tag{\hypertarget{eq1-10}{10}}
\] The \(t\) exclusive labels of the second arm are uniform disjoint \(b\)-sets avoiding the shared vertices. For \(\mathcal E\) they must all hit the \(bt\) vertices of the first exclusive arm. Exposing them in sequence, the conditional probability of this is at most \[
                          (C b^2t/n)^t,                            \tag{\hypertarget{eq1-11}{11}}
\] since the available domain always has at least \(n-bs=\Omega(n)\) points. Hence, including (9) and with the natural convention at zero, the contribution is at most \[
  \exp\{-f(s)+O(Tu)\}\,
            \left(\frac{n^{1-\phi-\kappa+o(1)}}{t}\right)^t .
\] Its last factor is at most \(\exp(o(n^{1-\phi}))\) uniformly by maximizing \(x\log(y/x)\). But (2), (3) and the inset of our chosen \(s\) from \(s_0\) give \(f(s)\ge c'' L n^{1-\phi+\eta/4}\) for large \(n\). The contribution is negligible. This proves (7).

\hypertarget{ss1-3}{}\subsection{3. From exponentially small probability to typical log size}\label{aux1-from-exponentially-small-probability-to-typical-log-size}

Removing index \(i\) decreases \(F\) by a nonnegative amount \(\Delta_i=-\log(1-p_i)\), where \(p_i\) is its inclusion probability under the weighted matching law. The relative contribution from matchings using \(i\) compared with those not using it is at most \(\max_{s<S}\exp(\ell_{s+1}-\ell_s)\), by deleting this label. Thus \(\Delta_i\le C L\) by (4) and \(W<1\). For \(p_i\le1/2\) also \(\Delta_i\le2p_i\). Consequently \[
                  \sum_i\Delta_i^2\le O(L^2)\sum_i p_i
                                  \le O(nL).                        \tag{\hypertarget{eq1-12}{12}}
\] In particular \(\Delta_i\) refers to the full log sum, \textbf{not} the count with the maximality filter.

For completeness, tensorization of entropy for product spaces gives for real \(|\xi|\le1/(C L)\) \[
 {\rm Ent}(e^{\xi F})
 \le \mathbb E e^{\xi F}\sum_i(e^{-\xi\Delta_i}-1+\xi\Delta_i)
 \le C_1 n L\,\xi^2\mathbb E e^{\xi F}.
\] The middle notation means expectation of the product. The first inequality follows by using \(e^{\xi(F-\Delta_i)}\), which does not use index \(i\), as the comparison constant in each conditional entropy. Integrating the resulting derivative bound for \(\xi^{-1}\log\mathbb E e^{\xi F}\) gives \[
 \Pr(|F-\mathbb EF|>x)\le
                    2\exp[-c_1\min(x^2/(nL),x/L)].                \tag{\hypertarget{eq1-13}{13}}
\] On the other hand (7) and Paley--Zygmund show that \(F\ge B-O(n^{1-\phi+\eta/4})\) with probability at least \(\exp(-n^{1-2\phi+o(1)})\). Comparing with (13) gives \(\mathbb E F\ge B-\tfrac12 n^{1-\phi+\eta}\) eventually; a second application of (13) proves (5). The subsequence used to select the filter did not affect the final inequality, so the conclusion holds on the full indicated range by the subsequence principle.

The accuracy \(n^{1-\phi+\eta}\) is not the claimed fluctuation scale. It is the one-sided loss allowed when comparing \textbf{two partly shared environments}, where a separate penalty will pay for it.

\clearpage
\hypertarget{part2}{}\section{Variance from two partially shared lists}\label{aux2-zigzag-ii.-the-shared-environment-cutoff-for-the-log-matching-sum}

Use the indexed iid label model, \(S,W,A,T,\phi,L\), and the weight condition \hyperlink{eq1-4}{I~(4)}. In particular \(0<\phi<\min(A,1/2)\). Write \(F\) for the log sum over all matchings of size at most \(S\). We show \[
                          \operatorname{Var}(F)\le n^{1-\phi+o(1)}. \tag{\hypertarget{eq2-1}{1}}
\] The one-sided annealed comparison of I used the weaker scale \(n^{1-\phi+o(1)}\) \textbf{on the log itself}. Here the standard deviation will be at most its square root.

\hypertarget{ss2-1}{}\subsection{1. An integrated comparison}\label{aux2-an-integrated-comparison}

Use two copies of \(T-1\) indexed labels. Independently at each position, the second environment uses the first label with probability \(r\) and an independent draw otherwise. For an independent uniform \(b\)-set \(e\), let \(\Delta(e),\widetilde\Delta(e)\) be the increments of \(F\) on inserting \textbf{the same} new label in the two environments. Then \[
 \operatorname{Var}(F)
   = T\int_0^1\mathbb E[\operatorname{Cov}_e(\Delta(e),\widetilde\Delta(e))]\,dr
   \ \le T\int_0^1\mathbb E[\Delta(e)\widetilde\Delta(e)]\,dr .       \tag{\hypertarget{eq2-2}{2}}
\] This is the product-space covariance formula of Chatterjee \cite[Lemma 2.3]{Chatterjee} with both functions equal to \(F\). For a fixed insertion coordinate, integrating over \(r\) assigns any particular set of \(k\) resampled positions among the other \(T-1\) positions weight
\[
 \int_0^1 r^{T-1-k}(1-r)^k\,dr
   =\frac{1}{T\binom{T-1}{k}}=\frac{1}{(T-k)\binom Tk}.
\]
The conditional covariance is half the expected product of the two differences obtained by replacing the common entry with the same fresh draw. Symmetry gives the factor \(T\).

For a direct proof, on the original \(T\) coordinates interpolate the expectation of the product of the two log sums. Differentiation of the multilinear expectation switches one coordinate from independent to shared, with the remaining \(T-1\) coupled as stated. The difference is the conditional covariance, unaffected by subtracting both pre-insertion logs. The endpoint expectations differ by the variance. Nonnegative increments give the inequality.

For a fixed environment, denote weighted matching expectation by \(\langle\cdot\rangle\) and let \(V_I\) be the uncovered vertex set of matching \(I\), \(s=|I|\). Exactly, \[
 e^{\Delta(e)}-1=\left\langle
 \mathbf1_{\{s<S\}}e^{\ell_{s+1}-\ell_s}
                            \mathbf1_{\{e\subset V_I\}}\right\rangle .
\] Consequently \(\mathbb E_e\Delta(e)\le C n/(bT)\) and \(0\le\Delta(e)\le C L\). Fix any sufficiently small \(\epsilon>0\). The part of (2) with \(1-r<n^{-\phi+\epsilon}\) costs at most \(n^{1-\phi+\epsilon+o(1)}\). For the rest it suffices, using \hyperlink{eq1-4}{I~(4)} and \(\log(1+x)\le x\), to prove \[
 \mathbb E\left\langle
   \frac{(|V_I\cap V_{I'}|)_b}{(n)_b\,q_s q_t}
           \right\rangle_{1,2}\le n^{o(1)}
       \quad\text{uniformly for }1-r\ge n^{-\phi+\epsilon}.         \tag{\hypertarget{eq2-3}{3}}
\] Here the matching pair is independently sampled \textbf{conditional on the two environments}, with \(t=|I'|\). The fraction is always polynomially bounded since \(s,t\le S\).

\hypertarget{ss2-2}{}\subsection{2. Expected counts of pairs}\label{aux2-annealed-pair-ledger}

Use \(T-1\) in \(f,B,s_0\) in what follows. Write \(D=1-r\), choose \(0<\eta<\epsilon/4\), and let \(s_+=s_0+\lceil L\rceil\). With probability \(1-n^{-\omega(1)}\) both environments have log sums at least \(B-n^{1-\phi+\eta}\) by \hyperlink{eq1-5}{I~(5)}, and neither contains any matching of size above \(s_+\), \textbf{even if outside the summation cap}. The latter follows from (2)--(3) of I by first moment at \(s_++1\). Denote this event by \(\mathcal G\). In the sizes remaining, \[
                f(s)+\ell_s\le B+O(L^2)                         \tag{\hypertarget{eq2-4}{4}}
\] by \hyperlink{eq1-6}{I~(6)}. Restricting the numerator of the expectation to \(\mathcal G\), and then lower bounding its two denominators, therefore costs at most \[
                         \exp\{2n^{1-\phi+\eta}+O(L^2)\}             \tag{\hypertarget{eq2-5}{5}}
\] relative to the product of the \textbf{annealed} size-\(s\) and size-\(t\) matching counts. We can sum the estimates over all \(O(n^2)\) size pairs. We will use (5) only for exceptional contributions, not for the ordinary term.

Choose independent index subsets of sizes \(s,t\) and let \(j\) be the number of indices used by both and in the shared state. This refers to the Bernoulli coupling, not accidental equality of two independent sets of vertices. Conditional on the indices and sharing indicators, the probability of both matchings is \(P_s P_t/P_j\). Thus the relative pair count at \(j\) is bounded by \[
              U_j=r^j \binom sj\binom tj e^{-f(j)} .                 \tag{\hypertarget{eq2-6}{6}}
\] Indeed nominate the \(j\) shared indices, average their number of choices, and use \(\binom sj\binom tj/\binom{T-1}j\). Conditional on the two matchings and this pattern of indices and indicators, the shared vertices form a uniform disjoint tuple, and the exclusive arms are independent uniform disjoint tuples outside them.

For \(j\le n/L^2\), the uncovered intersection divided by \(n\) is \[
       (1-bs/n)(1-bt/n)+O(1/\sqrt L)
\] except with conditional probability \(\exp(-\Omega(n/L))\). This follows as in \hyperlink{ss1-2.1}{I~§2.1}, using that the mean fraction is \((1-bs/n)(1-bt/n)/(1-bj/n)\). On the displayed range of intersection sizes, the fraction in (3) is \(\exp(O(b/\sqrt L+b^2/n))=n^{o(1)}\), directly under the normalized Gibbs laws. For the exceptional range observe that \(\sum_{j\le n/L^2}U_j\le\exp(n^{1-\phi+o(1)}+O(1))\). For example, \(\log(1/P_j)=O(j)\) there and \(\binom sj\binom tj/\binom{T-1}j\le (C S^2/(jT))^j\) for \(j>0\). Thus the exceptional probability absorbs (5), (6) and every polynomial factor.

For \(j>n/L^2\) with \(bj/n\) bounded below \(w_*\) by a fixed margin, (6) is \(\exp(-\Omega(jL))\) as in \hyperlink{ss1-2.2}{I~§2.2}: use \((C S^2/(jT))^j\) and \(-\log P_j\le ng(bj/n)+O(L)\). This absorbs (5) too.

\hypertarget{ss2-3}{}\subsection{3. Bounding the contribution of nearly identical pairs}\label{aux2-the-near-coincidence-bill}

It remains to handle \(bj/n\) close to \(w_*\). By \hyperlink{eq1-2}{I~(2)}--(3) there is a fixed \(\kappa>0\) such that on a sufficiently small neighborhood, with \(u=s_+-j\), \[
                    f(j)\ge(\phi+\kappa)u L-O(L^2).                \tag{\hypertarget{eq2-7}{7}}
\] Indeed the slope toward smaller \(j\) exceeds \((\phi+\kappa)L\), and \(f(s_+)\ge-O(L^2)\). We have \(j\ge c n/L\). Put \(l=s-j\) and \(h=t-j\), both at most \(u\).

A crude use of (6) could lose \textbf{two} binomial entropies of order \(u\log(n/u)\), but (7) can pay just over \textbf{one} at the relevant scale. We use that neither environment has a larger matching. In the second arm, each of its \(h\) exclusive indices in the shared state whose label misses all the first arm's \(bl\) exclusive vertices can be added to the first matching. Indeed it also avoids the common vertices, and its index cannot be in the first matching since it is shared but not common. All such indices can be added simultaneously. Thus at least \[
                           m=(l+h-u)_+
\] of its exclusive indices must either be in the nonshared state or hit the \(bl\) vertices.

Accordingly, when bounding the contribution \textbf{on} \(\mathcal G\), (6) can be multiplied by the additional upper bound \[
                       2^h(D+C b^2 l/n)^m.                        \tag{\hypertarget{eq2-8}{8}}
\] To verify this, fix both index sets and nominate the exact \(j\) shared common positions. They cost \(r^j\). Any other common index must be nonshared. For each pattern of sharing indicators satisfying these requirements, the probability of two matchings is the same \(P_s P_t/P_j\) and the stated conditional law of the two arms is the same. For a specified list of \(a\) exclusive positions required to hit the \(bl\) vertices, the conditional probability is at most \((C b^2 l/n)^a\), by sequential exposure of the second tuple in a domain always of size at least \((1-W)n\). For each of the other designated failures one may charge \(D\) for its independent nonshared mark. Summing these alternatives and the choices of the \(m\) positions proves (8); unnecessary nonsharing requirements may be dropped in this upper bound. No independence of the two \textbf{weighted} matchings before conditioning on environments is claimed.

If \(0\le u\le Dn/L^4\), use (6) without (8). The cost \(r^j\le\exp(-c D n/L)\) dominates both binomials (log at most \(2u\log(en)\)), the \(O(L^2)\) from (7), and (5). If \(u>Dn/L^4\), then \[
 \begin{aligned}
 \log\!\left[\binom sj\binom tj\right]&\le(l+h)\log(n/u)+O(u),\\
 \log[2^h(D+C b^2 l/n)^m]&\le -m\log(n/u)+O(u\log L).
 \end{aligned}
\] For the first, \(l\log(u/l),h\log(u/h)\le u/e\). As \(l+h-m\le u\) and \(\log(n/u)\le(\phi-\epsilon)L+4\log L\), (7) leaves the upper bound \(\exp(-\Omega(u L)+O(L^2))\) on the product of (6) and (8). This again absorbs (5).

All estimates are uniform in the stated coupling range, and \(\mathcal G^c\) has negligible contribution even against the polynomial worst-case readout. This proves (3). Using it in (2) gives \(T\,n^{-2\phi+o(1)}\) off the narrow region of width \(n^{-\phi+\epsilon}\). Sending \(\epsilon\) down proves (1).

\hypertarget{ss2-4}{}\subsection{4. The count-randomized model: both sides}\label{aux2-the-count-randomized-model-both-sides}

Let \(M\sim\operatorname{Bin}(N,p)\), \(\bar T=Np=n^{1+\phi+o(1)}\), \(p=o(1)\), independent of an iid sequence of labels. Write \(F_M\) for the log sum on its first \(M\) indices, with weights fixed in advance satisfying \hyperlink{eq1-4}{I~(4)} with \(T=\bar T\). For \textbf{every} \(\epsilon>0\) and \(\gamma=(1-\phi)/2\), \[
 \begin{aligned}
  \Pr(|F_M-\mathbb E F_{\lfloor\bar T\rfloor}|>n^{\gamma+\epsilon})&\to0,\\
        \sup_x\Pr(F_M\in[x,x+n^{\gamma-\epsilon}])&\to0 .           
 \end{aligned}\tag{\hypertarget{eq2-9}{9}}
\] For the first line restrict to \(|M-\bar T|\le L\sqrt{\bar T}\). The bound (1) is uniform there; on adding one label the expected change is at most \(C n/(b\bar T)\) by §1, so the centers change in total by at most \(n^{\gamma+o(1)}\). Apply Chebyshev.

For the second line couple \(M\) to \(M'=(M-h)_+\) with \(h=\lfloor\sqrt{\bar T}/L\rfloor\). Their laws have total variation \(o(1)\) by unimodality and the \(O(1/\sqrt{\bar T})\) maximum atom bound for the binomial. Starting at the original random list, delete \(h\) indices successively and uniformly without replacement, or stop at zero. The terminal log sum has law \(F_{M'}\) because the surviving labels are still iid conditional on the count.

On the above count window each visited list has, with probability \(1-o(1)\) simultaneously, Gibbs mean size at least \(c n/(2b)\) by I and a union bound. At each step before a first failure the log drop lies in \([0,C L]\) and has conditional expectation at least \(c' n/(b\bar T)\): the removal loss is at least the inclusion probability, whose average is the Gibbs mean size divided by the list length. The conditional statement uses only observed labels and fresh randomness in choosing the deletion, \textbf{not} the future success of any estimate. To see the lower-tail claim explicitly, replace post-failure drops by the drift lower bound and normalize by \(C L\). For a normalized drop \(X\in[0,1]\), \(e^{-X}\le1-(1-e^{-1})X\). Iterating this conditional inequality and using exponential Markov shows that the sum is at least a fixed positive fraction of the sum of drift bounds except with probability \(\exp(-\Omega(hn/(b\bar T L)))\). This tends to zero, and \(hn/(b\bar T)=n^{\gamma+o(1)}\). Thus \(F_M-F_{M'}>n^{\gamma-\epsilon}\) with probability tending to one. Comparing distribution functions of these two variables whose laws are \(o(1)\) apart in total variation proves the second line, including possible atoms by using a left limit.

In particular, the anti-concentration argument uses \textbf{deletion from the observed family}, not a lower bound on the average logarithm of a new insertion by the logarithm of its average. The latter could fail when most fresh labels do not extend a typical large matching.

\clearpage
\hypertarget{part3}{}\section{Transferring the log sum to the graph}\label{aux3-zigzag-iii.-transferring-matching-readouts-from-iid-labels-to-a-dense-graph}

For the size-\(b\) and mixed families we compare expectations of smooth functions of the log sum. We bound the contribution of each \textbf{pair of incompatible insertions}. At the transition this avoids multiplying an estimate for the number of changed labels by a worst-case single-label bound.

\hypertarget{ss3-1}{}\subsection{1. A comparison lemma}\label{aux3-a-comparison-lemma}

For the graph model used here, \go{13}{independent replacement by planting} gives a shorter proof with the covariance in place of the sum of two probabilities and only one charge per unordered pair. The proof below also works without a monotone planting.

Let \(I_e\) be finitely many Bernoulli variables with means \(p_e\), indexed by labels. Write \(e\sim f\) for distinct neighbors in a dependency graph: \(I_e\) is independent of the joint vector outside \(e\) and its neighborhood. Let \(J_e\) be the fully independent model with these marginals. Let \(F\) be the log of a weighted sum over feasible subsets of the available labels. The subset weights are fixed nonnegative numbers independent of availability and the empty subset has positive weight. Suppose neighbors cannot occur together in a feasible subset. Assume the log increments on inserting \(e\) in any background lie in \([0,D_e]\).

For any twice continuously differentiable \(\psi\) with bounded first and second derivatives, \[
 \left|\mathbb E\psi(F(I))-\mathbb E\psi(F(J))\right|
 \le(\|\psi'\|_\infty+\|\psi''\|_\infty)
       \sum_e\sum_{f\sim e}
             D_eD_f\,[\Pr(I_e I_f=1)+p_ep_f].                      \tag{\hypertarget{eq3-1}{1}}
\] To prove this, fix a background with neither \(e\) nor \(f\). Their increments in the \textbf{sum}, relative to its initial value, are \(x,y\ge0\). Incompatibility gives \(1+x+y\) after inserting both. The four log values, less the original, are \(0,a,b,\log(1+x+y)\) with \(a=\log(1+x), b=\log(1+y)\). The deficit of the last from \(a+b\) is \[
        a-\log(1+x e^{-b})\le b(1-e^{-a})\le ab.
\] Adding and subtracting the value of the readout at the original log plus \(a+b\) bounds its mixed difference by \((\|\psi'\|_\infty+\|\psi''\|_\infty)D_eD_f\).

At each index independently select the real indicator with probability \(r\) and the iid indicator otherwise; take the two vectors independent. Differentiate the multilinear average over the selection. Each derivative term is the expectation of \((I_e-p_e)\) times the first difference of \(\psi(F)\) at \(e\) on the other mixed indicators. Conditional on the selector pattern, remove only \textbf{real-selected} neighbors of \(e\) by setting their indicators to zero in that difference. The remaining vector is independent of \(I_e\), including the still-present iid neighbors, so the resulting expectation vanishes. Restore each present real neighbor and use the mixed bound and \(\mathbb E[|I_e-p_e|I_f]\le \Pr(I_eI_f=1)+p_ep_f\). Integrating from 0 to 1 proves (1).

\hypertarget{ss3-2}{}\subsection{2. The contribution of dependent pairs}\label{aux3-the-relevant-labels-and-their-prices}

Use the notation of \hyperlink{mainresult}{Theorem~\ref*{th:main}} with \(b=a-1\), \(A=2/\log 2\) and \(b\sim A\log n\). Work on any sequence with \(\phi(n)\to\varphi\in(0,1/3]\). In the remainder of this part exponents use the \textbf{limit} \(\varphi\). The labels are all vertex sets of size \(b\), optionally also of size \(a=b+1\). A real label is available if independent in \(G(n,1/2)\), so \[
 p_i=2^{-\binom i2},\qquad
 \mu_b=\binom n b p_b=n^{1+\varphi+o(1)},\qquad
 \mu_a=\binom n a p_a=n^{\varphi+o(1)} .
\] A label is adjacent in the dependency graph to every other label meeting it in at least two vertices. Indeed their edge indicators in the underlying graph are the possible shared variables. All such neighbors are incompatible in a matching.

For \(i,j\in\{b,a\}\) the sums of joint presence probabilities over ordered neighboring pairs of sizes \(i,j\) are bounded respectively by \[
              n^{2\varphi+o(1)},\quad n^{\varphi+o(1)},\quad
             n^{o(1)}
              \qquad\text{for }bb,\ ab\text{ or }ba,\ aa.           \tag{\hypertarget{eq3-2}{2}}
\] The products of means are no larger. Here are details including near-containment. On exposing a fixed independent \(i\)-set, the conditional expected number of \(j\)-sets meeting it in exactly \(h\) points is \[
        R_h=\binom ih\binom{n-i}{j-h}p_j\,2^{\binom h2}.
\] Use \(2\le h\le H\), with \(H=\min(i,j)\) when \(i\ne j\) and \(H=i-1\) otherwise. For \(h=2\) this is at most \(\mu_j n^{-2+o(1)}\). For equal sizes \(R_H\le n^{-1+o(1)}\) since \(2^b=n^{2+o(1)}\). For \((i,j)=(a,b)\) it is \(a\), and for \((b,a)\) it is \((n-b)2^{-b}\). The maximum is at one of the two endpoints for large \(n\): the consecutive ratio is \[
             2^h(i-h)(j-h)/[(h+1)(n-i-j+h+1)] .
\] It is below one for \(h\le0.4b\) and above one for \(0.6b\le h<H\); in the intervening range it is increasing since the ratio of two consecutive ratios tends uniformly to 2. Multiplying by \(\mu_i\) and the logarithmic number of terms proves (2).

Use weights \(e^{\ell(s,t)}\) where \(s,t\) count size-\(b\), size-\(a\) matched labels. Impose the fixed caps \[
          0\le s\le S=\lfloor .05 n/b\rfloor,\qquad
          0\le t\le R=\lfloor\sqrt n\rfloor
\] (or \(R=0\) for the single-size sum). Write \(x=n-bs-at\). Assume for \(s<S\) the uniform condition \[
             e^{\ell(s+1,t)-\ell(s,t)}
                  \frac{(x)_b}{(n)_b}\asymp n/(b\mu_b),            \tag{\hypertarget{eq3-3}{3}}
\] and if \(R>0\) assume \(\ell(s,t+1)-\ell(s,t)\le O(\log n)\) on the corresponding domain. In particular (3) restricts the size-\(b\) response even if size-\(a\) labels have already been selected. By deletion an inserted label contributes at most the largest weight ratio to the pre-insertion sum in relative units. Since \[
            (x)_b/(n)_b\ge n^{A\log(.95)+o(1)},\qquad
                         -A\log(.95)<.15,
\] we can use \[
               D_b\le n^{-(\varphi-.15)_++o(1)},\qquad D_a\le O(\log n).
\] Equations (1)--(2) now give \[
 \boxed{\quad
 |\mathbb E\psi(F(I))-\mathbb E\psi(F(J))|
       \le(\|\psi'\|_\infty+\|\psi''\|_\infty)n^{.30+o(1)}.
       \quad}                                                       \tag{\hypertarget{eq3-4}{4}}
\] For example the \(bb\) exponent is \(2\varphi-2(\varphi-.15)_+\) and the \(ab\) exponent at most \(.15\). This is below \((1-\varphi)/2\) on the entire range, including the transition \(\varphi=1/3\).

\hypertarget{ss3-3}{}\subsection{3. Both window bounds in the real graph}\label{aux3-both-window-bounds-in-the-real-graph}

Set \(\gamma=(1-\varphi)/2\). Under the assumptions of §2 there is a deterministic center \(c_n\) such that, for every fixed \(\epsilon>0\), \[
 \begin{aligned}
     \Pr(|F(I)-c_n|>n^{\gamma+\epsilon})&\longrightarrow0,\\
      \sup_z\Pr(F(I)\in[z,z+n^{\gamma-\epsilon}])&\longrightarrow0.
 \end{aligned}                                                       \tag{\hypertarget{eq3-5}{5}}
\] The statements hold along arbitrary deterministic choices of the weights satisfying the hypotheses with uniform constants.

First use fully independent indicators \(J\). The two counts of labels are independent binomials. Conditional on the counts their locations are uniform without replacement in each size, independently between sizes. They may be replaced with iid indexed labels with \(o(1)\) total variation error on the resulting readout, by the birthday bound and \(\binom n i=n^{\omega(1)}\) for \(i=a,b\). In the single-size setting (5) for this model is exactly \hyperlink{eq2-9}{II~(9)} with \(\phi\) there equal to \(\varphi\) here and \(\ell_s=\ell(s,0)\).

In the mixed case the number of size-\(a\) labels is at most \(n^{\varphi+o(1)}\) with probability tending to one, for example by a factor \(\log n\) above its mean. Thus including them increases the log by at most \(n^{\varphi+o(1)}\le n^{\gamma+o(1)}\), adequate for the upper window with the same center. For the lower window use the deletion proof in \hyperlink{ss2-4}{II~§4} on the size-\(b\) indices while leaving the size-\(a\) list intact. The small-size assertion needed there remains true. Indeed the total weight with \(s<c n/b\) increases from its single-size value by at most a factor \(\exp(n^{\varphi+o(1)})\) on the indicated count event, since deleting a size-\(a\) label does not change \(s\). The denominator can only increase, so I's \(\exp(-c n/b)\) small-size probability bound still gives exponential decay. This applies along the entire deletion sequence by the same union bound. The increment bound \(O(\log n)\) at deletion is valid by (3) and the minimum \(x\) bound. The binomial count shift has the same total variation cost as before by independence. This proves both conclusions for \(J\).

Finally one can take \(\epsilon>0\) arbitrarily small with \(\gamma-\epsilon>.30\), since larger \(\epsilon\) in (5) only weakens both assertions. Majorize an interval indicator by a \(C^2\) cutoff supported on the interval enlarged by \(n^{\gamma-\epsilon}\) at both ends, with derivatives bounded by \(O(n^{-\gamma+\epsilon})\) and \(O(n^{-2\gamma+2\epsilon})\). Equation (4) gives an \(o(1)\) transfer error; apply the iid interval estimate with \(\epsilon/2\). The same smooth majorization for the complement of the upper window, leaving the half-size inner window untouched, proves the first line of (5). No approximate independence assertion for the entire unweighted label vector has been used.

\clearpage
\hypertarget{part4}{}\section{Residual weights and inversion of the log sum}\label{aux4-zigzag-iv.-from-the-matching-window-to-the-full-sequence}

We relate the log sum of III to the chromatic number. The weight in §2 estimates the contribution of the remaining classes. Section 3 justifies the size cutoff, and §4 turns the two probability estimates for the log sum into estimates for its zero. We use the notation of Theorem~\ref{th:main} and \cite[(2), (8), (14)]{HR}.

\hypertarget{ss4-1}{}\subsection{1. Comparisons used in the proof}

Write \(L=\log n,\ A=2/\log 2,\ b=a-1\), and take a sequence with \(\phi\to\varphi\). The exponent to prove is
\[
             \gamma=\tfrac12\max\{\varphi,1-\varphi\}.                \tag{\hypertarget{eq4-1}{1}}
\]
Write \(G_n=G(n,1/2)\). The next comparisons follow the approach of \cite[§§1--5]{HHKK}. We give the estimates used here in V--XI. In the lower interior let \(K_\circ\) be the zero of the truncated log sum of §3. By \hyperlink{eq8-1}{VIII~(1)}, with probability tending to one,
\[
 \begin{aligned}
 |\chi(G_n)-K_\circ|&\le n^v,\\
 \max\{\varphi,.15\}<v&<(1-\varphi)/2 &&(0<\varphi<1/3),\\
 v&=1/4 &&(\varphi=1/3).
 \end{aligned}                                                       \tag{\hypertarget{eq4-2}{2}}
\]
At the transition the sum includes both sizes. In both cases \(v<\gamma\). At either endpoint use \hyperlink{ss8-6}{VIII~§6}. In the upper interior use IX--XI. The proof of VIII uses the weight and truncation estimates of §§2--3 before applying §4, so those estimates must be independent of (2).

\hypertarget{ss4-2}{}\subsection{2. Weight checks}\label{aux4-weight-checks}

For the remainder of §§2--4 take \(\phi\to\varphi\in(0,1/3]\). To write out the HHKK weights let \[
 d_i=i!\,2^{\binom i2},\quad
 Z_c(y)=\sum_{i=1}^c e^{iy}/d_i,\quad
 L_0(x,j,c)=x\log x-x-j\log j+j+
                             j\log Z_c(y)-xy,
\] where \((\log Z_c)'(y)=x/j\) and \(e^{iy}\) means the exponential with integer index \(i\), not an imaginary argument. For a matching of \(s\) size-\(b\) and \(t\) size-\(a\) labels use \[
         x=n-bs-at,\quad j=K-s-t,\quad
                  \ell_K(s,t)=L_0(x,j,b-1).                         \tag{\hypertarget{eq4-3}{3}}
\] The localization in \hyperlink{ss8-1}{VIII~§1} places the empty-matching zero near \(n/K=\alpha_0-1-A\). We work on the wider deterministic interval \[
             |n/K-(\alpha_0-1-A)|\le\zeta_n,\qquad\zeta_n=o(1),     \tag{\hypertarget{eq4-4}{4}}
\] taking \(\zeta_n\) slowly enough that the truncated root belongs to its middle half with probability tending to one, with room for \(n^{.6}\) shifts. We can also take \(\zeta_n\ge1/\sqrt L\).

Uniformly for \(bs\le .24 n,\ t\le\sqrt n\) and \(K\) in (4), \(x\asymp n\), \(j\asymp n/b\), and \[
              c-x/j=\frac{A-1-\phi+o(1)}{1-bs/n}
                           +\frac{bs/n}{1-bs/n}
\] is bounded above and bounded away from zero. The tilted class-size law \(\pi_i=e^{iy}/(d_i Z_c(y))\) therefore has a bounded centered tilt: \(y=\log c+c\log 2+O(1)\). Indeed consecutive weights downward from the top have ratio \(i2^{i-1}e^{-y}\), giving geometric or faster tails at each fixed centered tilt, with limiting mean gap ranging from zero to infinity monotonically as the centered tilt decreases. In particular \(\pi_c\asymp1\), and the same order holds for the extrapolated ratio \(e^{uy}/(d_u Z_c(y))\) for \(u=b,a\).

Differentiating at the optimizing \(y\) gives \[
           \partial_K\ell_K=\log Z_c(y)-\log j=(1+o(1))aL,
                    \qquad\partial_x L_0=\log x-y .
\] For insertion of a size-\(u\) class, exponentiating the directional derivative gives \(j e^{uy}/(x^u Z_c(y))\). The actual finite-step weight ratio is comparable to \[
             \frac{j}{\mu_u(x)}\,\frac{e^{uy}}{d_u Z_c(y)},
        \qquad \mu_u(x)=(x)_u/d_u ,                                 \tag{\hypertarget{eq4-5}{5}}
\] by integrating over a unit step: all the uniform order bounds persist, and \((x)_u/x^u=1+o(1)\). For \(u=b\) this is precisely \hyperlink{eq3-3}{III~(3)}, since \(\mu_b(x)/\mu_b=(x)_b/(n)_b\). For \(u=a\) its logarithm is \(O(L)\). The derivative bound also holds for the log sum over any fixed nonempty list of matchings in these ranges, by averaging.

\hypertarget{ss4-3}{}\subsection{3. Removing the cutoff without a window loss}\label{aux4-removing-the-cutoff-without-a-window-loss}

Let \(F_K\) be the log sum with the III caps \(s\le S=\lfloor .05 n/b\rfloor\) and \(t\le R=\lfloor\sqrt n\rfloor\) in the mixed case, or \(t=0\) otherwise. We prove that with probability tending to one the full HHKK log sum exceeds \(F_K\) by \(o(1)\), uniformly on (4).

First, the actual number of size-\(a\) labels is at most \(\sqrt n\) with probability tending to one by Markov. In the graph, the first moment of the size-\(b\) matching count is exactly \[
          \mathbb E M_s^{\rm graph}=\mu_b^s P_s/s!,
\] by independence of edges inside disjoint sets. Its log has the same expansion (1) of I. Since \(g(w)\ge w^2/2\), at \(w=.24\) the exponent is strictly negative, so no matching reaches this fraction with probability tending to one. The same argument at \(.05\) already proves the cutoff when \(\varphi\le.07\) since \(.07/A<.05/2\).

Take \(\varphi>.07\). Set \(L_b=L_0(n,K,b)\) and let \(\pi^*\) be its tilted size law. Uniformly on (4) we have \[
               \pi_b^*\asymp 1,\qquad \pi_b^*\le 1/26+o(1).          \tag{\hypertarget{eq4-6}{6}}
\] Here the order estimate is by bounded centered tilt; the upper bound follows from the HHKK §2 comparison, which we detail. In the gap variable \(r=a-i\ge1\), any limiting law is proportional to \(2^{-(r-\xi)^2/2}\) for some bounded center \(\xi\) by the ratio argument in §2. Its mean is \(1+A-\varphi\ge1+A-1/3\). At center \(3.5\) the first six masses are proportional to \(8,32,64,64,32,8\) of sum \(208\), symmetric about \(3.5\). The additional weighted first moment about \(3.5\) is less than \(4\) in these units: the next mass is \(1\), then \(1/16\), then successive ratios at most \(1/32\). Thus the required mean is strictly larger, so the center is higher and the mass at gap one at most \(8/208\).

The annealed log weight at \(s\) satisfies the useful exact-to-logarithmic identity \[
 \log\mathbb E M_s^{\rm graph}+\ell_K(s,0)
           = L_b-K D(\nu\Vert\pi^*)+O(L),                         \tag{\hypertarget{eq4-7}{7}}
\] where \(\nu_b=s/K\), and on the other sizes \(\nu\) is \(1-s/K\) times the residual tilt from (3). To see this, expand the matching count as \(n!/[(n-bs)!s!d_b^s]\) and use Stirling on these three factorials. The resulting expression is \(n\log n-n-K\log K+K+K H(\nu)-K\sum_i\nu_i\log d_i+O(L)\); the mean constraint on \(\nu\) gives (7). This works for real \(K\).

When \(s>S\) and \(bs\le .24n\), (6) and binary projection of the divergence in (7) give a loss \(\Omega(n/b)\). Consequently with high probability the \textbf{total} weight at these \(s\) has log at most \(L_b-c n/b\) for a fixed \(c>0\), at any deterministic \(K\) in (4), by Markov. Adding the size-\(a\) labels on the earlier count event increases this log by only \(O(\sqrt n L)\), since removal of those labels preserves \(s\) and each insertion costs \(O(L)\) on the log scale.

For a lower bound on the truncated sum take \(s_1\) nearest \(K\pi_b^*\). In (7) its divergence term \(K D\) is \(o(1)\): the mass on \(b\) changes by \(O(1/K)\), and the mean of the residual changes by \(O(b/K)\) from that of \(\pi^*\) conditional on size below \(b\). The residual tilt has variance bounded above and below by positive constants throughout this short interpolation, so its tilt change is \(O(b/K)\) and divergence \(O((b/K)^2)\) by the second derivative of its log partition. Also \(bs_1/n\le1/26+o(1)\) and is bounded away from zero. Since \(A g(1/26)/(1/26)<.07\), \(s_1\) is strictly inside the annealed feasible range of I. For iid counts \(T=\mu_b+O(L\sqrt{\mu_b})\) the difference of the two log count expectations is \[
       \log\big((T)_{s_1}/\mu_b^{s_1}\big)
                 =O(s_1^2/\mu_b+s_1 L/\sqrt{\mu_b})=o(n/b).
\] By \hyperlink{eq1-5}{I~(5)} the iid truncated log sum is at least \(L_b-o(n/b)\) with high probability. The same holds with independent indicators by the count conditioning in III, and on the actual graph by the smooth comparison \hyperlink{eq3-4}{III~(4)}, using for instance a transition band \(n^{.6}=o(n/b)\). We can use just size \(b\) for this lower bound.

To justify uniformity, take a deterministic grid on (4) of mesh at most \(n/L^5\) and cardinality \(O(L^5)\). The failure probabilities above on that grid are summable by a union bound: the count and first-moment tails are superpolynomial, \hyperlink{eq1-5}{I~(5)} has exponential saving in a positive power, and the comparison costs \(O(n^{-.30+o(1)})\) per point. For the size-\(a\) count event only a single global Markov bound is needed. Between adjacent points all relevant logs move by \(O(n/L^3)=o(n/b)\) by the slope bound. Empty sums on the large-size side simply contribute nothing. This proves the asserted cutoff with an exponentially small ratio.

\hypertarget{ss4-4}{}\subsection{4. Inverting the random log}\label{aux4-inverting-the-random-log}

Write \(K_\circ\) for the truncated root in (2). At every deterministic \(K\) in (4), \hyperlink{eq3-5}{III~(5)} applies to \(F_K\) with \(\gamma=(1-\varphi)/2\). This assertion is uniform over such \(K\) in the sequential sense: all estimates hold if one chooses any deterministic sequence in the bracket. The deterministic centers may vary with \(K\).

Let \(k_n\) be a median of \(K_\circ\), which is eventually inside the bracket. On the root location event of \hyperlink{ss8-1}{VIII~§1}, of probability tending to one, \(F_{K_\circ}=0\) and the truncated log has slope \((1+o(1))aL\). Thus with probability at least \(1/2-o(1)\), \(F_{k_n}\) is at most \(1\), and with probability at least \(1/2-o(1)\) it is at least \(-1\). Its concentration about a deterministic center at scale \(n^{\gamma+\epsilon/2}\) forces that center to have magnitude at most \(1+n^{\gamma+\epsilon/2}\). Hence for every small fixed \(\epsilon>0\), \[
                  \Pr(|K_\circ-k_n|>n^{\gamma+\epsilon})\to0.
\] For an arbitrary deterministic interval of length \(n^{\gamma-\epsilon}\) intersecting the bracket, take any deterministic point \(K\) in that intersection. A root in the interval then implies \(|F_K|\le1+O(aL)n^{\gamma-\epsilon}\) on the same high-probability event. The second part of \hyperlink{eq3-5}{III~(5)} at exponent \(\gamma-\epsilon/2\) makes this probability \(o(1)\). Intervals outside the bracket have negligible mass as well. Transferring from the root to \(\chi(G_n)\) by (2) costs strictly less than \(n^{\gamma-\epsilon}\) for all sufficiently small \(\epsilon\), which suffices by monotonicity. This proves the desired two exponents when \(0<\varphi\le1/3\).

\hypertarget{ss4-5}{}\subsection{5. The other phases and the quantifiers}\label{aux4-the-other-phases-and-the-quantifiers}

For \(1/3<\varphi\le1/2\) the scales \(w_a,w_b\) in \hyperlink{eq9-1}{IX~(1)} have exponents \(\varphi/2\) and \((1-\varphi)/2\), respectively. Indeed \(w_a=(1-\phi)\sqrt{\mu_a}/a\) and \(w_b\) is the top-class count of order \(n/a\), divided by \(\sqrt{\mu_b}\) and by \(aL\). Their Euclidean norm has the desired exponent, also at \(\varphi=1/2\). Apply \hyperlink{eq11-15}{XI~(15)} on that scale. For \(1/2<\varphi<1\), \hyperlink{eq10-4}{X~(4)} gives a normal limit on the single scale \(w_a\). These are the respective regimes of the Gaussian comparisons of \cite[(5.1), (4.1)]{HHKK} used here. Tightness and continuity give the upper and lower window assertions, respectively. At \(\varphi=0,1\) the upper bound follows by \hyperlink{vertexbound}{revealing vertex edge batches}. For the lower bound use the planting argument of \hyperlink{ss8-6}{VIII~§6}.

Finally on \textbf{every} subsequence one can pass to a further subsequence with \(\phi\to\varphi\in[0,1]\). There \(\lambda\to\max(\varphi,1-\varphi)/2\). The just-proved bounds with a smaller fixed slack give (B) by contradiction. For the upper side center at a median of the chromatic number itself, since a deterministic interval with mass above one half contains every median. Thus for every fixed \(\epsilon>0\) the interval of radius \(n^{\lambda+\epsilon}\) at this median has mass tending to one on the full sequence. A slow diagonal choice \(\epsilon\downarrow0\) proves the claimed \(o(1)\) exponent. The two sides do not require the same choice of a deterministic center.

\clearpage
\hypertarget{part5}{}\section{Conditional avoidance at the transition}\label{aux5-zigzag-v.-a-conditional-avoidance-calculation-at-the-transition}

This expands and, for the single-term normalization, modifies the calculation used in \href{https://hexagonmath.org/pdf/2611.00582v1\#page=5}{HHKK v1}, pp.~5, 8, at \(\phi\to1/3\). An extra normalization occurs because every exposed independent class of size \(c=b-1\) must have no extension by a single vertex, except for already recorded labels. Its log magnitude is only \(O(\log n)\), but it cannot be discarded at relative accuracy \(1+o(1)\).

Use \(p=q=1/2\), \(L=\log n\), \(b=\lfloor\alpha_0\rfloor-1\), \(Q=\binom b2\), \(m=\binom nb q^Q=n^{4/3+o(1)}\), \(\kappa=mQ/\binom n2=n^{-2/3+o(1)}\). The exact family \(Y\) of independent \(b\)-sets reveals the internal pairs \(H\) of its members absent. On all other pairs use the product law conditioned on \(D\), the event that no further \(b\)-set is independent. All bounds below hold on a single event of probability \(1-o(1)\) in \(Y\). In particular, an adaptive choice of residue \(V\) is permitted.

\hypertarget{ss5-1}{}\subsection{1. Statements}\label{aux5-statements}

Let \(V\) be a residue of size \(x\ge(.95-o(1))n\), with \(N=\binom x2\); let \(\pi\) be a partition of \(V\) into classes of sizes at most \(c\), \(I_\pi\) its internal pairs, \(f=|I_\pi|\), \(h=|I_\pi\cap H|\), \(k_c\) the number of size-\(c\) classes. Define \[
 \begin{gathered}\theta=f/(qN),\quad W_V=\exp\{\theta(M_V-pN)\},\quad
 B=p f^2/(qN),\qquad
 \\ \lambda_V=f|H[V]|/N,\qquad \xi=k_c(n-c)q^c.\end{gathered}\tag{\hypertarget{eq5-1}{1}}
\] where \(M_V\) counts present edges. All logarithms are natural. \(\xi=\Theta(L)\) for \(k_c\asymp n/L\), since \(q^c=\Theta(L^2/n^2)\). We use \(\mathbb E_Y\) for graph expectation conditional on \(Y\).

For every partition, including those on smaller residues, \[
 \Pr_Y(\pi\text{ proper})\le q^{f-h}\exp\{-\kappa(f-h)+o(1)\}.       \tag{\hypertarget{eq5-2}{2}}
\]

Call a partition admissible if it uses at most \(n^{2/5}\) internal holes (pairs of \(H\)), at most one per class and per supporting base as defined below, and does not use a missing hull pair. For any fixed profile the uniform placement measure satisfies \[
 \mathbb E_\pi[\mathbf1_{\rm adm}2^h]=(1+o(1))e^{\lambda_V}.
\] On admissible partitions, \[
 \mathbb E_Y[\mathbf1_{\pi\ {\rm proper}}W_V]
  \le q^f2^h\exp\{-B/2-\lambda_V-\xi+o(1)\}.                       \tag{\hypertarget{eq5-3}{3}}
\] This holds with equality up to the indicated error after dropping \(o(1)\) mass under the normalized admissible placement measure weighted by \(2^h\). The upper bound is uniform, not just an average. The same assertion for \(W_V^\ell\), \(1/2\le\ell\le2\), replaces \(-B/2-\lambda_V\) by \(B(\ell^2/2-\ell)-\ell\lambda_V+(\ell-1)\kappa f\).

For two admissible partitions of the same profile on \(V,V'\), put \(C=V\cap V'\), \(N_C=\binom{|C|}2\), \(g=|I_\pi\cap I_{\pi'}|\), and \(f_{1,C},f_{2,C}\) their respective numbers of internal pairs in \(C\). Suppose the nontrivial intersection cells (of size at least two) have at most \(n^{9/20}\) vertices in total. Then \[
 \begin{split}
 \mathbb E_Y[\mathbf1_{\pi,\pi'\ {\rm proper}}W_VW_{V'}]
 \le{}&q^{2f-g}2^{h+h'}\exp\{-B-\lambda_V-\lambda_{V'}-2\xi\\
 &\hspace{20mm}-p\theta(f_{1,C}+f_{2,C}-2g)+pq\theta^2 N_C+o(1)\}.
 \end{split}                                                       \tag{\hypertarget{eq5-4}{4}}
\] Thus the extension normalizer cancels from the sparse second-moment ratio. Without the cell-count hypothesis one may drop \(-2\xi\) and add \(\kappa g\) on the right in the exponent. When only one weight is kept, conditional on that partition being proper under its weighted law the cost of imposing the other partition is at most \(q^{f-g-h'}\): the remaining law is a positively tilted product law conditioned on an increasing event in present edges.

\hypertarget{ss5-2}{}\subsection{2. Geometry and the size of the list of possible extra labels}\label{aux5-geometry-and-the-size-of-the-list-of-possible-extra-labels}

The needed geometry is recorded here with counting details. Merge the \(b\)-sets meeting in \(b-1\) points into a hull of size \(b+1\). Such a hull is complete in \(H\) or has just one missing pair; in the latter case that pair has to be \textbf{present} in the exact conditional graph. Bases are the hulls and the remaining single labels.

With high probability there are at most \(n^{4/3+o(1)}\) labels and \(n^{1/3+o(1)}\) hulls. The components for pair-overlap among bases consist of a single hull or at most three single labels meeting pairwise in at most two points. To see this, use the two-label count of \hyperlink{ss3-2}{III~§2}. Intersections \(3,\ldots,b-2\) have total expectation \(o(1)\) by the same ratio with these endpoints, and intersections \(b-1\) have total expectation \(n^{1/3+o(1)}\). Given two such close labels, an additional label not contained in their union that meets the union in at least two points has conditional expected count at most \[
 \sum_{j=2}^{b-1}\binom{b+1}j\binom n{b-j} q^{Q-\binom j2}
 \le n^{-2/3+o(1)}
\] by the same endpoint bounds. A connected list of four ordinary labels has first moment at most \(m(n^{-2/3+o(1)})^3=o(1)\): grow a spanning tree, paying at most three restored pair probabilities at each step. Distinct components have disjoint required pair sets, so product probabilities apply to any specified witnesses from different components. Restrictions enforcing disjointness may then be dropped from numerical upper bounds.

We also use the following simultaneous facts.
\begin{itemize}\tightlist
\item \(\Delta_H\le n^{1/3+o(1)}\). Indeed \(r\) distinct components incident with a vertex supply \(r\) label representatives, costing at most \((mb/n)^r/r!\), and each component contributes \(O(b)\) neighbors there.
\item Every vertex outside a base has boundedly many neighbors in it. For a designated base and exterior vertex, each further component realizing such an adjacency costs at most \(O(mb^3/n^2)=n^{-2/3+o(1)}\). Ten distinct components suffice for the union bound. Each contributes boundedly many neighbors by the intersection bounds, also for the base's own component.
\item For every pair of vertices the common neighbors outside the bases containing both are bounded in number. A witness through two distinct components costs at most \(O(n(mb^2/n^2)^2)=n^{-1/3+o(1)}\) for fixed endpoints. Ten witnesses using disjoint components are excluded simultaneously. A single component touching both endpoints costs \(n^{-2/3+o(1)}\) (one label through both, or a connected list of at most three through them, by symmetry of the union and the preceding tree count), so there are boundedly many such components; within each, common neighbors outside the supporting bases lie in intersections of distinct bases and are bounded. For the two-component witnesses a fixed component participates in boundedly many choices of the central vertex, by the exterior adjacency bound applied to its bases, excluding supporting bases. Greedy extraction now suffices.
\item The graph of pairs supported by more than one base has bounded maximum degree. Each incident nontrivial ordinary component through a fixed point costs \(n^{-1/3+o(1)}\), by the ordinary pair count and symmetry, and supplies at most three multiply supported pairs.
\end{itemize}

For a \(b\)-set \(T\notin Y\) let \(h_T=|H[T]|\) and \(p_T=q^{Q-h_T}\). For any graph \(F\) on the free pairs with \(\Delta_F=O(b)\) and containing no missing hull pair we claim \[
 \sum_{T\notin Y:h_T>0}p_T\le n^{2/3+o(1)},\qquad
 \sum_{T\notin Y:h_T>0,\ |F[T]|>0}p_T=o(1).                      \tag{\hypertarget{eq5-5}{5}}
\] Here and below claims with \(F\) need no separation between its edges.

For the proof sample a uniform \(b\)-set and expand \(2^{h_T}-1\) over nonempty marked subsets of \(H[T]\). For \(h_T>0\) this controls \(2^{h_T}\) within a factor two. A connected marked support on \(j\) vertices pays \((b)_j/(n)_j\) for inclusion, and its mark multiplicity is at most \(2^{e_H}\), with \(e_H\) the number of edges induced on the support. Disjoint support costs multiply as upper bounds, by sampling without replacement. Put \(M\) equal to the maximum intersection of this support with a base. Summing the common-neighbor bounds gives \[
 2e_H^2/j-e_H\le M e_H+O(j^2),\qquad e_H\le Mj/2+O(j^{3/2});
\] multiply supported pairs contribute at most \(O(j^2)\) by their degree bound. For \(M\le .55b\) the number of connected supports is at most \(n(4\Delta_H)^{j-1}\) by ordered rooted trees. Thus the summed activity at fixed \(j\) is at most \(n^{-(2/3)(j-1)+o(1)}\) for bounded \(j\), and \(n^{-(2/3)(j-1)+.55j+o(j)}\) for growing \(j\). In particular \(j\ge4\) contributes \(n^{-2+o(1)}\) in this range.

For \(M>.55b\) the inside activity is bounded by \[
 |Y|\binom{b+1}M (b)_M 2^{\binom M2}/(n)_M.
\] This is \(n^{o(1)}\) at \(M=b\) and decreases by a factor \(n^{-1+o(1)}\) at each of the first two downward steps; further steps decrease it by at least a power of \(n\) since \(2^{.55b}=n^{1.1+o(1)}\). Adding \(r=j-M\) outside vertices by connected growth costs at most \[
 \big(O(j b\Delta_H/n) 2^{r/2+O(1)}\big)^r
\] by the exterior adjacency bound. This is \(n^{-2/3+o(1)}\) for \(r=1\) and at most \(n^{-(.21-o(1))r}\) in general. A support with \(M=b\) forces \(T\) to be a label or part of a hull; the nonlabels here cost at most \(n^{1/3+o(1)}\) in the original sum and never meet \(F\). Thus, excluding these, size two gives activity \(n^{-2/3+o(1)}\), size three \(n^{-4/3+o(1)}\), and size \(b-1\) inside a base \(n^{-1+o(1)}\). All other connected activities sum to at most \(n^{-5/3+o(1)}\). Explicitly, for \(M=b-1\) only \(r=0,1\) are possible; \(r=1\) gives \(n^{-1-2/3+o(1)}\). For \(.55b<M\le b-2\) the inside factor alone is at most \(n^{-2+o(1)}\), and the outside factors for \(r\ge0\) sum to \(1+o(1)\). For \(M\le .55b\) and \(j\ge4\) the previous \(n^{-2+o(1)}\) applies. Multiplying the exponential series of activities minus one by \(m\) proves the first estimate.

For the second, requiring an \(F\)-edge touching a vertex outside the supports gains \(n^{-1+o(1)}\) from uniform completion. It remains only to consider supports of total activity at least order \(n^{-4/3-o(1)}\), by the same convergent series. A pair or a single large inside support cannot contain such an edge. In a size-three support an \(F\)-edge closes a two-edge path; there are \(O(|F|)\) possibilities by the common-neighbor bound, giving activity \(n^{-2+o(1)}\). For two pair supports joined by \(F\), choose the joining edge in \(|F|\) ways and one hole-neighbor of each endpoint in at most \(\Delta_H^2\) ways; inclusion of the four distinct vertices costs \((b)_4/(n)_4\). This gives activity \(n^{-7/3+o(1)}\). The remaining products of at least two components cost at most \(n^{-5/3+o(1)}\) altogether, since a pair and a large inside component already give \(n^{-2/3-1+o(1)}\), and three or more components give \(n^{-2+o(1)}\). Thus the second sum in (5) is at most \(m n^{-5/3+o(1)}=n^{-1/3+o(1)}\), even after multiplication by \(Q\).

\hypertarget{ss5-3}{}\subsection{3. Conditional hazards, with no volume error}\label{aux5-conditional-hazards-with-no-volume-error}

Let \(\mathbb P_{\mathbf t}\) be the product law on free pairs with present odds multiplied by \(e^{t_e}\), \(0\le t_e\le O(L/n)\). Specifying absences on any \(O(b^2)\) free pairs changes their product probability by a relative \(O(L^3/n)\) from the untilted value. We first prove \[
 \log \frac{\mathbb P_{\mathbf t}(D)}{\mathbb P_{\mathbf0}(D)}
                        =p\kappa\sum_{e\notin H}t_e+o(1).             \tag{\hypertarget{eq5-6}{6}}
\] We use the following elementary conditional hazard bounds for product absence events \(A_i\). Conditional on avoiding a list of other events, the probability of \(A_i\) is at most its product probability by Harris, and is at least \[
 \Pr(A_i)-\sum_{j:\,A_j\text{ shares a free pair with }A_i}\Pr(A_i A_j),
\] where the sum is over the list. Indeed first condition on avoiding just the nonneighbors, preserving \(\Pr(A_i)\), subtract the neighboring hits by the union bound and Harris, then use a denominator at most one.

For a free edge \(e\), let \(\eta_e\) be the conditional probability of some further label through \(e\) if it were absent, conditioning on no further labels avoiding that pair. If \(p_e,q_e\) denote the two tilted probabilities, the derivative of \(\log\mathbb P_{\mathbf t}(D)\) in \(t_e\) equals \(p_eq_e\eta_e/(1-q_e\eta_e)\), by exposing this coordinate last. We have \[
                    \sum_{e\notin H}|\eta_e-2\kappa|\le n^{2/3+o(1)}.
\] For the upper estimate use the union bound and Harris, summing (5) with at most \(Q\) choices per label. For the lower retain only candidates with no \(H\)-pair, losing at most the same total mass (fully forced labels do not involve \(e\)). For the hazard errors sum over one arbitrary further label \(T\) and another, hole-free candidate \(S\) meeting it in \(j\in[2,b-1]\). For fixed \(T\) the sum of \(q^Q 2^{\binom j2}\) over these \(S\) is at most \(n^{-2/3+o(1)}\) by the two-label bound. Multiplying by \(\sum p_T\le O(m)\) and \(O(Q)\) covers both the conditioning list and earlier candidates through \(e\); deleting the required pair changes the joint bound by at most a factor two. The \(O(L^3/n)\) relative change is harmless. The derivative is uniformly Lipschitz in \(\eta_e\in[0,1]\), and its value at \(2\kappa\) is \(p\kappa+O(\kappa^2+\kappa L/n)\). Integrating proves (6).

For forcing the free pairs \(F\) absent, divide \textbf{both} avoidance probabilities by the probability of \(D_0\), avoidance of the candidates not using any \(F\)-pair. This event does not see the forced coordinates. Call a candidate generic if it has no \(H\)-pair and exactly one \(F\)-pair. In the denominator (no forcing), given \(D_0\), the log probability of avoiding the rest is \[
                             -\kappa|F|+o(1).                       \tag{\hypertarget{eq5-7}{7}}
\] Indeed the total generic product mean is \(\kappa|F|+o(1)\): the total contribution of \(H\)-touching candidates through \(F\) is \(o(1)\) by (5) (the proof saves a power even after multiplication by \(Q\)), and two \(F\)-pairs cost at most \(m n^{-2+o(1)}\) by \(\Delta_F=O(b)\). The nongeneric product mean in this denominator is \(o(1)\). The lower probability bound follows by Harris and the product of individual avoidance probabilities. For the upper probability bound order the generic candidates after \(D_0\) and use the conditional hazard lower bound above. The same argument works with \(F\) forced, when the generic mean is \(2\kappa|F|+o(1)\).

Here is the key saving in both upper bounds. Generic against generic costs \(o(1)\), since \[O(n^{1/3+o(1)} n^{-2/3+o(1)})=o(1),\] by the two-label bound, also after deleting one pair per event. Against a fixed \(T\) from \(D_0\) one gains a \textbf{further} \(n^{-1+o(1)}\) in the two-label bound: conditional on intersection size \(j\) and the prescribed points of \(T\), the remaining \(b-j\) random points must realize an \(F\)-pair since \(T\) has none. Consequently the total cost is at most \[O(m)n^{-2/3-1+o(1)}=o(1).\] The conditional hazards apply to all generic events even when some of the terms in \(D_0\) individually have large probabilities.

Subtracting (7) now gives \[
 \log\frac{\mathbb P_{\mathbf t}(D\mid F\text{ absent})}
                {\mathbb P_{\mathbf t}(D)}
                   \le -\kappa |F|+o(1).                           \tag{\hypertarget{eq5-8}{8}}
\] When the numerator is zero take its log as \(-\infty\); this applies in particular if \(F\) contains a missing hull pair. Equation (2) follows.

\subsubsection{A direct upper estimate for the untilted first moment}\label{aux5-a-direct-upper-estimate-for-the-untilted-first-moment}

For the lower comparison in VIII, an error of \(o(n^{1/4})\) in the exponent suffices. Here is a shorter calculation at that precision, which also gives an exact finite inequality. Let \(F\) consist of the free pairs required absent, and order the generic candidates \(S\) arbitrarily. For every \(b\)-set \(T\) put \(p_T=2^{-|I_T\setminus H|}\) with \(I_T=\binom T2\). Write \[
 L(S)=\sum_{T\ne S,\ |S\cap T|\ge2}2p_T2^{\binom{|S\cap T|}2}.
\] Given \(Y\), process the generic candidates successively. Keep graphs in which every processed \(T\) has at least one present pair of \(I_T\setminus F\). At every step, adding any set of free pairs preserves the conditions. Thus a particular set of \(r\) free pairs is absent with probability at most \(2^{-r}\) on the current list, by counting extensions.

For the next \(S\) let \(e\) be its unique \(F\)-pair and put \(A=I_S\setminus\{e\}\). In at least half the graphs on the list, \(e\) is present. Delete \(A\). If a graph with \(e\) present falls off the list, some \(T\ne S\) meeting \(S\) in at least two vertices must have lost its last required present pair. For this to happen all pairs of \(I_T\setminus(H\cup A)\) must have been absent, with the possible exception of the one \(F\)-pair when \(T\) was already processed. The fraction lost is therefore at most \(L(S)\). Each resulting graph has at most \(2^{Q-1}\) preimages. Thus a fraction at least \(2^{-Q}(1-2L(S))\) of the current list already misses \(A\) and is removed when processing \(S\). This counting argument works even for an empty list.

If \(F\) is absent, every generic candidate must satisfy the additional condition. Apply the free-pair bound once more on the final list. Multiplying the successive factors and using \(1+z\le e^z\) gives \[
 \Pr_Y(F\text{ absent})\le
 2^{-|F|}\exp\left\{2^{-Q}\sum_{S\text{ generic}}(2L(S)-1)\right\}.
\] \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Hazard.lean}{Hazard.lean} proves this inequality as \nolinkurl{Replica.Hazard.conditional}. The estimates on the exponent are a separate step. This argument uses the original conditional graph law and does not address the positive edge tilts.

\subsubsection{A product estimate for the first bound of (5)}\label{aux5-a-product-estimate-for-the-first-bound-of-5}

For the untilted upper estimate alone one can avoid the common-neighbor and connected-support estimates. Work on the good event of \hyperlink{constructing-the-bases}{VIII, constructing the bases}, with the product bound for bases proved there. Write \(a=1+\delta\) for the exponent of \(m\) in this calculation. Fix a \(b\)-set \(T\) and use \[
 z(U)=\mathbf1_{U\ne T}\left(2^{\binom{|U\cap T|}2}-1\right).
\] If \(T\notin Y\), no base equals \(T\). When \(h_T>0\) the product \(\prod_{U\in\mathcal B(G)}(1+z(U))\) is at least \(2^{h_T}\), since the bases cover all holes. Consequently twice the product minus two bounds \(2^{h_T}\mathbf1_{T\notin Y,\ h_T>0}\) in every case. Expand over nonempty subfamilies. The expectation of the product minus one restricted to the good event is at most \[
 \exp\left(\sum_{U\in\mathcal U} z(U)p(U)\right)-1.
\] Here \(p(U)=c2^{-\binom{|U|}2}\) is the payment from VIII. Intersections of sizes \(2\) through \(b-1\) contribute at most \(n^{a-2+o(1)}\) to the exponent there, by the truncated slot estimate in VIII. The only other contribution is at most \(c(b+1)\mu_{b+1}/m=n^{-1+o(1)}\) from supersets of size \(b+1\). Multiplication by \(2^{-Q}\), summation over \(T\) and Markov's inequality give \[
 D=\sum_{T\notin Y,\ h_T>0}p_T\le n^{2a-2+\epsilon}
\] with high probability for every fixed \(\epsilon>0\).

Let \(B=2^{-Q}\#\{S\text{ generic}\}\). For the hole-free terms in \(L(S)\) sum over \(T\) first. For the other terms sum over \(S\) first, noting that no member of \(Y\) can share a pair with a generic \(S\). The same truncated slot sum bounds each inner sum after the exchange, giving the exponent bound \(-B+4(B+D)n^{a-2+o(1)}\). \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Dirt.lean}{Dirt.lean} proves \texttt{Hazard.dirt\_rare} and \texttt{Hazard.debit\_bound}. This suffices for a power-saving error once \(B\) has been compared with \(\kappa|F|\). The sharper mixed estimate in (5) remains relevant for the relative second moment.

\subsubsection{Counting the generic candidates}\label{aux5-counting-the-generic-candidates}

Take \(F=I_\pi\setminus H\), with \(k\le n\) blocks. Counting all incidences of \(F\) with \(b\)-sets gives \(\kappa|F|\) after multiplication by \(2^{-Q}\). Every incidence of a pair \(f\) in a nongeneric set has a second pair \(e\ne f\) in \(F\cup H\). For fixed \(e\), at most \(2b^2\) choices of \(f\in F\) meet it, since each endpoint lies in at most one class. The remaining choices number at most \(nb^2\). The set must contain at least three or four prescribed points respectively. Hence \[
 0\le \kappa |F|-B\le |F\cup H|\,m
     \left(2b^2(b/n)^3+nb^2(b/n)^4\right).
\] \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Generic.lean}{Generic.lean} gives this bound as \texttt{Hazard.budget\_bounds} and combines it with the preceding estimate as \texttt{Hazard.upper}. In particular, at \(a=4/3\), using \(|Y|\le n^{1.36}\) and \(D\le n^{.7}\), the total additive error in the exponent is \(O(n^{.04})\).

\hypertarget{cancellation-in-the-residual-placements}{}\subsubsection{Cancellation in the residual placements}\label{aux5-cancellation-in-the-residual-placements}

Write \(c=\kappa\) in this calculation, \(x=|V|\), \(k\) for the number of residual blocks, and \(\tau\) for the error just bounded. Take \(z\) with \(2b\tau\le zn\). Since \(bk\ge x\ge n/2\), the conditional survival bound for a partition with \(f\) internal pairs of which \(h\) are holes is at most \[
 2^{-f}e^{zk-cf}(2e^c)^h.
\] This suggests giving each block of size \(j\) the additional multiplier \(e^{z-c\binom j2}\) and using mark activity \((2e^c)^m-1\) on a nonempty support with \(m\) holes. For support size \(s\le j<b\), \[
 (2e^c)^m-1\le(2^m-1)e^{2cm}\le (2^m-1)e^{rs/2}
 \qquad(cb\le r/2).
\] Use the denominator estimate of VIII at half of each of the two slack parameters \(r\) and \(.001\). With \(r\le.001\) the factor \(e^{rs/2}\) fits inside the original prices, so all previous support estimates still apply.

Let \(W\) bound \(n\bigl||H[V]|/\binom{x}{2}-\kappa\bigr|\) uniformly for \(x\ge n/2\). By \hyperlink{eq8-2}{VIII~(2)} we can take \(W=n^{1/6+o(1)}\) with high probability. Thus \(|H[V]|/\binom x2\le c+W/n\). For the small price the pair contribution is at most \[
  |H[V]|(j)_2e^{2r}/x^2\le c\binom j2+(4rc+2W/n)b^2
\]
using \(e^{2r}\le1+4r\). The block multiplier cancels the leading term after \(1+y\le e^y\). For the large price the coarse pair estimate continues to suffice. \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Cancellation.lean}{Cancellation.lean} proves the finite residual estimate as \nolinkurl{Hazard.control} under the explicit inequalities in \nolinkurl{Hazard.Ready} and graph conditions in \nolinkurl{Hazard.Typical}.

\hypertarget{ss5-4}{}\subsection{4. Extension stars in the forced numerator}\label{aux5-extension-stars-in-the-forced-numerator}

Now take \(F\) to be the free internal pairs of one admissible partition, or the union for two admissible partitions satisfying the cell-count hypothesis. In (8) we can subtract \(\xi\) or \(2\xi\) respectively, up to \(o(1)\). To prove this, retain a second list of events alongside the generic list in the forced numerator. For each class \(U\) of size \(c\) with no internal \(H\)-pair choose every vertex \(v\notin U\) having no pair to \(U\) in \(H\cup F\). The event that \(U\cup\{v\}\) is independent is now specified by just its star of \(c\) free edges; its probability is \((1+O(L^3/n))q^c\). There are \(n-c-O(b(\Delta_H+\Delta_F))\) choices per retained class. Classes lost to holes or duplication between the two lists number at most \(O(n^{9/20})\), so the claimed mean is obtained. Different retained classes yield different candidate events: a second size-\(c\) class in the same \(b\)-set would have a forced internal pair from \(v\) to \(U\).

The additional joint-probability costs in the hazard bound are \(o(1)\).
\begin{itemize}\tightlist
\item A candidate in \(D_0\) contains at most one point of each retained class, and a generic candidate at most two. For a fixed such candidate there are \(O(b^2)\) adjacent retained stars, as the center and one leaf belong to the candidate. Thus their total cost is at most \(O(m b^2 q^c)\) up to constant factors.
\item Distinct centers have at most one common pair; a star has only \(O(b)\) such neighbors. With the same center, distinct intersecting classes come from different partitions. A one-point intersection costs at most \(O(n^2 q^{2c})\) in total (at most \(n\) such cells, \(n\) centers). For cells of size at least two the total is at most \(O(n^{1+9/20}q^c)\), still \(o(1)\).
\end{itemize}

For the complementary bound on the forced numerator for \textbf{one} partition, it suffices that the total product probability of nongeneric candidates through \(F\) other than extensions of \(c\)-classes is \(o(1)\), counting additionally all candidates with \(h_T>0\) even if extensions. In fact hole-free extensions have total product probability at most \(\xi+o(1)\), and the sum of their squared probabilities is \(o(1)\). The conditional lower bound is then just Harris. We establish the required estimate in weighted placement mean next.

\hypertarget{ss5-5}{}\subsection{5. Placement with holes}\label{aux5-placement-with-holes}

For a uniform placement expand \(2^h\) over subsets of internal holes. On admissible placements each marked edge occupies its own class and uses distinct endpoints. An ordered list of \(r\le n^{2/5}\) such edges has placement probability at most \((2f)^r/(x)_{2r}\), so the sum is at most \((1+o(1))e^{\lambda_V}\). For the reverse bound use the same exponential series, equivalently draw \(r\) Poisson with mean \(\lambda_V\le n^{1/3+o(1)}\), choose holes independently uniformly from \(H[V]\) and independently choose ordered internal slot pairs uniformly. With probability \(1-o(1)\) the marked edges are disjoint, from different bases, and use distinct classes: the expected collision cost is bounded by \[
 O\big(\lambda_V^2[(\Delta_H+b^2)/|H[V]|+b^2/f]\big)=o(1).
\] Terms with zero denominator are omitted, and each hole has only boundedly many supporting bases. Also \(r\le n^{.36}\) with high probability. In completing the random placement, an additional internal hole incident with a prescribed vertex or in a prescribed class costs at most \(O(r\Delta_H b/n+r|H|b^2/n^2)=o(1)\). Two additional internal holes sharing a class cost \(O(n\Delta_H^2 b^2/n^2+|H|^2 b^3/n^3)=o(1)\); two from the same base cost at most \(O(|H| b^4/n^2)=o(1)\), and a new one using a marked base costs \(O(rb^3/n)=o(1)\). The expected number of new internal holes is \(n^{1/3+o(1)}\) or less, and the expected number of internal missing hull pairs is \(o(1)\) (two prescribed points in the same class form an actual hole). This proves the normalization following (2).

For any fixed positions of the points of \(T\cap V\), let \(R\) count the internal pairs among these positions and \(h_0\) the internal holes among them. The conditional expectation of \(\mathbf1_{\rm adm}2^h\) is at most \((1+o(1))e^{\lambda_V}2^{h_0}\). Indeed the expansion on wholly unassigned pairs is bounded exactly as above, with the denominator shortened by \(O(b)\) positions; the activities with one assigned endpoint sum to \(O(b^2\Delta_H/n)=o(1)\). The falling-factorial corrections stay \(1+o(1)\) up to the admissible cutoff. Since \(|F[T]|=R-h_0\), for terms with \(|F[T]|\ge1\) the factor \(2^{h_0}2^{|F[T]|}\) is exactly \(2^R\).

Here are the needed uniform placement estimates: \[
 \mathbb E[2^R\mathbf1_{R\ge1}]\le n^{-1+o(1)},\qquad
 \mathbb E[2^R\mathbf1_{\{R\ge2,\,\text{no class contains }c
                           \text{ of the points}\}}]\le n^{-2+o(1)}. \tag{\hypertarget{eq5-9}{9}}
\] For clarity, bound by summing over disjoint groups of \(i\ge2\) points actually sharing a class. Each group costs at most \[
  A_i=\binom bi\left(\sum_{U\in\pi}(|U|)_i\right)
                      2^{\binom i2}/x^i ,
\] with a single \(1+o(1)\) correction for the denominator since at most \(b\) points are placed. If applying upper bounds for the sum over classes one can use \(x(c-1)_{i-1}\). Then \(A_2\le n^{-1+o(1)}\), \(A_3\le n^{-2+o(1)}\), \(A_c\le n^{1+o(1)}/\mu_c(x)\le n^{-1.18+o(1)}\), \(A_{c-1}\le n^{1+o(1)}/\mu_{c-1}(x)\le n^{-2.18+o(1)}\). Here \(-A\log(.95)<.15\), with \(A=2/\log2\) as in IV. The intervening terms are bounded by the endpoints using consecutive ratios \(2^i(b-i)(c-i)/[(i+1)x]\), below one in the first two fifths, increasing across the middle fifth, and above one in the last two fifths for sufficiently large \(n\). Summing the exponential series of groups proves (9), because two internal pairs require two groups or a group of size at least three.

For \(h_T>0\) the first estimate in (9) multiplied by (5) gives \(o(1)\) for the weighted mean of the nongeneric terms in question. For \(h_T=0\) the second estimate multiplied by \(m\) gives \(o(1)\). Thus outside a set of weighted placement mass \(o(1)\) their sum is \(o(1)\) by Markov. This proves the complementary bound in §4 uniformly for the stated tilts.

\hypertarget{ss5-6}{}\subsection{6. Edge tilt and cancellation}\label{aux5-edge-tilt-and-cancellation}

Use \(t_e=\theta\mathbf1_{e\subset V}\), or the sum of the two corresponding fields, also assigning this formal value to holes. For the free forced pairs \(F\) the conditional log expectation of the weight times their absence indicator equals \[
 \begin{split}
  |F|\log q &-p\sum_{e\in F}t_e+\frac{pq}2\sum_e t_e^2
          -p\sum_{e\in H}t_e+p\kappa\sum_e t_e\\
  &+\log\frac{\mathbb P_{\mathbf t}(D\mid F\text{ absent})}
                     {\mathbb P_{\mathbf t}(D)}+o(1).              
 \end{split}\tag{\hypertarget{eq5-10}{10}}
\] Indeed multiply the free-edge odds normalizers, apply (6), and impose the forced pairs in the tilted product law. Errors from the cubic term, the \(O(t_e^2)\) forcing correction and adding back holes in the quadratic and \(\kappa\) sums are \(o(1)\) since \(t_e=O(L/n)\), \(|F|=O(nL)\) and \(|H|\le n^{4/3+o(1)}\).

In the single formula the hole and \(\kappa\) tilt terms combine to \(-p\theta(|H[V]|-\kappa N)=-\lambda_V+\kappa f\). This cancels \(-\kappa f\) from (8); \(\kappa h=o(1)\). The free linear and quadratic terms give \(-B/2+o(1)\). Including the extension cost from §4 gives (3), and scaling the field by \(\ell\) gives the stated variant. In the two-term formula the cross terms are exactly those displayed in (4), up to \(O(\theta(h+h'))=o(1)\); \(\kappa g=o(1)\) in the sparse case since \(g\le b n^{9/20}\). Without sparsity use only (8). This proves all assertions.

\textbf{Use in a second moment.} One can multiply each weight by \(e^\xi\), a deterministic factor at the fixed profile. In the sparse-pair calculation this does not change the ratio; on other pairs it costs at most \(O(L)\) in the log. For a truncation at \(\log W_V\le n^{1/5}\) it suffices, by the \(\ell=2\) bound, that \(|\lambda_V-\kappa f|\le n^{1/6+o(1)}\), the uniform residue discrepancy used in HHKK §3. The proof of (2)--(4) itself did not need that discrepancy estimate.

\clearpage
\hypertarget{part6}{}\section{Large intersections on different residues}\label{aux6-zigzag-vi.-large-intersections-without-conditioning-the-missing-slots}

This gives an alternative near-identity and middle-overlap proof for the cap comparisons of \href{https://hexagonmath.org/pdf/2611.00582v1}{HHKK §§3--5}. It uses the profile and overlap viewpoint of \href{https://arxiv.org/pdf/2306.07253v3}{Heckel--Panagiotou §§4,6,7}. In particular two residues can be different. We do \textbf{not} condition the first partition on its missing vertices having fallen into the leftover slots. The exponential-moment bound on the class gap gives enough absolute leftover loss to pay for changing the larger matching, even if none of this missing-vertex probability is used.

\hypertarget{ss6-1}{}\subsection{1. Profiles}\label{aux6-profiles}

Write \(L=\log n\), \(A=2/\log2\), and \(u_0(x)=\alpha_0(x)-1-A=A\log(x/(A\log x))\) with the notation of \go{4}{IV}. All logs without a base are natural. We use profiles of \(k\) classes on \(x\asymp n\) vertices, of cap \(c=\alpha_0(n)-O(1)\) and mean \(x/k=c-D\). Set \(D_*=c-u_0(x)\). The permitted ranges, up to \(o(1)\), are:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Lower phases: \(D=(A-1-\delta+w)/(1-w)\), \(D_*=A-1-\delta-A\log(1-w)\) where \(0\le\delta\le1/3\), \(0\le w\le.05\). Thus \(1.55<D,D_*<2.04\) and \(|D_*-D|/A<.007\). Indeed \(D_*-D\le\delta w/(1-w)+o(1)\), and in the other direction
\[
 \frac{D-D_*}{A}
  = (1-\delta/A)\frac{w}{1-w}+\log(1-w)+o(1)
  \le \frac{.05}{.95}+\log(.95)+o(1)<.0014 .
\] This is the range in IV for \(x=n-bs-at\) with \(w=bs/n\), \(\delta=\phi\), \(at=o(n)\); also at either endpoint use \(w=\delta=0\) in the limit with the label size chosen as in HHKK §6.
\item
  Upper phases: \(D=D_*=A-\delta\) with \(1/3\le\delta\le1\), hence \(1.88<D,D_*<2.56\). This is cap \(a-1\) with \(x=n-o(n)\) and \(x/k=u_0(x)+o(1)\).
\end{enumerate}

Let \(d_i=i!2^{\binom i2}\), and take the tilted law \(\pi_i\propto e^{iy}/d_i\), \(1\le i\le c\), with mean \(x/k\). The exponent uses the integer index \(i\). Use the following rounded profile \((k_i)\): round down \(k\pi_i\) for \(i\le c-2\), and determine \(k_c,k_{c-1}\) by the exact sum and mean constraints. The two adjusted counts differ from \(k\pi_i\) by \(O(L^2)\) and are positive for large \(n\) by the bounded centered tilt in IV. Consecutive downward ratios \(i2^{i-1} e^{-y}\) give uniformly Gaussian upper tails in \(c-i\), and the smallest occurring class size is at least \(c-C\sqrt L\) for a fixed \(C\). With \(P=x!/\prod_i k_i!(i!)^{k_i}\), \(f=\sum_i k_i\binom i2\), set \[
                   E=P\,2^{-f}=\frac{x!}{\prod_i k_i!d_i^{k_i}}.
                                                                    \tag{\hypertarget{eq6-1}{1}}
\] Then \(\log E=L_0(x,k,c)+O(L^3)\) with \(L_0\) in IV. This follows by Stirling and \(kD_{\rm KL}((k_i/k)_i\Vert\pi)=O(L^2)\): rounded-down terms give nonpositive contributions and the two adjusted terms are bounded above by \(O(L^2)\) in total. An arbitrary profile of the right sum and mean has \(\log E\le L_0+O(L^2)\).

Here is an exponential-moment estimate used below. With \(G\) the gap \(c-i\) of a uniform class of our rounded profile, one has \[
 \mathbb E 2^G\le 1.6\cdot 2^D,\qquad
 \Pr(G=0)\le\begin{cases}.27&\text{lower},\\ .15&\text{upper}.\end{cases} \tag{\hypertarget{eq6-2}{2}}
\] To check it pass to any limit along which the centered tilt converges. By the ratios and the Gaussian bound the limiting gap \(r\ge0\) has masses proportional to \(v_r=2^{-(r-\zeta)^2/2}\), with convergence also of exponential moments. Its mean is the limiting \(D\) and increases with \(\zeta\). At \(\zeta=1\) the mean is below \(1.25\) and mass at zero below \(.27\); at \(\zeta=1.7\) they are below \(1.81\) and \(.15\) respectively. For example sum through \(r=8\) and bound the remaining weights by the geometric tail from \(v_9\) with ratio \(.01\). Thus the two mass bounds hold with slack. For \(\zeta\ge1\) the normalizer on \(r\ge0\) exceeds 2, by the nearest integer and its neighbors. The full integer Gaussian has mean within \(.001\) of \(\zeta\): its periodic normalizer divided by \(\sqrt{2\pi/\log 2}\) is \(1+2\sum_{j\ge1}e^{-2\pi^2 j^2/\log 2}\cos(2\pi j\zeta)\) by integration of its Fourier coefficients, and its log derivative divided by \(\log2\) is the mean displacement. Discarding negative integers can only increase the mean. Consequently \(\mathbb E2^G=2^{\zeta+1/2}(1+v_{-1}/\sum_{r\ge0}v_r)\le 2^{D+.501}(1+1/8)<1.6\cdot2^D\) in the limit.

\hypertarget{ss6-2}{}\subsection{2. A one-partition restriction valid across residues}\label{aux6-a-one-partition-restriction-valid-across-residues}

Suppose a first partition \(\pi\) has been exposed as proper on its residue. In the weighted law assume that conditioning on this event leaves a product law with independent fair free edges or a law dominating it in present edges. Pairs inside classes of \(\pi\) and pairs of a hole graph \(H\) are already absent. In the product comparison \(H\) is empty. In the true-label comparison \go{5}{V}, \(H\) is the known hole graph and the remaining law dominates the fair law by Harris. Only require the restriction for possible independent classes containing at most \textbf{one} pair from \(H\); all competing classes used there meet this requirement.

We may discard \(o(1)\) of the first mean so that any competing retained partition \(\pi'\) of the same profile, on any other residue, has the following property when the restriction is imposed on \textbf{both} partitions: \[
 \begin{gathered}
 \text{outside identical classes there are at most }2L^3
 \text{ cells larger than }C_1\sqrt L,\\
 \text{each such cell misses at most one point of either class.}       
 \end{gathered}\tag{\hypertarget{eq6-3}{3}}
\] The cells are the intersections of classes with classes, and \(C_1\) is a sufficiently large fixed constant. The discarded part can be specified by increasing restrictions in the free present edges, applied before any upper truncation on the weight.

Indeed, for a possible independent class of size \(u\in[c-C\sqrt L,c]\), let \(j\) be its largest intersection with a first class. Points outside the first residue do not contribute to the intersection. If \(j>.8c\) and \(r=u-j\ge2\), a union bound gives at most \(2k\binom cj n^r 2^{-jr}\) for these witnesses. This tends to zero after summing, since \(\binom cj\le c^{r+C\sqrt L}\) and \(2^{-j}\le n^{-1.6+o(1)}\). The factor two allows the single hole. If \(C_1\sqrt L<j\le.8c\), start with the unrestricted mean \(\binom nu2^{-\binom u2}\le n^{O(1)+ (C+o(1))\sqrt L}\) by consecutive size ratios. For a uniform \(u\)-set, sum over the disjoint groups of \(i\ge2\) vertices actually falling in a common first class. Each group contributes at most \[
 \binom ui k (c)_i\,2^{\binom i2}/n^i\le n^{1-(.2-o(1))i}
 \qquad (2\le i\le .8c)
\] with a joint denominator correction \(1+o(1)\); the exact expression is \(n^{1-i+o(1)}\) at bounded \(i\). Hence the exponential series of all groups is bounded, and requiring one group larger than \(C_1\sqrt L\) beats the unrestricted mean for \(C_1\) large. This excludes the middle range. Finally, the expected number of possible competing classes taking all but at most one point of a first class and adding one exterior point is at most \(2n\sum_i k_i(i+1)2^{-(i-1)}=O(L^2)\) by (2). Markov bounds their number by \(L^3\) with high probability. Applying these two restrictions in both directions gives (3), since a nonidentical large cell must add an exterior point in one direction.

\hypertarget{ss6-3}{}\subsection{3. Exact residual factor and slot cost}\label{aux6-exact-residual-factor-and-slot-cost}

Consider two fixed residues \(V,V'\) of size \(x\). Write \(h\) for the total vertices in identical classes, \(z=h/x\), \(\tau=1-z\), \(y=\tau x\), and \(\ell_i\) for the number of identical classes of size \(i\). The leftover class counts are \(r_i=k_i-\ell_i\) with \(r=\sum r_i\). Write \(E_{\rm res}=y!/\prod r_i!d_i^{r_i}\), equal to 1 when \(y=0\), and \[
                     U(\ell)=\Big(\prod_i\binom{k_i}{\ell_i}\Big)E_{\rm res}.
\] In particular \[
             U(\ell)/E=\frac{1}{(x)_h}\prod_i
                        \frac{(k_i)_{\ell_i}^2 d_i^{\ell_i}}{\ell_i!}. \tag{\hypertarget{eq6-4}{4}}
\] This equals the usual extracted-cell expression; using \(U\) directly instead of \(U/E\) will be important at near equality.

Fix the first partition, choose its identical classes in at most \(\prod\binom{k_i}{\ell_i}\) ways, and ignore impossible choices if a class is not available on \(V'\). The second residue has \(y\) unassigned points and profile \((r_i)\). For cells outside the identical classes let \(g_0\) be the number of common internal pairs. Summing \(2^{g_0}\) over uniform placements obeying (3) costs at most the following multiplicative factors over the unweighted number of placements: \[
 \begin{cases}
        \exp(O(L^5)) &y\ge n^{.01},\\
        \exp(O(L^5+y\sqrt L)) &0\le y<n^{.01}.
 \end{cases}                                                       \tag{\hypertarget{eq6-5}{5}}
\] For either size the exceptional cells in (3) contribute at most \(O(L^5)\) to the log. For small \(y\), each remaining vertex has at most \(C_1\sqrt L\) partners. Otherwise designate the actual disjoint nontrivial cells of size at most \(C_1\sqrt L\). A cell of size \(i\) has summed activity at most \(y^2\binom ci(c)_i 2^{\binom i2}(e/y)^i\). This follows by choosing a row and column, then row points and column slots, with \((y)_t\ge(y/e)^t\) for the joint denominator of all \(t\) assigned points. Overlap of row or column choices only restricts assignments. At \(i=2\) the bound is \(O(L^4)\); for \(i\ge3\) it sums to \(o(1)\) since \(y\ge n^{.01}\). The exponential series proves (5). Ignoring exceptional cell locations here is legitimate: on every retained placement their entire weight has already been bounded pointwise.

Thus, after fixing one proper partition under the dominating law in §2, the sum of the probabilities of the second proper partitions with extraction \(\ell\) and (3) is at most \[
                U(\ell)\, 2^r \times\text{the factor in (5)}.       \tag{\hypertarget{eq6-6}{6}}
\] Indeed each residual class pays all its internal pairs except those already forced by first cells and at most one extra hole per class. No uniformity of the first partition is needed, and there is no factor for where \(V\setminus V'\) lies in it.

\hypertarget{ss6-4}{}\subsection{4. Quantitative losses}\label{aux6-quantitative-losses}

For \(z\ge L^{-3}\) and \(\tau\ge.01\) we have, with an absolute \(c_0>0\), \[
                   U(\ell)/E\le\exp(-c_0 zx).                      \tag{\hypertarget{eq6-7}{7}}
\] For \(0\le\tau\le.01\) we have \[
 U(\ell)\,2^r\times\text{the factor in (5)}
                  \le\exp\{O(L^5)-2y\}.                            \tag{\hypertarget{eq6-8}{8}}
\] The distinction between (7) and (8) is essential when \(E\) itself is exponentially small.

We give the details. For \(z\in[L^{-3},.5]\) use (4) with \((k_i)_{\ell_i}\le k^{\ell_i}\) for one of its two factors, and the other as a binomial after division by \(\ell_i!\). The total binomial entropy is \(O((h/L)\log(e/z))=o(h)\), since all sizes are \(c-O(\sqrt L)\). Uniformly in occurring sizes \(i\), \[
                   \frac{\log(kd_i)}{i}-\log x
                       =-1+\frac{D_*-(c-i)}A+o(1).
\] This follows from Stirling and \(\log u_0(x)+u_0(x)/A=\log x+o(1)\). Thus \[
 \frac1x\log(U/E)\le \tau\log\tau+
       \big(zD_*-(z-p_0)_+\big)/A+o(z),                             \tag{\hypertarget{eq6-9}{9}}
\] where \(p_0=.27\) in the lower and \(.15\) in the upper case. Here \(ck_c/x\le p_0\) eventually by the strict slack in (2). The right-hand main term is strictly negative with a linear margin in \(z\): it is convex on each side of \(p_0\), equals zero at zero, and is negative at \(p_0,.5\) even using \(D_*=2.04,2.56\) respectively.

For \(y>0\) let \(\bar i=y/r\) and let \(\bar G=c-\bar i\) be the remaining mean gap. By (2) and Jensen, \[
              \bar G\le D+\log_2(1.6/\tau)+o(1),                    \tag{\hypertarget{eq6-10}{10}}
\] uniformly, because \(r/k=\tau(1+O(1/\sqrt L))\). Stirling, convexity of \(i\log i\) and \(i(i-1)\), and \(\prod_i r_i!\ge (r/(ec))^r\) give \[
 \begin{split}
 \frac1y\log E_{\rm res}
 &\le\log(y/\bar i)-(\bar i-1)/A
     -\log(y/\bar i)/\bar i+O((\log c)/\bar i+(\log y)/y)\\
 &\le \log\tau+(\bar G-D_*)/A +o(1+|\log\tau|).                    
 \end{split}\tag{\hypertarget{eq6-11}{11}}
\] Here \(\bar i=c-O(\sqrt L)\) and \(y\ge c-O(\sqrt L)\) whenever nonzero. For the full profile \(\log E/x=(D-D_*)/A+o(1)\) by the same Stirling expansion, now with bounded gap variance and class entropy at most \(\log c\). The binomial term for \(U\) is at most \(r\log(ek/r)=O(y(1+|\log\tau|)/L)\).

For \(\tau\in[.01,.5]\) this gives \[
           x^{-1}\log(U/E)\le (\tau/2)\log(1.6\tau)
                      +(1-\tau)(D_*-D)/A+o(1).
\] The right side is strictly negative uniformly, by convexity and the values at the two endpoints with \((D_*-D)/A\le.007\). This proves (7). Finally for \(\tau\le.01\), \(y>0\), the bound on \(y^{-1}\log U\) is \[
                \tfrac12\log(1.6\tau)+.007+o(1+|\log\tau|).
\] At \(\tau=.01\) the main term is less than \(-2.06\). The \(2^r\) cost is \(e^{O(y/L)}\), and the \(y\sqrt L\) term in (5) only arises where \(|\log\tau|>.99L\). This proves (8), including the trivial case \(y=0\).

\hypertarget{ss6-5}{}\subsection{5. Paying for the larger matching}\label{aux6-paying-for-the-larger-matching}

In the lower and mixed regimes delete from the matching menu all size-\(b\) labels in close hulls; keep full size-\(a\) hulls in the mixed case. The conditioning on labels does not change. For the endpoint convention interpret \(b\) as the single label size with \(\alpha_0-b=1+o(1)\). The geometry in \hyperlink{ss5-2}{V~§2} holds with the same upper bounds when \(m\le n^{4/3+o(1)}\) and \(2^b=n^{2+o(1)}\); in particular every ordinary pair-overlap component has at most three labels, and a hull has no outside pair-overlap. Thus a list of \(2j\) distinct retained labels from two matchings costs at most \(2^{O(j)}\) times its product probability: each ordinary label shares at most two pairs with the others, and full hulls share none. This bound is applied to \textbf{fixed} lists having the required intersections before dropping the intersection restrictions in numerical counts.

With high probability, two different matchings of the same type \((s,t)\) in the cutoff range, differing in \(j\) labels on each side, leave residues satisfying \[
                     |V\setminus V'|\ge bj/2.                       \tag{\hypertarget{eq6-12}{12}}
\] Indeed remove the common labels; the bare product count has two independent uniform unions, each of size between \(bj\) and \((b+1)j\). A failure requires at least \(bj/2\) common points. With \(v=(b+1)j/n\le.05+o(1)\) the union bound at a fixed \(j\) is at most \[
 (C n^{4/3+o(1)}/j)^{2j}\,2^{(b+1)j} v^{bj/2}.
\] The matching requirements may be retained within each union, shortening the number of realizations but preserving uniformity. The log per \(bj\) is at most \((2/3)/A+\log 2-(1/2-o(1))\log(1/v)+o(1)\), strictly negative with a uniform margin. Summing gives (12). This applies to all type choices without an extra union over common labels. In the upper regime where the matching menu contains only \(a\)-labels with mean count \(n^{\delta+o(1)}\), \(\delta<1\) fixed, the same conclusion with \(a\) in place of \(b\) follows since with high probability no two labels have even a pair in common and \(v=o(1)\).

For a fixed first matching the number of choices at distance \(j\) is at most \(n^{(8/3+o(1))j}\) in all these cases. Every differing vertex of the first residue must be outside the identical classes, so \(y\ge bj/2\). The loss \(\exp(-2y)\) in (8) therefore pays this enumeration strictly, since \(b=(A+o(1))L\) and \(A>8/3\). There are only \(\exp(O(L^2))\) possible extractions. Formula (6) implies that, given any retained proper first partition under the dominating law, the total expected number of qualifying second proper partitions with \(z\ge.99\), over \textbf{all} second matchings of that type, is bounded by \(\exp(O(L^5))\). For \(.99\ge z\ge L^{-3}\) its bound per matching is \(E\exp(-\Omega(n/L^3))\): in (6) one can here omit the \(2^r\) factor in the product graph, and in the hole graph replace it by \(2^{n^{2/5}}\) using admissibility.

Consequently a further upper truncation of the second weight can be inserted pointwise and paid against the mean margin; no Harris monotonicity of the truncation itself is required. All uses of domination refer to the \textbf{untruncated} law.

\clearpage
\hypertarget{part7}{}\section{Sparse second moments and conditional repair}\label{aux7-zigzag-vii.-the-two-sparse-moments-and-the-transfer-back-to-the-graph}

We give the remaining positive-threshold calculations on the lower side of the zigzag. These are based on \href{https://hexagonmath.org/pdf/2611.00582v1\#page=6}{HHKK §3}. The weighted product comparison is their construction. See \go{14}{XIV} for the hazard estimate and \go{15}{XV} for the repair law. Below we include the hazard remainders, the mixed slot calculation with \go{5}{V}'s extension normalization, and the two different laws used in the repair. All references to \go{6}{VI} are to the lower profile range.

\hypertarget{ss7-1}{}\subsection{1. Setup and assertion}\label{aux7-setup-and-assertion}

Set \(p=q=1/2\), \(L=\log n\), \(A=2/\log2\). Write \(\alpha_0(n)-b=1+\delta+o(1)\), \(c=b-1\), \(m=\mu_b(n)=n^{1+\delta+o(1)}\).

\begin{itemize}
\tightlist
\item
  For \(0\le\delta<1/3\) use only size \(b\). At \(\delta=0\) this convention covers both phase endpoints. Let \(\max(\delta,.15)<v<1/2\) be fixed, except that for \(\delta=0\) any \(0<v<1/2\) is allowed.
\item
  For \(\delta=1/3\) use both \(b\) and \(a=b+1\), with no restriction on the direction of convergence of the phase. Put \(v=1/4\).
\end{itemize}

In the actual graph expose all independent \(b\)-sets \(Y\), so the larger family is also determined. As in \hyperlink{ss6-5}{VI~§5} remove close hulls from the size-\(b\) \textbf{selection menu only}, retaining size-\(a\) labels in the mixed case. Consider a nonempty list of \(N_0\) distinct matchings of one type \((s,t)\) in this menu, each with residual size \(x=n-bs-at\ge(.95-o(1))n\), \(at=o(n)\), and the common rounded profile of \hyperlink{ss6-1}{VI~§1} on this size. Thus \(E=Pq^f\) as in \hyperlink{eq6-1}{VI~(1)}, and \(N=\binom x2\). Assume \[
                           \log(N_0 E)\ge c_0 n^v                    \tag{\hypertarget{eq7-1}{1}}
\] for a fixed \(c_0>0\). For \(\delta=0\) require \(bs=o(n)\). For the transition require \(|\lambda_V-\kappa f|\le n^{1/6+o(1)}\) for all residues, with notation of V. We use the geometry of V and separation (12) of VI; their simultaneous events have probability \(1-o(1)\). The discrepancy bound is verified separately in VIII.

\textbf{Assertion.} Conditional on such \(Y\), with probability \(1-o(1)\) one of these matchings admits a cap colouring of its residue with at most the profile's number of classes plus \(o(n^v)\) extra colours. At \(\delta=1/3\) no extra colours are required. Estimates are uniform for choices depending on \(Y\) alone.

\hypertarget{ss7-2}{}\subsection{2. Product moments before repair}\label{aux7-product-moments-before-repair}

For \(\delta<1/3\) first take a fresh, independent product graph on all \(n\) vertices. In this section there are no holes. On a residue \(V\) let \(M_V\) be its edge count and \(X_c(V)\) its independent \(c\)-set count. Write \[
 \begin{gathered} Q=\binom c2,\quad m_x=\mu_c(x),\quad k=k_c,\quad \beta=k/m_x,\\
 S=k^2/m_x,\quad B=pf^2/(qN),\quad
 T=f/(qN),\quad \theta=(f-kQ)/(qN).\end{gathered}
\] The HHKK weight is increasing in present edges: \[
                  W_V=\exp\{\theta(M_V-pN)-\beta(X_c(V)-m_x)\}.
\] Put \(d=-A\log(x/n)\le .15+o(1)\). Then \(m_x=n^{2+\delta-d+o(1)}\), \(\beta\le n^{-.85+o(1)}\), \(S\le n^{.15+o(1)}\) (at the endpoints \(S=n^{o(1)}\)), and \(B=O(L^2)\). Write \(A_\pi\) for properness. For \(1/2\le u\le2\) the single expectation is \[
           \mathbb E[\mathbf1_{A_\pi}W_V^u]
                       =q^f\exp\{(B+S)(u^2/2-u)+o(1)\}.           \tag{\hypertarget{eq7-2}{2}}
\] For two partitions on \(V,V'\) of this profile, put \(C=V\cap V'\), \(N_C=\binom{|C|}2\), and use \(g,f_{1,C},f_{2,C}\) of \hyperlink{eq5-4}{V~(4)}. Write \(k_{1,C},k_{2,C}\) for the respective numbers of top classes contained in \(C\), and \(j\) for the number of identical top classes. Relative to the product of the two single means at \(u=1\), the pair expectation is at most \[
 \begin{split}
 2^g\exp\{&
 -pT(f_{1,C}+f_{2,C}-2g)+pq T^2N_C\\
 &+\beta^2\mu_c(|C|)-\beta(k_{1,C}+k_{2,C}-2j)+o(1)\}.
 \end{split}                                                       \tag{\hypertarget{eq7-3}{3}}
\]

Here are details giving relative \(1+o(1)\) precision. Attach independent private tags to \(c\)-sets \(U\), of probabilities \(z_U=1-e^{-\gamma_U}\), where \(\gamma_U=u\beta\mathbf1_{U\subset V}\) or \(\beta(\mathbf1_{U\subset V}+\mathbf1_{U\subset V'})\). Avoidance of tagged independent sets gives the negative count factor. Denote the union of forced pairs by \(R\) and the sum of edge fields by \(\theta_e\). Set \(J=\sum_U z_U q^Q\), \(J_e=\sum_{U\supset e}z_U q^Q\). Under forcing \(R\) absent and tilting other \textbf{present} odds by \(e^{\theta_e}\), the log of this avoidance probability is at most \[
 -J+p\sum_e\theta_e J_e-\frac pq\sum_{e\in R}J_e
          +\frac p{2q}\sum_e J_e^2
          -\sum_{U\ {\rm fully\ forced}}\gamma_U+o(1).             \tag{\hypertarget{eq7-4}{4}}
\] For one partition this is an equality. A fully forced \(c\)-set is necessarily a top class: if it uses two different first rows they must be in a common second column, and every remaining point must also be in it. Here points off a residue are regarded as singleton parts. These private tag costs are exact.

For completeness we detail the approximation for the other candidates. Retain those containing at most one forced pair. The remaining ones can be ignored for the upper bound. In the single case the omitted, non-fully-forced total active mean is \(o(1)\): use the group sum in \hyperlink{eq5-9}{V~(9)} with \(c\) points in place of \(b\) and no full \(c\)-group. Two forced pairs cost \(n^{-2+o(1)}\) or \(n^{1+o(1)}/\mu_{c-1}(x)\le n^{-1.85+o(1)}\) at the large endpoint. Multiply by at most \(\mu_c(n)\max z_U\le n^{1.15+o(1)}\). Harris restores these omitted terms with relative error \(o(1)\).

We recall the elementary second-order avoidance rule. For product monomial events \(A_i\) (all specified bits must be one, using absence bits and private tags), make events adjacent if their supports meet. Write \(p_i=\Pr(A_i)\) and \(\Delta_r\) for the sum of joint probabilities over connected unordered \(r\)-tuples of distinct events. If \(\max p_i,\max_i\sum_{j\sim i}p_j\le 1/2\), the log avoidance probability is \[
 -\sum p_i+\sum_{\{i,j\}:i\sim j}[\Pr(A_iA_j)-p_i p_j]
       +O\big(\sum p_i^2+(\max p_i)\Delta_2+\Delta_3\big).          \tag{\hypertarget{eq7-5}{5}}
\] Indeed in the ordered hazard of \(i\) first condition on avoiding nonneighbor predecessors. The remaining factor multiplying \(p_i\) is the ratio of avoidance of neighbor predecessors with and without forcing \(A_i\). For each of these probabilities use first-order inclusion-exclusion, with errors bounded by the sum of pair intersections under that conditioning. Harris gives the unconditional pair upper bounds in each respective product law, and the conditional hazard bound of \hyperlink{ss5-3}{V~§3} controls the change in each single term by the sum over adjacent nonneighbor predecessors. The denominator is at least one half. Expanding the ratio, products of terms with distinct indices are bounded after multiplication by \(p_i\) by connected triple probabilities (positive association), and repetitions by \(O((\max p_i)\Delta_2)\) in total. Summing logs adds \(O(\sum p_i^2)\) since the hazards are at most \(p_i\).

Write \(z_*=\max z_U\), \(M=\mu_c(n)z_*\le n^{1.15+o(1)}\). The retained candidates have individual probabilities at most \(2z_*q^Q\), and the neighbor mean is at most \(M n^{-2+o(1)}\). Summing the first-order means gives \(J-p\sum\theta_eJ_e+(p/q)\sum_{e\in R}J_e+o(1)\): the odds expansion has relative quadratic cost \(O(L^6/n^2)\), two forced pairs in the baseline count cost \(n^{-2+o(1)}\) by \(\Delta_R=O(L)\), and the mixed error of forcing and tilting is of the same order. These estimates are absolute after multiplying by \(M\).

For two candidates meeting in two points the covariance is the baseline product times \(p/q\), apart from tilt changes and pairs using a forced edge. By symmetry of the ambient count a prescribed bounded number of candidate sets with this intersection meets the graph \(R\) in at least one edge on a fraction at most \(n^{-1+o(1)}\) of choices. This suffices even without spatial uniformity of \(z_U\), by using \(z_*\) and the total ambient bound \(M^2 n^{-2+o(1)}\le n^{.30+o(1)}\). For intersections \(3,\ldots,c-1\) the joint contribution is \(o(1)\): the two endpoint bounds as in III are \(M^2 n^{-3+o(1)}\) and \(M z_* n^{-1+o(1)}\), and at most two forced edges need restoring. This also controls the excess terms in \(\sum J_e^2\), including the negligible diagonal by direct counting. Hence the covariance sum is \(p\sum J_e^2/(2q)+o(1)\).

For the triple bound, condition on any adjacent pair of retained candidates. The conditional expected number of further adjacent candidates is at most \(n^{-.85+o(1)}\). To see it, for intersection \(2\le i\le .8c\) with their union, use \(2z_*\binom{2c}i\binom n{c-i}q^{Q-\binom i2}\). The sum is at most \(M n^{-2+o(1)}\) by the small-end and growing-\(i\) bounds. For larger intersection write \(r=c-i\) and orient the two seeds so the new candidate uses fewer exclusive vertices on the second side, say \(l\) of them. There are at most \(c^{r+2l}n^r\) choices per orientation (choose \(l\) from the second exclusive side and omit \(r+l\) from the first seed). At least \(r(2c-r-1)/2+l^2\) unforced-by-seeds pairs are required, allowing one further forced edge. Thus the conditional sum here is bounded by \[
 4z_*\sum_{r<.2c}(cn)^r q^{r(2c-r-1)/2}
                \sum_{l\ge0}c^{2l}q^{l^2}
                              \le z_* n^{o(1)}.
\] The last sum is \(\exp(O((\log c)^2))\), even when the seeds are almost identical. This proves \(\Delta_3=o(1)\) since \(\Delta_2\le n^{.30+o(1)}\). Formula (5) now proves (4).

The remaining edge normalizers combine with (4) into \[
             -p\sum_{e\in R}(\theta_e+J_e/q)
                 +\frac{pq}2\sum_e(\theta_e+J_e/q)^2.
\] Here the free/forced distinction in the quadratic term costs \(o(1)\) as \(|R|=O(nL)\). The effective field is \(uT\) on one residue or \(T(\mathbf1_{e\subset V}+\mathbf1_{e\subset V'})\) up to \(O(\beta L/n)\), using \(1-e^{-s}=s+O(s^2)\). Finally \(-J\) plus the deterministic count centering contributes \(u^2 S/2\) in the single case, or \(S+\beta^2\mu_c(|C|)\) for two copies, to \(o(1)\) by \(\beta^3m_x=o(1)\). Fully forced tags cost \(uS\) or \(2S+\beta(k_{1,C}+k_{2,C}-2j)\) respectively. This gives (2) and (3).

\hypertarget{ss7-3}{}\subsection{3. Sparse placement averages in the two laws}\label{aux7-sparse-placement-averages-in-the-two-laws}

At \(\delta=1/3\) work directly in the conditional graph, not the fresh product graph. Use \(W_V\) and \(B,\lambda_V,\xi\) of V, with field \(T=f/(qN)\), keeping only admissible placements. The placement-averaged single term is \(q^f e^{-B/2-\xi}(1+o(1))\) by \hyperlink{eq5-3}{V~(3)}. For the product law the single average is \(q^f e^{-(B+S)/2}(1+o(1))\) by (2).

For either law impose the increasing one-sided restrictions in \hyperlink{ss6-2}{VI~§2} on each term, so that any surviving pair satisfies \hyperlink{eq6-3}{VI~(3)}. In taking a single expectation the restrictions refer to \emph{all} possible competing classes in the whole graph, not to a random second partition. Under the untruncated single weight conditioned on being proper, the law on free edges dominates the fair one (in the transition this includes the increasing avoidance event). Thus \hyperlink{ss6-2}{VI~§2} loses \(o(1)\) of the single mean, uniformly in each retained placement. In upper bounds on the pair sum we may drop the restrictions \textbf{after} keeping their deterministic consequence (3) of VI.

For any fixed two residues, average over independent uniform placements of the profile. We show that pairs whose identical classes cover less than \(x/L^3\) vertices contribute at most \(1+o(1)\) times the squared single average, uniformly. Let \(u\) be their total number of points in nontrivial cells, identical classes included.

\textbf{Large occupancy.} For \(u>n^{9/20}\) it suffices to bound the sum of \(2^g\): all other factors in (3) or the nonsparse version of \hyperlink{eq5-4}{V~(4)}, after normalization, are at most \(\exp(O(n^{2/5}+n^{1/3+o(1)}+L^2))\) (in the product use \(S\le n^{.15+o(1)}\)). Expose all actual nontrivial cells. Fix the first partition and use the second uniform permutation. A size-\(i\) cell has summed activity at most \[
                   A_i=k_{\rm all}^2\binom ci(c)_i
                                  2^{\binom i2} x^{-i},             \tag{\hypertarget{eq7-6}{6}}
\] where \(k_{\rm all}\) is the total number of classes. The joint denominator correction is \(x^u/(x)_u\). For cells of size \(>.8c\) their total points \(u_1\) are at most \(x/L^3+O(L^4)\) by \hyperlink{eq6-3}{VI~(3)}. Thus the correction is at most \(\exp(O(u_1/L^3)+2(u-u_1))\) by taking their denominator first and using \((x-u_1)_z\ge((x-u_1)/e)^z\) for the rest. Charge an additional \(e^{i/c}\) per cell. The sum of modified activities is at most \(n^{.15+o(1)}\): size two contributes \(O(L^2)\), the range \(3\le i\le.8c\) is \(o(1)\) using \(A_i\le n^{2-i+o(1)}\) for bounded \(i\) and \(\log A_i\le(2-(.2-o(1))i)L\) for growing \(i\), and the high end uses \[
 \frac{A_{i+1}}{A_i}=\frac{2^i(c-i)^2}{(i+1)x},\qquad
       A_c\le n^{d-\delta+o(1)},\qquad A_{c-1}\le n^{d-\delta-1+o(1)}.
\] Here \(d=-A\log(x/n)\) applies also in the transition. The exponential series now gives a tail \(\exp(-n^{9/20-o(1)})\), sufficient in both laws.

\textbf{Typical local counts.} The local pair counts \(f_{i,C}\) and local top counts \(k_{i,C}\) whenever used can be replaced by \[
                f N_C/N,\qquad k\mu_c(|C|)/m_x                     \tag{\hypertarget{eq7-7}{7}}
\] in the exponential factors and activities, provided their errors are at most \(n^{.8}\). The costs are \(o(1)\) since \(T=O(L/n)\) and \(\beta\le n^{-.85+o(1)}\). Failures have uniform placement probability \(\exp(-n^{.6-o(1)})\) by permutation exposure (a transposition changes at most \(O(L)\) pairs and two classes). Their weighted contribution is negligible: condition on the offending partition, use (6) for the other one and the same crude extra factors as above. In the small occupancy range the full denominator correction is \(1+o(1)\). Also \(Tg=o(1)\).

\textbf{Product law, small occupancy.} Keep the \(e^{2\beta j}\) term from (3) together with \(2^g\). For size two write the factor as \(1+1\) and optionally record that cell. For all sizes at least three record the cell and charge its entire multiplier. The summed size-two activity, now using actual available row pairs in \(C\) and column slots, is \(f_{1,C}f/N+o(1)\). Sizes \(3,\ldots,c-1\) total \(o(1)\) by (6). At size \(c\) the activity is \(e^{2\beta} k_{1,C}k/m_x+o(1)=\beta k_{1,C}+o(1)\) since \(\beta S=o(1)\). In these counts one may drop the requirement that a recorded cell is the entire intersection once its points and slots have been assigned. The sum over collections is bounded by the exponential series, unordered within each size. Substitution of (7) shows the size-two activity cancels the remaining edge factor of (3), while the size-\(c\) activity cancels the remaining count factor. This proves the required bound.

\textbf{Conditional law, small occupancy.} Here use \hyperlink{eq5-4}{V~(4)}. Keep the factor \(2^{h'}\) for the second partition when placing the ordinary cells. The ordinary size-two activity is the same as before, and \emph{all} larger activities total \(o(1)\) since \(d-\delta<-.18\). We justify that the additional cost of the holes is at most \(e^{\lambda_{V'}+o(1)}\) in the exponential-series upper bound.

Indeed assign the indicated cells of total size at most \(n^{9/20}\). The expansion of internal holes involving at least one unassigned point costs at most \[
            (1+o(1))\exp\{\lambda_{V'}+O(n^{9/20}\Delta_H c/x)\}
                         =e^{\lambda_{V'}+o(1)}
\] as in \hyperlink{ss5-5}{V~§5}. The joint denominator treats all assigned points plus at most \(2n^{2/5}\) further points at relative cost \(1+o(1)\). Within a recorded cell there is at most one possible hole, by admissibility of the first partition. Allowing a factor two on all larger cells is harmless; at size two the extra activity is at most \(O(n^{2/5} f/N)=o(1)\) since there are at most \(n^{2/5}\) row holes.

Finally a marked hole between two different recorded cells requires the same column class. Such links form a matching of the recorded cells by admissibility of the second partition. In the upper sum the column assignments for different groups of \(i\) points can be chosen independently with weights \((|U|)_i\) for column \(U\), dropping slot disjointness. Every column probability is at most \(1/k_c\) since \(k_c\asymp n/L\) top columns attain the largest weight. Thus each specified link costs at most \(1/k_c\), even allowing \(c^2\) choices for its endpoints. The sum over link matchings costs at most \(\exp(O(n^{9/10} c^2/k_c))=1+o(1)\). This proves the asserted hole bound. The \(e^{-\lambda_{V'}}\) in \hyperlink{eq5-4}{V~(4)} cancels it; the first partition's \(2^h e^{-\lambda_V}\) averages to \(1+o(1)\) by V. The ordinary activity cancels the edge factor just as above, and the extension exponent \(-2\xi\) cancels against the squared single mean. This completes the sparse comparison.

\hypertarget{ss7-4}{}\subsection{4. Truncation and the two-moment conclusion}\label{aux7-truncation-and-the-two-moment-conclusion}

Use a cutoff \(\log W_V\le H_0\) with \(H_0=n^{v/2}\) at an endpoint, \(H_0=n^{(v+.15)/2}\) in the fixed interior, and \(H_0=n^{.21}\) at the transition. Then \(H_0=o(n^v)\). Formula (2) at \(u=2\), or the squared-power version of \hyperlink{eq5-3}{V~(3)} using \(|\lambda_V-\kappa f|\le n^{1/6+o(1)}\), shows the lost fraction of the weighted single mean is \(o(1)\). In either case the retained single sum over the \(P\) partitions on each residue is \((1+o(1))E e^{-J_0}\), with \(J_0=(B+S)/2\) in the product case and \(J_0=B/2+\xi\) in the transition, hence \(J_0=o(n^v)\).

For the near and middle terms fix a first matching and a first partition. Drop its cutoff and its one-sided restrictions in the probability bound, retaining admissibility where needed and the deterministic pair property \hyperlink{eq6-3}{VI~(3)}. Keep the second weight only via its upper bound \(e^{H_0}\). Under the untruncated weighted first law \hyperlink{ss6-5}{VI~§5} gives, after division by the full second sum \(N_0 E e^{-J_0}\), the bound \[
 e^{H_0+J_0}\left(
           e^{-\Omega(n/L^3)}+\frac{\exp(O(L^5))}{N_0 E}
           \right)=o(1).                                           \tag{\hypertarget{eq7-8}{8}}
\] Thus the full retained count has relative second moment \(1+o(1)\) by §3. In the transition this immediately proves the assertion, since the graph already has the exact conditional law and all matched classes are truly independent.

\hypertarget{ss7-5}{}\subsection{5. Repair without assuming a conditional product graph}\label{aux7-repair-without-assuming-a-conditional-product-graph}

In the remaining cases the concentration just proved concerns a fresh product graph, \textbf{not} the graph with the labels \(Y\). Bias the fresh graph by its retained count and choose a term proportionally. The graph marginal is \(o(1)\) away in total variation from the unbiased product graph by Cauchy--Schwarz. Moreover the joint law of graph and chosen term is \(o(1)\) away from its untruncated counterpart without one-sided restrictions, since the total lost first mean is \(o(1)\) relatively. In that counterpart the matching index is uniform, and given it the partition placement is uniform, by permutation symmetry. Given the chosen term the remaining free present edges dominate the product ones by Harris. Both facts will be used, but not by claiming the graph marginal and chosen term are independent.

Represent the fresh graph by iid uniforms \(U_e\), with edges present at \(U_e<p\) (sample independent conditional uniforms within their proper halves after the bias). Force \(H\) absent and use the same \(U_e\) on remaining pairs in a fixed order to generate the graph conditional on \(Y\). Under unbiased uniforms, given the already generated past, the next edge must be present with conditional probability \[
                      \frac{p}{1-q\eta_e},
\] where \(\eta_e\) is the probability of an additional label through \(e\) if \(e\) were absent, given the past and avoidance of further labels not using \(e\), in the product completion law. This is the same elementary hazard as in V. Take the edge present below this new threshold. The output under unbiased uniforms is exactly the desired graph. Under the chosen biased marginal its output law is within \(o(1)\) of that law, by total variation contraction. Outside \(H\), every initially present edge stays present.

To bound damage use instead the untruncated joint term law just described. For \(e\) internal to the chosen residual partition and not in \(H\), its uniform on the absent half is independent of the past since the weight uses only edge bits. The probability it is added is at most a constant times \(\eta_e\). Bound this hazard by the union bound over candidate \(b\)-sets through \(e\), dropping the increasing avoidance in the product completion by Harris. Required absences in the generated past imply corresponding fresh absences outside \(H\). Given the chosen partition, any such specified past absences off its internal pairs cost at most their product probability by domination. Together with the still-unrevealed absences in the hazard bound this gives, up to an absolute factor, the following upper bound on the mean number of damaged pairs, for each matching: \[
 \sum_{|U|=b}2^{-\binom b2+|H[U]|}
              \mathbb E_\pi[R_\pi(U)2^{R_\pi(U)}],                 \tag{\hypertarget{eq7-9}{9}}
\] where \(R_\pi(U)\) counts the internal residual pairs among the points of \(U\) and \(\pi\) is uniform. Counting already known labels in this upper bound causes no problem.

The sum of the first factors is \(O(n^{1+\delta+o(1)})\) by the geometry and support expansion of \hyperlink{ss5-2}{V~§2}, also for smaller \(\delta\): near-base activity at \(M=b\) is \(n^{o(1)}\) since \(|Y|\le m n^{o(1)}\) and \(m(b)_b2^{\binom b2}/(n)_b=1\). For the second factor \hyperlink{eq5-9}{V~(9)}'s placement calculation gives uniformly \[
 \mathbb E_\pi[R_\pi(U)2^{R_\pi(U)}]
             \le n^{-1+o(1)}+n^{1+o(1)}/m_x,
\] allowing \(O(b^2)\) for the prefactor. Thus (9) is at most \(n^{\max(\delta,d)+o(1)}=o(n^v)\) with a power saving, including \(d=o(1)\) at endpoints. Markov and the two total-variation comparisons bound the number of damaged pairs by \(o(n^v)\) with probability tending to one in the actual conditional model. Give one endpoint of each damaged pair a fresh colour, and append the matched independent classes. This proves the assertion.

\clearpage
\hypertarget{part8}{}\section{Comparing the root with the chromatic number}\label{aux8-zigzag-viii.-closing-the-ordinary-graph-comparison-on-the-lower-side}

We combine \go{5}{V}, \go{6}{VI} and \go{7}{VII} to establish the lower-phase and endpoint comparisons in \hyperlink{ss4-1}{IV~§1}. The profile and conditional-moment route is based on \href{https://hexagonmath.org/pdf/2611.00582v1}{HHKK §§1--3} and \href{https://arxiv.org/pdf/2306.07253v3}{Heckel--Panagiotou}. We use a truncated matching root directly, include V's extension factor, and give the comparison in the parameters actually needed.

\hypertarget{ss8-1}{}\subsection{1. Root and target error}\label{aux8-root-and-target-error}

Use \(L=\log n\), \(A=2/\log 2\), \(u_0(x)=A\log(x/(A\log x))\). On any sequence with \(\phi=\{\alpha_0(n)\}\) tending to \(\delta\in[0,1/3]\) take \(b=\lfloor\alpha_0\rfloor-1\). On a sequence with \(\phi\to1\) take \(b=\lfloor\alpha_0\rfloor\) and set \(\delta=0\). In both cases \[
      \alpha_0-b=1+\delta+o(1),\quad m=\mu_b(n)=n^{1+\delta+o(1)},
       \quad c=b-1,\quad a=b+1.
\] Use just size \(b\) when \(\delta<1/3\); use sizes \(b,a\) when \(\delta=1/3\), from either direction. Let \(F_K\) be the \textbf{real graph} log sum of \hyperlink{eq4-3}{IV~(3)} with the cutoffs \(s\le\lfloor .05 n/b\rfloor\) and \(t\le\lfloor\sqrt n\rfloor\) (or \(t=0\) in the single-size case). Let \(\widehat K\) be its root near \(n/K=u_0(n)\), defined arbitrarily on a vanishing exceptional event.

\textbf{Claim.} With probability tending to one, \[
                       |\chi(G(n,1/2))-\widehat K|\le n^v,            \tag{\hypertarget{eq8-1}{1}}
\] where at \(\delta=0\) one may take any \(0<v<1/2\), at \(0<\delta<1/3\) any \(\max(\delta,.15)<v<1/2\), and at \(\delta=1/3\) one may take \(v=1/4\). In particular one may always choose \(v<(1-\delta)/2\).

All candidate roots here are in the bracket of \hyperlink{eq4-4}{IV~(4)} with probability tending to one. Indeed for cap \(c\) and mean \(n/K=u_0(n)+O(1)\) in a small fixed neighborhood the bounded tilt and Stirling give \[
             L_0(n,K,c)/n=(u_0(n)-n/K)/A+o(1)
\] as in \hyperlink{eq6-11}{VI~(11)}, also for real \(K\) by the profile formula. The derivative is \((1+o(1))bL\), as in IV. Hence the empty-match term has its root \(K_0\) with \(n/K_0=u_0(n)+o(1)\). In the whole bracket, all retained residual weights have the same positive asymptotic log slope, since the residual mean stays a bounded positive distance below the cap. Furthermore, for fixed \(s,t\) the matching count has expectation \(n!/(x! s! t! d_b^s d_a^t)\), \(x=n-bs-at\), as the internal pair sets are disjoint. Its log plus \(L_0(x,K-s-t,c)\) is at most \(L_0(n,K,a)+O(L)\) by the entropy identity of \hyperlink{eq4-7}{IV~(7)}, now with both added sizes. Evaluating the enlarged profile minimum at the old tilt gives \(L_0(n,K,a)\le L_0(n,K,c)+O(n/b)\) by \hyperlink{ss4-2}{IV~§2}. Markov at \(K_0-Cn/b^3\) for sufficiently large constant \(C\), and the empty term at \(K_0\), bracket the unique root with high probability. All relevant shifts of order at most \(n^{.6}\) fit inside the wider bracket.

A shorter unconditional localization argument is formalized in \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Location.lean}{Location}. Write \(K=n/(b-g)\) for fixed \(2\le g\le4\), \(B_K=\log w_0\), and \(y\) for its minimizing tilt. The endpoint mass estimate gives \(2^b/(48\cdot 2^{25})\le e^y\le4b2^b\), and the extrapolated term \(p_b(y)\) lies between a positive constant and \(b\). Direct cancellation yields \[
 \frac{B_K}n=-1+\frac{g(y-\log n)-\log(d_b/n^b)-\log K+1-\log p_b(y)}{b-g}
 \longrightarrow -1+\frac{g+\delta}{A}.
\] For the single-size annealed term \(A_s=\mathbb E M_s^{\rm graph}\cdot w_s\), the matching extension bound and the tangent bound with the actual residual size give \[
 (s+1)A_{s+1}\le nb\left(\frac{n-sb}{n-(s+1)b}\right)^b A_s\le 2nb A_s
\] throughout the original cutoff for \(4b^2\le n\). Consequently each \(A_s\le w_0 (2n/b)^s b^{2s}/s!\le w_0\exp(2n/b+(n/b)\log(b^2))\). Markov and the empty term put the single-size log sum between \(B_K\) and \(B_K+2\log(n+1)+2n/b+(n/b)\log(b^2)\) except with probability at most \(1/(n+1)\). The second layer contributes \(o_{\Pr}(n)\) by the insertion bound of \hyperlink{ss4-2}{IV~§2} and the count bound \(X_{b+1}\le n^{\delta+o(1)}\) with high probability. Indeed, deleting all larger labels from a matching loses at most \(O(L)\) per label in its log weight, and there are at most \(2^{X_{b+1}}\) choices to restore.

In the finite estimates of Part VIII we call \(2\le b-n/K\le4\), \(K>0\), the \emph{finite bracket}. It contains the shrinking neighbourhood in \hyperlink{eq4-4}{IV~(4)} for large \(n\). At \(g=9/4\) and \(g=7/2\) the limiting signs are opposite. The mixed log sum is continuous and increases by at least the increment of \(K\) on the finite bracket, by the same tangent argument on each residue. Hence \texttt{Root.located} gives a unique zero in the finite bracket, with \(9/4\le b-n/\widehat K\le7/2\) with high probability. \texttt{Root.gap\_window} gives \(b-n/\widehat K\to A-\delta\) in probability by repeating the sign argument at fixed gaps on either side. These statements locate the log-sum root independently of its comparison with \(\chi\).

\hypertarget{ss8-2}{}\subsection{2. Removing two different tails}\label{aux8-removing-two-different-tails}

\textbf{Too many size-\(b\) classes in a proposed colouring.} All independent \((b+1)\)-sets together number at most \(n^{\delta+o(1)}\) with high probability by Markov, and there is no independent \((b+2)\)-set, by the consecutive size ratios. The size-\(b\) matching count at \(s\) with \(w=bs/n\) fixed has log expectation \[
              n[(\delta/A)w-g(w)]+o(n),\qquad
              g(w)=w+(1-w)\log(1-w).
\] Since \(g(w)\ge w^2/2\), all matchings satisfy \(w<.24\) with high probability, and if \(\delta\le.07\) they satisfy \(w<.05\) (at \(\delta=0\), \(w=o(1)\) uniformly).

\href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Pruning.lean}{Pruning} proves both exclusions as \texttt{Large.broad} and \texttt{Large.narrow} using the simpler upper bound \(\delta-Aw/2+o(1)=\delta-w/\log 2+o(1)\) on the first-moment logarithm divided by \(s\log n\).

For \(\delta>.07\), a separate unconditional bound suffices. Write \(L_b(K)=L_0(n,K,b)\). By the entropy calculation in \hyperlink{ss4-3}{IV~§3}, at any deterministic \(K\) in the bracket the expected number of cap-\(b\) colourings with \(s>.05n/b\) and \(bs\le.24n\) is at most \(\exp\{L_b(K)-c_1 n/b\}\) for some \(c_1>0\). Indeed the size-\(b\) mass differs by a constant from the optimizing proportion at most \(1/26+o(1)\), and there are only \(\exp(O(L^2))\) profiles. Take deterministic \(K'\) in the bracket with \(L_b(K')=c_1 n/(2b)+O(L^2)\), rounded to an integer. The truncated lower bound of \hyperlink{ss4-3}{IV~§3} at \(K'-n^{.6}\) gives \(F_{K'-n^{.6}}\ge L_b(K'-n^{.6})-o(n/b)>0\) with high probability. That bound uses only \go{1}{I} and \go{3}{III}, not a chromatic-number comparison. Consequently \(\widehat K\le K'-n^{.6}\) with high probability. A colouring below \(\widehat K\) with too many size-\(b\) classes would yield one of the excluded cap-\(b\) colourings at \(K'\): split larger classes into sizes at most \(b-1\) (two pieces per class suffice), then refine smaller classes without splitting an original size-\(b\) class. The larger-class cost is \(o(n^{.6})\) and at least \(.76n\) vertices remain off the original size-\(b\) classes. This excludes the excess range without a conditional estimate on small residues.

\textbf{An alternative lower estimate at a prescribed matching size.} In \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Anchor.lean}{Anchor.lean} we obtain a version that avoids optimizing the profile. For \(\delta>.07\) and any deterministic \(K\) in the finite bracket, simultaneously at all \(s\) with \(bs\le .043n\), \[
\log(\mathbb E M_s^{\rm graph})+\ell_K(s,0)
 \le F_K+2n^{.99}
\] with probability tending to one. In fact \nolinkurl{Replica.Sampling.actual} gives the estimate already for the single-size log sum.

To see why these sizes are feasible, let \(N=\lceil \mu_b\rceil\), \(R=\log(N/n)\), and \(P_j\) be the probability that \(j\) independent uniform labels are pairwise disjoint. Eventually \(R\ge .024b\). At \(j\le s\) the one-step success probability is at least \(((n-jb-b)/n)^b\ge .956^b\ge e^{-2R}\). The chord estimate of \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/papers/zigzag/attachments/REPLICAS.md}{the replica argument} then gives \(\binom Nj P_j\ge1\). Thus every such \(s\) precedes the first index where the iid expected count falls below \(n^{-20}\). The left-tail and variance bounds from the same argument imply that the iid mean log sum exceeds the logarithm of each of these weighted iid expectations up to \(o(n^{.99})\). Indeed if a random variable has variance at most \(B\ge1\) and probability at most \(1/2\) of lying below or at \(a\), then \(a\le\mathbb EX+2B\). Here one can choose \(B\) of order at most \(n^{.98}\) by the parameter bounds for \(\delta>.07\). Passing to graph expectations costs at most \(2n^2/N\) on the log scale by the successive ratios of the two expected counts. Finally use the actual graph window from the replica argument.

\textbf{A geometric comparison using one tilt.} For integer \(K\) with \(b-n/K\ge2.54\) in the finite bracket, put \(s_0=\lfloor .043n/b\rfloor\). Eventually \(K\le24s_0\). Fix the residual tilt \(y\) at \(s_0\) and use this same value for \emph{every} larger \(s\). Its gap satisfies \[
 b-\frac{n-s_0 b}{K-s_0}=\frac{b-n/K}{1-s_0/K}\ge 2.64.
\] Write \(p_i=e^{iy}/(d_i Z_{b-1}(y))\) with the sum in \(Z_{b-1}\) ending at \(b-1\). The extrapolated mass \(p_b\) is at most \(1/24\). Here is a finite proof. If \(b2^b\le 8e^y\) then \(p_{b-r-1}\le 4\cdot 2^{-r}p_{b-r}\). From \(r=5\) onward this ratio is at most \(1/8\), so \[
 \sum_{r\ge6}(r-2.64)p_{b-r}\le .6p_{b-5},
\] where terms run only through \(b-1\). Indeed the corresponding tail beyond \(j\ge5\) is at most \(.2(j-2)p_{b-j}\) by backward induction. Adding the first five terms gives a strictly negative centered moment using \(p_{b-1}\ge p_{b-2}/2\), \(p_{b-3}\le p_{b-2}\), \(p_{b-4}\le p_{b-2}/2\) and \(p_{b-5}\le p_{b-2}/8\). This contradicts the gap. Thus \(b2^b>8e^y\) and for \(0\le r\le4\) the reverse ratios give \(p_{b-r-1}\ge 3.98\cdot2^{-r}p_{b-r}\) once \(b\ge1000\). Summing the first five lower bounds proves the claim.

For \(x=n-sb\), \(j=K-s\), put \[
 C_s=\mathbb E M_s^{\rm graph}\cdot\frac{x!}{j!}Z_{b-1}(y)^j e^{-xy}.
\] Marking the last block and cancelling factorials gives \[
 (s+1)C_{s+1}\le (K-s)p_b C_s,\qquad
 C_{s+1}\le (23/24)C_s\quad(s\ge s_0).
\] Hence for \(bs>.05n\), \[
 C_s\le n e^{-n/(4000b)}\mathbb E M_{s_0}^{\rm graph}\cdot e^{\ell_K(s_0,0)}.
\] \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Cutoff.lean}{Cutoff.lean} proves this as \nolinkurl{Replica.Cutoff.heavy_bound}. The geometric comparison uses only a single term from the preceding estimate and skips the divergence minimization in IV.

\textbf{Excluding excess at the random integer.} The preceding two finite bounds give a direct alternative to the comparison at \(K'\) above. We detail how to use them without requiring the graph log-sum estimate to hold simultaneously at all \(K\).

Consider the deterministic integers \(j\le n\) in the finite bracket with gap at least \(2.54\). Call an integer light if \[
 \mathbb E M_{s_0}^{\rm graph}\cdot e^{\ell_j(s_0,0)}\le e^{4n^{.99}}.
\] For each light integer and each \(s\) beyond the cutoff, the probability of a cap-\(b\) colouring with exactly \(j\) classes including exactly \(s\) classes of size \(b\) is at most \(C_s\). Indeed fix the \(s\) classes, apply the marked-block bound of §5 to the remaining vertices and use independence of the two sets of internal edges. As \(n/(4000b)\ge4n^{.99}+4\log(n+1)\) eventually, summing over these pairs costs at most \(1/(n+1)\).

For the other integers take only the smallest, \(j_*\). If there is none, omit this step. The estimate in \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Anchor.lean}{Anchor.lean} implies \(F_{j_*}>2n^{.99}\) with high probability. Hence \(j_*>\widehat K\) and the Lipschitz bound places it more than \(\sqrt n\) above \(\widehat K\). The slope bound used here is \(n^{o(1)}\).

Start with an exact \(k=\max\{0,\lfloor\widehat K-t\rfloor\}\) colouring violating the cutoff, \(t=n^{v+o(1)}\), \(v<1\). As in §5, split off singletons from classes larger than \(b\) until none remains. This keeps all original size-\(b\) classes, and costs at most the number of independent \((b+1)\)-sets, at most \(\sqrt n\) with high probability. The resulting integer \(j\) satisfies \(k\le j\le k+\sqrt n\). The root gap exceeds \(2.55\) with high probability by §1, so \(j\) is in the stated bracket and its gap exceeds \(2.54\). Consequently \(j\) must be light, which was excluded above.

\href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Excess.lean}{Excess.lean} proves this argument as \nolinkurl{Replica.Cutoff.excluded}. The result holds with either choice of matching layers. In particular it excludes the excess-colouring exception unconditionally, with no regularity assumption.

\textbf{Close hulls in the positive construction.} If the menu is pruned as in \hyperlink{ss6-5}{VI~§5}, deleting a single \(b\)-label from the menu changes the log by at most \[
        \log\big(1+n^{-\delta+d_{\max}+o(1)}\big),\qquad
                 d_{\max}=-A\log(.95)<.15,
\] by deleting that label in every term that uses it and applying the one-step estimate \hyperlink{eq4-5}{IV~(5)}. This map is injective from those terms, even with both sizes present. There are at most \(n^{\delta+o(1)}\) such labels by the overlap count at intersection \(b-1\) and Markov. Thus the total change is at most \(n^{\min(\delta,.15)+o(1)}\) and the root displacement is at most this bound divided by \((1+o(1))bL\). The two cutoffs remain fixed. In particular at \(\delta=0\) the log cost is \(n^{o(1)}\). The \textbf{conditioning} always keeps every actual label. No \(a\)-label is removed at the transition.

Here is a version that proves the required pruning estimate without the sharper minimum in the exponent. \texttt{Large.pruned} in \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Pruning.lean}{Pruning} removes all \(b\)-labels having a distinct visible neighbor with intersection \(b-1\). The expected number of ordered pairs is at most \(\mu_b bn/2^{b-3}\) by the near-diagonal slice estimate. Suppose \(4t(b+1)b\le n\), true throughout the second cutoff for large \(n\). In the ratio proof of \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Ceiling.lean}{Ceiling} use \(n'=n-2t(b+1)\) as the reference size. After the insertion the actual residual size is at least \(.95n-t(b+1)\ge .95n'\). Also \((n/n')^b\le2\) by Bernoulli's inequality. Thus each insertion costs at most \(2C\) on the log scale, with \(C\) computed at \(n\). This applies simultaneously to every retained residual term, including those whose \(b\)-cutoff is given by the original \(n\). The product of the pair expectation and \(2C\) has exponent \(\tau<.15\), giving a uniform log loss below \(n^{.15}\) with high probability. This weaker precision suffices for (1) with any chosen \(v>\max(\delta,.15)\) below the transition and \(v=1/4\) at it. At the endpoint take \(.15<v<1/2\) when using this version.

\hypertarget{ss8-3}{}\subsection{3. The uniform discrepancy at the transition}\label{aux8-the-uniform-discrepancy-at-the-transition}

Let \(H\) be the union of internal pairs of \(Y\), as in V, and \(\kappa=m\binom b2/\binom n2\). For \(\delta=1/3\), \[
       \max_{V\subset[n]}\left||H[V]|-\kappa\binom{|V|}2\right|
                               \le n^{1+\delta/2+o(1)}               \tag{\hypertarget{eq8-2}{2}}
\] with probability tending to one. Here is a direct proof using the off-diagonal bound of \hyperlink{eq3-2}{III~(2)} and the covariance comparison in \go{13}{XIII}. It is formalized in \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Discrepancy.lean}{Discrepancy}, \texttt{Uniform.transition}. For each vertex set \(V\) put \(a_V(U)=\binom{|U\cap V|}2\). For a label family \(S\) write \[
 D(S)=\max_V\left|\sum_{U\in S}a_V(U)-\kappa\binom{|V|}2\right|.
\] The centering follows by counting the labels through each pair. A label insertion changes \(D\) by at most \(b^2\), hence each mixed second difference is at most \(2b^2\). The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Compare.lean}{Palm comparison} bounds the increase in its expectation from independent indicators to the actual family by \(b^2\) times the ordered off-diagonal covariance sum, or \(n^{2\delta+o(1)}\).

For independent indicators, the log moment generating function of each centered sum at either sign of \(t\) is at most \(2m(tb^2)^2\) for \(0<t b^2\le1/2\). This uses \(1-p+pe^x\le\exp(px+2px^2)\) for \(x\le1/2\). Sum over both signs and all \(2^n\) choices, then use Jensen to obtain \[
 t\,\mathbb E_{\rm iid}D\le(n+1)\log 2+2m(tb^2)^2.
\] Taking \(t=n^{-\delta/2}\) bounds the mean discrepancy by \(n^{1+\delta/2+o(1)}\).

To pass to the union of pairs, the lost multiplicity for all \(V\) is bounded by the sum of common pair counts over distinct active labels. When a pair is shared the joint visibility probability is at most twice the covariance. Thus the loss has expectation at most \(n^{2\delta+o(1)}\). Markov proves (2). In particular \(|\lambda_V-\kappa f|\le n^{1/6+o(1)}\) simultaneously for every \(|V|\ge n/2\) and \(0\le f\le nb\) by \texttt{Uniform.residual}.

\hypertarget{ss8-4}{}\subsection{4. Slot upper bounds, including dense hole clusters}\label{aux8-slot-upper-bounds-including-dense-hole-clusters}

For any residue and \textbf{any} profile with cap \(c\), \(x\ge(.95-o(1))n\) and \(k=O(n/b)\) classes, let \(h\) count internal pairs of \(H\) in a uniform placement. Write \(d=-A\log(x/n)\), and let \(u=2\) or \(u=2e^\kappa\). Uniformly, \[
 \begin{split}
 \log\mathbb E_\pi u^h&\le n^{\max(\delta,d)+o(1)},\\
 \log\mathbb E_\pi u^h&\le \lambda_V+n^{.15+o(1)}
                                   \quad(\delta=1/3).               
 \end{split}\tag{\hypertarget{eq8-3}{3}}
\] Here \(|\kappa|=n^{-1+\delta+o(1)}\).

To prove this, expand over marked subsets of \(H\) with activity \(u-1\) per selected edge. A connected support of size \(j\ge2\) must be in one class; its numerator factor is \(\sum_i k_i(i)_j\le k(c)_j\). For vertex-disjoint supports with total occupancy \(z\) the denominator is \((x)_z\); allowing repeated class choices with the indicated individual numerators is an upper bound. First use \(x^z\) in the denominator and call the resulting single-support quantities activities. The total size-two activity is \textbf{exactly} \((u-1)2 f |H[V]|/x^2=(1+O(\kappa+1/x))\lambda_V\). Its exponent is at most \(\delta\).

The geometry and connected counting from \hyperlink{ss5-2}{V~§2} apply also here with \(\Delta_H\le n^{\delta+o(1)}\). Write \(M\) for the largest base intersection of a support. For \(M\le .55 b\) the bounded-\(j\) activities sum at each \(j\) to at most \(n^{2-j+(j-1)\delta+o(1)}\), and for growing \(j\) the additional exponent at most \(.55j+o(j)\) still gives geometric decay. These bounds remain valid after fixed exponential factors \(e^{O(j)}\). In particular this part for \(j\ge3\) is negligible. For \(M>.55b\) the inside cost is bounded by \[
            k |Y|\binom{b+1}M(c)_M x^{-M}u^{\binom M2}.
\] At \(M=c=b-1\) this is at most \(n^{d+o(1)}\), since \((c)_c\,2^{\binom c2}/x^c=(1+o(1))/\mu_c(x)\). Each of the next twenty downward steps gains \(n^{-1+o(1)}\) by the consecutive ratio, and the further ones gain a fixed power. Growing \(r=j-M\) exterior vertices adds a factor at most \((O(jb\Delta_H/x)\,u^{r/2+O(1)})^r\) as before (choose neighboring support points and then the extra slots), at most \(n^{-(.21-o(1))r}\). Here \(u^{O(b^2)}\) differs from the corresponding power of 2 by a factor \(1+o(1)\).

We justify that restoring the falling denominator does not destroy these estimates. Call a support large when \(M\ge b-20\). All disjoint collections of large supports cover at most \((.24+o(1))n\) vertices with high probability. Indeed extract \(b-21\) points inside one original label per support; this is possible even in a hull missing one pair. These shortened sets are disjoint, and at most one is used from any hull. Product probabilities for the original labels pay a factor \(2^{O(j_0)}\) for \(j_0\) labels by the geometry of \hyperlink{ss6-5}{VI~§5}. Marking the discarded points costs at most \(b^{21j_0}\). The first moment upper bound for \(j_0\) shortened disjoint sets is thus \[
     (2^{O(1)} b^{21})^{j_0}\frac{m^{j_0}}{j_0!}
           \frac{(n)_{(b-21)j_0}}{(n)_{b-21}^{j_0}}.
\] At \((b-21)j_0/n=.24+o(1)\) this has strictly negative log rate per \(n\), as in §2. A larger collection contains one of that size. The discarded bounded number per support adds \(o(n)\) vertices in total.

Writing \(z_1,z_2\) for large and other occupancies, we therefore have \[
             x^{z_1+z_2}/(x)_{z_1+z_2}\le e^{.15z_1+2z_2}.
\] Indeed \(g(z_1/x)/(z_1/x)<.15\) on this range (and the sum of \(-\log(1-j/x)\) is bounded by the corresponding integral), and \((x-z_1)_{z_2}\ge ((x-z_1)/e)^{z_2}\). Charge an additional \(e^{1/L}\) per occupied point. The modified large activities sum to at most \(n^{.15+.15A+o(1)}\), and the others sum to at most \(n^{\delta+o(1)}\) plus \(o(1)\) since \(e^{2b}\) cannot undo the twenty powers saved on near-base but nonlarge supports. Hence occupancy above \(n^{.7}\) is negligible by the exponential series. Below this cutoff restore the denominator instead by \(e^{O(n^{-.3}z)}\). The leading size-two activity changes by \(O(\lambda_V n^{-.3})\), the others above size two sum to at most \(n^{d+o(1)}\). This proves both bounds of (3).

\subsubsection{A finite permutation bound for placement averaging}\label{aux8-a-finite-permutation-bound-for-placement-averaging}

The following variant uses a single support per block and avoids enumerating profiles. For \(S\subseteq V\) take \(H[S]\) to be the holes induced on \(S\). Use the family \(\mathcal E\) of all \(S\) having no isolated vertices in \(H[S]\), including the empty set. Give \(\varnothing\) weight \(w(\varnothing)=1\) and nonempty \(S\) weight \(w(S)=u^{|H[S]|}-1\). For any block \(D\) we have \[
 u^{|H[D]|}\le\sum_{S\in\mathcal E,\ S\subseteq D} w(S).
\] Indeed the empty support and the endpoints of all edges in \(H[D]\) already suffice. The leading size-two contribution is exactly \(u-1\) per available pair.

Fix a partition \(D_1,\ldots,D_j\) of \(V\) and use a uniform permutation \(\sigma\) of \(V\) to form the blocks \(\sigma^{-1}D_i\). For a choice \(S_1,\ldots,S_j\) of supports, simultaneous inclusion requires them to be disjoint. With \(z=|\bigcup_i S_i|\), the number of admissible permutations is at most \[
 (x-z)!\prod_i (|D_i|)_{|S_i|}.
\] Choose an injection into the corresponding block for each support. For each fixed tuple of injections, at most \((x-z)!\) permutations induce the tuple since the permutations agree on all chosen points.

Suppose that for every feasible tuple \[
 (x-z)! \le x!\sum_a c_a\prod_i q_a(S_i)
\] with nonnegative \(c_a,q_a\). The average of the product of the block bounds, with arbitrary nonnegative block factors \(d_i\), is then at most \[
 \sum_a c_a\prod_i
 \left[d_i\sum_{S\in\mathcal E} w(S)(|D_i|)_{|S|} q_a(S)\right].
\] The sum over all partitions is invariant under every such permutation, so this estimate applies directly to the residual first moment. \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Slots.lean}{Slots.lean} proves the counting and averaging formulas and the resulting sufficient condition for regularity as \nolinkurl{Replica.Slots.assignment}, \texttt{average} and \texttt{sufficient}. The uncorrected conditional estimate supplies its law hypothesis via \texttt{single}. The transition requires the stronger law in V. The sum over supports still needs the geometric estimates above, including the treatment of disconnected supports.

\subsubsection{Two bounds for the falling denominator}\label{aux8-two-bounds-for-the-falling-denominator}

A finite form of the occupancy argument is convenient for \texttt{Slots.sufficient}. Let \(a(S)\in[0,|S|]\) count the points of a support charged at the lower rate, and suppose \(a=\sum_i a(S_i)\le .255x\) for every feasible tuple. Take \(0<r\le1/2\) and \(\eta>0\). Use two terms in the preceding sum, with \[
\begin{aligned}
 c_0&=1,&q_0(S)&=(e^r/x)^{|S|},\\
 c_1&=e^{-\eta xr},&
 q_1(S)&=(e^{.15+\eta}/x)^{a(S)}(e^{2+\eta}/x)^{|S|-a(S)}.
\end{aligned}
\] For \(r=n^{-.3}\) and \(x\asymp n\), \(xr\asymp n^{.7}\). One may take \(\eta=1/\log n\) here. The bounds also allow the fixed slack \(.001\) and the halved parameters used in V. To prove the bounds, pair opposite factors in the falling product, giving \((x)_z^2\ge [x(x-z)]^z\). For \(z\le xr\), \(1-r\ge e^{-2r}\), which gives the first term. Otherwise apply pairing to the first \(a\) factors and use \(1-.255\ge e^{-.3}\). For the rest, \((x-a)_{z-a}\ge ((x-a)/e)^{z-a}\ge(xe^{-2})^{z-a}\) by the binomial lower bound and the factorial estimate. Since \(e^{\eta(z-xr)}\ge1\) this gives the second term.

\href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Occupancy.lean}{Occupancy.lean} proves these estimates and \nolinkurl{Replica.Slots.criterion}. For the uncorrected law with \(u=2\), \(d_i=1\) and \(t\ge4\), it suffices to bound the two individual block sums by \(e^\ell\) and \(e^h\) respectively, with \(j\ell\le t/4\) and \(jh\le\eta xr\) where \(j\) is the number of blocks. This gives regularity at cost \(t/2\) for the given residue.

\subsubsection{Shortened labels without a hull assumption}\label{aux8-shortened-labels-without-a-hull-assumption}

The occupancy hypothesis in \texttt{Slots.criterion} has an unconditional graph proof. Set \(a(S)=|S|\) if \(S\) meets some member of \(Y\) in at least \(b-20\) points, and \(a(S)=0\) otherwise. Call a label spoiled if it shares a pair with a different observed label. The joint probability of any two such potential labels is at most twice their covariance since sharing at least one pair doubles the product probability. The off-diagonal covariance estimate and Markov therefore give at most \(n^{.8}\) spoiled labels with high probability. Disjoint supports of size less than \(b\) cannot use the same label twice when \(b>40\).

For the other supports choose \(r=b-20\) points of a clean label inside each support. The resulting \(r\)-sets are disjoint. The corresponding original labels have pairwise disjoint internal edge sets. For \(s=\lfloor .24n/b\rfloor\) the probability of such a witness of size \(s\) is at most \[
 |\mathcal M_{n,r,s}|\binom{n-r}{b-r}^{s}2^{-s\binom b2}
 \le \frac{(\mu_b b^{20})^s}{s!}
       \exp\left(-\frac{r^2 s(s-1)}{2n}\right),
\] where \(\mathcal M_{n,r,s}\) consists of all matchings of \(s\) sets of size \(r\). In the first moment we require only disjoint internal edge sets of the extensions, dropping all other information about the observation. The log of the upper bound divided by \(s\log n\) has negative limit \(\delta-.24/\log 2\). With high probability the charged supports thus use at most \(b(s+n^{.8})\le .241 n\) points, less than \(.255 x\) for every \(x\ge .949n\). \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Short.lean}{Short.lean} proves this simultaneous conclusion as \nolinkurl{Replica.Short.uniform}. This also covers a support meeting a hull of size \(b+1\) in at least \(b-19\) vertices when the hull contains an observed \(b\)-set.

\subsubsection{Averaging over sets of slots}\label{aux8-averaging-over-sets-of-slots}

Here is another way to estimate the support sums. It treats disconnected supports automatically. Let \(\Omega\) be a good graph event. On it let \(\mathcal B(G)\) be a family of bases from a fixed universe \(\mathcal U\) of vertex sets. Assume every hole lies in a base, and that each base differs from some observed \(b\)-set by at most one extra vertex. Assume also the following product bound for any \emph{distinct} \(U_i\in\mathcal U\): \[
 \Pr(G\in\Omega,\ U_i\in\mathcal B(G)\text{ for all }i)\le\prod_i p(U_i).
\] No independence of the bases is assumed.

Fix \(0\le \ell\le h\). Charge a support \(S\) rate \(\rho(S)=\ell\) when it meets some observed label in at least \(b-20\) points, and \(h\) otherwise. For \(T\) of size at least two write \[
 \tau(T)=\begin{cases}\ell& |T|\ge b-19,\\ h&\text{otherwise},\end{cases}
\qquad
 w(T)=e^{\tau(T)|T|} 2^{\binom{|T|}2}
          \sum_{U\in\mathcal U,\ U\supseteq T}p(U).
\] For a fixed \(S\) take the distinct intersections \(T=S\cap U\) of size at least two over the observed bases. If \(S\) has no isolated vertices in \(H[S]\), these \(T\) cover \(S\). They also cover its holes, and \(\tau(T)\ge \rho(S)\). Assign to each \(T\) one witnessing base. This assignment is injective because the intersections are distinct. By the product bound and summation over assignments, \[
 \mathbb E[\mathbf1_\Omega\mathbf1_{S\in\mathcal E}
                e^{\rho(S)|S|}2^{|H[S]|}]
 \le \sum_{\mathcal R:\,\bigcup\mathcal R=S}\prod_{T\in\mathcal R}w(T).
\] Each family \(\mathcal R\) here consists of distinct subsets of size at least two.

Multiply by \((j)_{|S|}/n^{|S|}\) and sum over \(|S|\ge3\). The multiplier is at most the probability that a uniform \(j\)-set \(J\) contains \(S\). For fixed \(J\) the unrestricted sum over the families is exactly \(\prod_{T\subseteq J,\ |T|\ge2}(1+w(T))\), since the union recovers \(S\). Subtract the empty family and all singleton families on a pair. With \(W_i=\sum_{T\subseteq J,\ |T|\ge i}w(T)\), the remaining sum is at most \[
 e^{W_2}-1-W_2+W_3\le2W_2^2+W_3\qquad(W_2\le1/2).
\] Thus any uniform bound on the right controls the expected weighted support sum on \(\Omega\). This argument counts all the masks on \(j\) slots together. It neither restricts the number of connected components nor loses a factorial near \(j=b-1\). \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Cover.lean}{Cover.lean} proves this reduction as \nolinkurl{Replica.Cover.total}. It leaves the construction of the bases and the estimates for \(W_2,W_3\) as separate steps.

\subsubsection{Uniform bounds on the slot sums}\label{aux8-uniform-bounds-on-the-slot-sums}

Take \(\mathcal U=\binom{[n]}b\cup\binom{[n]}{b+1}\) and \(p(U)=c2^{-\binom{|U|}2}\) with \(c=n^{o(1)}\). In the next estimates only, use \(a=1+\delta\) for the exponent as in Lean. Write \(\mu=\mathbb E|Y|=n^{a+o(1)}\) and \(A=2/\log 2\), so \(b\sim A\log n\). For \(|J|+d\le b\), \(k\le3\), \(d\le2\) and \(0\le \ell\le h\le3\), \[
 W_k\le 2c \sum_{q=k}^{b-d}
 e^{\tau(q)q}D_q,\qquad
 D_q=\mu\binom{b+1}q^2 2^{\binom q2}/\binom nq.
\] Indeed, the sum of the payments over sets of size \(r\) containing a fixed \(q\)-set equals \(c\mu_r\binom rq/\binom nq\), with \(\mu_r=\binom nr2^{-\binom r2}\) and \(\mu_{b+1}\le\mu\) eventually.

For \(5q\le b\), the summand without \(2c\) is bounded above by \(\mu ((b+1)^2 e^3 z/n)^q\), where \(z=4\) for \(q\le4\) and \(z=2^{b/10}\) otherwise. For \(5q\ge b\) put \(s=b-q\). Cancelling \(\mu\) against the denominator up to a factor \(n^s2^{-\binom b2}\) gives the bound \[
 (b+1)^2 e^{\tau(q)b}\left((b+1)^2 n/z\right)^s,
\] where \(z=2^{b-51}\) for \(s\le100\) and \(z=2^{3b/5-1/2}\) otherwise. For \(s\ge20\) even the cost \(e^{3b}\) is absorbed by the resulting powers. These four bounds give \[
 W_k\le n^{\max(a-k,A\ell-d)+o(1)}.
\] In particular for \(a\le4/3\) and \(d=1\), the bound on \(2W_2^2+W_3\) is \(o(n^{-.83})\) when \(\ell=.055\), and \(o(n^{-.37})\) when \(\ell=.21\). \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Rates.lean}{Rates.lean} proves the finite estimate \texttt{Cover.sum\_bound} and its exponent \texttt{Cover.bill\_rate}.

\subsubsection{Controlling overlaps by using two adjacent sizes}\label{aux8-controlling-overlaps-by-using-two-adjacent-sizes}

Call a set \emph{bare} if it spans at most one graph edge. For a family of \(r\) sets of size at most \(b+1\), let \(E\) be the union of their internal pairs. The probability that all are bare is at most \([2(b+2)^2]^r 2^{-|E|}\). In fact, for each set we may specify its unique present pair or specify none. Together these choices fix all present pairs on \(E\), at most \(r\) in number. Even charging only for the absent pairs gives the stated bound.

For two bare \(b\)-sets meeting in \(q\) vertices the union has \(2\binom b2-\binom q2\) pairs. Sum first over the first set, then over the intersection, then over all second sets containing that intersection. By the preceding summand estimate with \(k=3\) and \(\ell=h=0\), the probability of some such pair with \(3\le q\le b-d\) is at most \[
 n^{a+\max(a-3,-d)+o(1)}.
\] This tends to zero for \(d=2\) when \(a\le4/3\). Repeating at size \(b+1\) replaces \(a\) by \(a-1\) and lets us take \(d=1\). Thus distinct bare \((b+1)\)-sets meet in at most two vertices with high probability. \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Clash.lean}{Clash.lean} proves the joint estimate and this general overlap bound as \texttt{Cover.simultaneous} and \texttt{Cover.no\_clash}.

\hypertarget{constructing-the-bases}{}\subsubsection{Constructing the bases}\label{aux8-constructing-the-bases}

Use every bare \((b+1)\)-set containing an observed label, and include each observed label not contained in any such set. This covers all holes. Outside the two overlap events just estimated, distinct bases meet in at most three points. To check the only remaining case, suppose a retained \(b\)-set meets another base in four or more points. It then meets an observed label inside that base in at least three. They must be distinct and meet in exactly \(b-1\) points. Their union spans at most one edge and hence would have excluded the retained set.

Join two bases if they share a pair. For any family of bases with maximum degree at most three in this graph, every base shares at most nine of its pairs with all other bases together. Inserting bases in succession gives \[
 |E|\ge\sum_U \binom{|U|}2 -9r.
\] With \(c=2^{10}(b+2)^2\) the joint estimate for bare sets now gives the required product bound. \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Bases.lean}{Bases.lean} proves \texttt{Cover.base\_covers}, \texttt{Cover.separate} and \texttt{Cover.base\_moment}.

It remains to check the degree bound. On the separation event proved above, any center and three distinct neighbors form a four-set family to which the joint estimate applies, since its \emph{internal} degrees cannot exceed three. The total payment of possible centers is \(n^{a+o(1)}\). For a fixed center, sum over its pairs and then over all sets in \(\mathcal U\) containing the given pair. The total payment of possible neighbors is at most \(n^{a-2+o(1)}\), by the same estimate for \(D_2\). Dropping distinctness after applying the joint bound, the probability of such a star is at most \[
 n^{a+3(a-2)+o(1)}=o(1).
\] Hence we may even impose maximum degree two on the good event. \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Stars.lean}{Stars.lean} proves \texttt{Cover.no\_bad}, which gives the required maximum degree three and separation simultaneously for all \(0\le a<3/2\).

Finally, apply Markov's inequality to the sum over all supports of size at least three, with the largest slot count \(j=b-1\). With high probability the sum is at most \(n^{-.82}\) at rates \((.055,.055)\) and at most \(n^{-.35}\) at rates \((.21,2.06)\). Both statements hold on the same event. They are unconditional for \(1\le a\le4/3\) by \texttt{Cover.no\_tails} in \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Tails.lean}{Tails.lean}.

\subsubsection{Restoring pairs}\label{aux8-restoring-pairs}

There is one empty contribution. Every nonempty support has at least two points, and each two-point support has exactly one marked edge. Mapping that edge back to its endpoints shows that their total number is at most \(|H[V]|\). Write \(x=|V|\ge.949n\) and \(0\le r\le.001\). The contribution of pairs to a block of size \(j\) is bounded above by \[
 |H[V]| (j)_2 \frac{z^2}{x^2},
 \qquad z=e^r \text{ or } e^{2+.001},
\] respectively. For larger supports we have \(n/x\le e^{.054}\), so the two rates in the preceding tail bounds dominate the corresponding prices after rescaling from \(x\) to \(n\).

In particular, when \(|Y|\le w\), the pair term is at most \(D=w b^4(2e^3/n)^2\). If \[
 D+n^{-.82}\le t/(4n),\qquad D+n^{-.35}\le .0009r,
\] the finite permutation bound applies to every such residue with at most \(n\) remaining colours and \(t\ge4\), on the event of the two tail bounds and the sparse occupancy estimate. \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Pairs.lean}{Pairs.lean} proves both the estimate preserving the pair coefficient (\texttt{Slots.weight\_bound}) and this coarse corollary (\texttt{Slots.residual\_control}).

\hypertarget{ss8-5}{}\subsection{5. Comparison with the ordinary chromatic number}\label{aux8-comparison-with-the-ordinary-chromatic-number}

Take \(K_-\) the integer part of \(\widehat K-n^v/2\). A colouring with at most \(\widehat K-n^v\) colours yields one with exactly \(K_-\), whose large classes are in the selected sizes and obey both cutoffs, with high probability. Indeed use §2, splitting any larger classes in the single-size model at a total cost \(n^{\delta+o(1)}=o(n^v)\), then refine smaller classes on the residue, whose size is at least \((.95-o(1))n\). In the mixed case there are no larger classes to split.

Given the actual family \(Y\), for any fixed matching and residual profile the conditional properness probability for a placement is at most \(q^{f-h}\) by Harris, and at the transition one has the sharper (2) of V. Thus after placement averaging the error over the product first moment is at most \(\exp(o(n^v))\) by (3): at the transition use \(u=2e^\kappa\) and cancel \(-\kappa f\) against \(\lambda_V\) up to (2), and at endpoints use \(d=o(1)\). Summing over the \(\exp(O(L^2))\) profiles and all matchings therefore costs at most \(\exp(F_{K_-}+o(n^v))\) by \hyperlink{ss6-1}{VI~§1}. This tends to zero since the slope gives \(F_{K_-}\le-\Omega(bL n^v)\). The large-\(s\) exclusion in §2, which was unconditional, is used as a separate exceptional event, not as extra information in the conditional law. This proves the lower side of (1).

For the upper side put \(K_+=\lceil\widehat K+n^v/2\rceil\). The pruned log sum is still at least \(\Omega(bL n^v)\) by the slope and §2. Choose the largest term grouped by the polynomially many size types. With \(N_0\) its matching count and the rounded profile on the common residue size, (1) of VII holds by the rounding error of \hyperlink{ss6-1}{VI~§1}. The actual conditional comparison of VII applies, with discrepancy (2) at the transition. Appending the matching and paying \(o(n^v)\) extra colours gives the upper side of (1).

\subsubsection{An exact residual bound}\label{aux8-an-exact-residual-bound}

Here is a shorter way to perform the first-moment summation. It avoids both rounding and a count of the possible profiles. Condition on the observed family \(Y\) of independent \(b\)-sets, with \(b\ge 2\). This determines every larger independent set by testing its \(b\)-subsets. Put \(H=\bigcup_{B\in Y}\binom B2\). Given a fixed edge set \(E\), write \(R=E\setminus H\). Every graph with this observation and with \(E\) absent has \(2^{|R|}\) distinct possible extensions obtained by adding any subset of \(R\). These graphs retain the observation since no edge from \(H\) was added. The original graph is recovered by deleting \(R\). This proves the conditional bound \(2^{-|R|}\), including all dependencies arising from forbidding additional independent \(b\)-sets.

On a fixed residue \(V\) of size \(x\) let \(M(V,j)\) sum \(2^{-f(P)}\) over partitions into exactly \(j\) nonempty blocks of size less than \(b\), where \(f(P)=\sum_{D\in P}\binom{|D|}2\). Mark a block and remove it. Then \[
(j+1)M(V,j+1)\le \sum_{D\subseteq V,\ 1\le |D|< b}
 2^{-\binom{|D|}2}M(V\setminus D,j).
\] Induction, grouping the marked block by size and using \(\binom xi(x-i)!=x!/i!\), gives for every real \(y\) and \(x,j\ge 1\) \[
M(V,j)\le \frac{x!}{j!}Z_{b-1}(y)^j e^{-xy}
\le x\exp\{g(x)-g(j)+j\log Z_{b-1}(y)-xy\},
\qquad g(z)=z\log z-z.
\] Here \(Z_{b-1}(y)=\sum_{1\le i<b}e^{iy}/(i!\,2^{\binom i2})\). The last step uses the elementary log-factorial bounds of VI. If within every fixed \(f\) the placement average of \(2^h\) is at most \(e^r\), the conditional probability of admitting any such partition is at most \(e^r M(V,j)\) by the union bound. An estimate uniform over profiles suffices by averaging over profiles at fixed \(f\). At the transition apply the same summation directly to the corrected conditional probabilities from V.

\href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Residue.lean}{Residue.lean} proves the finite conditioning, marked-block induction, log-factorial comparison and reduction to placement averages in \nolinkurl{Replica.Residue}. The slot estimates above suffice for the single-size lower bound derived below. The sharper transition correction is handled separately below.

\subsubsection{Adaptive choice of the integer}\label{aux8-adaptive-choice-of-the-integer}

Set \(k=\max\{0,\lfloor\widehat K-t\rfloor\}\) with \(t\ge0\) and \(4(t+1)b^2\le n\). Assume \(b\ge 50\) and the cutoff \(m_+\) on \((b+1)\)-sets satisfies \(20m_+(b+1)\le n\). On the root event of §1 we have \(n/(b-9/4)\le\widehat K\le n/(b-7/2)\). Thus
\[
 n/(b-2) \le \widehat K-(t+1) \le k \le \widehat K-t \le n/(b-4),
\]
since \(n/(b-9/4)-n/(b-2)\ge n/(4b^2)\). This places \(k\) in the finite bracket, independently of \hyperlink{eq4-4}{IV~(4)}. The unit lower bound on the slope already gives \(F_k\le-t\).

For each allowed pair of matchings write \(V\) for the remaining vertices and \(j\) for the remaining colours. Call the observation regular at \((k,r)\) when, for \textbf{every} such pair, the sum of the actual conditional survival probabilities over the residual partitions is at most \(e^r M(V,j)\). Use the bound above with the stationary tilt for this pair and sum over the pairs. Given a regular observation, the probability of admitting an exact \(k\)-colouring of the allowed form is at most \[
n e^{r+F_k}\le n e^{r-t}.
\] The integer \(k\) is fixed on each observation fibre. Summing over the fibres proves the same upper bound for the joint event of root validity, regularity and existence of the colouring. There is no union bound over choices of \(k\) and no further conditioning on typical properties of the colouring.

\href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Conditional.lean}{Conditional.lean} proves this last bound as \nolinkurl{Replica.Residue.at_lower} under the explicit slope hypothesis \texttt{Mixed.steep}. It uses the actual mixed partition function, including both cutoffs. The probability of irregular observations must still be estimated separately.

\subsubsection{\texorpdfstring{Passing from \(\chi\) to exact colourings}{Passing from \textbackslash chi to exact colourings}}\label{aux8-passing-from-chi-to-exact-colourings}

For \(z=b\) in the single-size case and \(z=b+1\) in the two-size case, begin with a minimum colouring. The number of additional colours needed to cap the classes at \(z\) is at most the number of independent \((z+1)\)-sets. Indeed, while some class is too large, split off one vertex as a singleton. This strictly decreases the number of \((z+1)\)-sets contained in single colour classes. Each such set was independent in the original graph. As long as the resulting number of classes is at most \(k\le n\), split further to obtain exactly \(k\) classes without increasing the cap.

Assume \(\chi\le\widehat K-2t\) and at most \(t\) independent \((z+1)\)-sets. In the two-size case also assume at most \(m_+\) independent \((b+1)\)-sets. The procedure succeeds with \(k=\max\{0,\lfloor\widehat K-t\rfloor\}\). Unless there is an exact \(k\)-colouring violating the cutoff on the number of \(b\)-classes, it gives the required matching pair and residual partition. Consequently the preceding bound \(n e^{r-t}\) holds for the joint event consisting of these assumptions, root validity, regularity, and absence of such a cutoff violation. \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Refinement.lean}{Refinement.lean} proves this as \nolinkurl{Replica.Residue.chromatic}, starting from the ordinary chromatic number. The cutoff exception is a separate graph event and does not enter the conditional law.

\href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Below.lean}{Below.lean} removes root failure and the large-class count conditions from this estimate. For \(t=n^{v+o(1)}\), with \(v<1\) and \(v>\delta\) for a single size or \(v>0\) at the transition, the probability of \[
\chi\le \widehat K-2t,\qquad
\text{regularity at }(k,t/2),\qquad
\text{no cutoff violation at }k
\] tends to zero. This uses one or two consecutive size ratios for the counts, followed by Markov's inequality and \(n e^{-t/2}=o(1)\). For \(\delta\le .07\) the no-violation condition also drops out by the first moment for matchings. The precise results are \nolinkurl{Replica.Residue.low_single}, \texttt{low\_transition} and \texttt{low\_sparse}. The exclusion in §2 removes the cutoff condition for all phases considered here. The resulting \nolinkurl{Replica.Residue.single_bound} and \texttt{transition\_bound} in \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Excess.lean}{Excess.lean} leave only the irregular event for this side. The upper side of (1) requires a separate existence argument.

\subsubsection{Unconditional lower comparison for one size}\label{aux8-unconditional-lower-comparison-for-one-size}

Set \(r=n^{-.3}\) and \(t=n^{v+o(1)}\) for \(\max(\delta,.18)<v\le .5\). Take \(w=n^{(2+\delta+v)/2}\) in the pair estimate. Markov's inequality gives \(|Y|\le w\) with high probability. The resulting \(D\) is \(o(t/n)\) and \(o(r)\), so both inequalities there apply. Indeed every allowed residue has at least \(.949n\) points if \(1000m_+(b+1)\le n\), and the nonnegative integer \(k\) defined above is at most \(n\), including when the root was set to zero. This removes irregular observations from the lower comparison in this range.

Thus in the single-size case, including both endpoints, \[
  \Pr(\chi\le \widehat K-2t)=o(1).
\] For \(\delta<1/3\), choosing \(\max(\delta,.18)<v<(1-\delta)/2\) gives a power saving over the window exponent. \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/SingleSide.lean}{SingleSide.lean} proves this directly for the ordinary chromatic number as \nolinkurl{Replica.Residue.lower_single} and \nolinkurl{Replica.Root.single_side}. The theorem \nolinkurl{Replica.Root.single_of_above} reduces the two-sided comparison at these exponents to the upper side alone. At \(\delta=1/3\), \nolinkurl{Replica.Residue.lower_mixed} applies with \(m_+=\lfloor\sqrt n\rfloor\) and \(1/3<v\le.5\). This reduction uses only the lower comparison. The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/proofs/zigzag/ZigzagMenuFinish.lean}{final assembly} supplies the upper side through \nolinkurl{Profile.above_comparison}, using \nolinkurl{Transition.critical_above} at the transition.

\subsubsection{Unconditional lower comparison at the transition}\label{aux8-unconditional-lower-comparison-at-the-transition}

The cancellation in \hyperlink{cancellation-in-the-residual-placements}{V} gives the sharper result. Set \(|Y|\le n^{1.36}\), \(D\le n^{.7}\) in V, \(W=n^{.2}\) for the discrepancy, \(z=n^{-.85}\) per block and \(r=n^{-.3}\). The error \(\tau\) has upper bound \(n^{1/30+o(1)}\), so \(2b\tau\le zn\). The remaining small-price error is bounded by \[
 z+(4r\kappa+2W/n)b^2+n^{-.82}=n^{-.8+o(1)}.
\] This is at most \(t/(4n)\) for \(t=n^{v+o(1)}\) whenever \(.2<v<1\). The large-price error is at most \(.0002r\) by the coarse bound. All the graph conditions in this argument hold simultaneously with high probability. Consequently with \(m_+=\lfloor\sqrt n\rfloor\), \[
 \Pr(\chi\le \widehat K-n^{1/4})=o(1).
\]

\href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Critical.lean}{Critical.lean} proves this as \nolinkurl{Replica.Root.critical_side}. The combined theorem \nolinkurl{Replica.Root.lower_side} gives a lower comparison with a power saving for every \(1\le 1+\delta\le4/3\), using a single size below the transition and two there. This includes both endpoints. The intermediate reduction \nolinkurl{Replica.of_three} pairs this lower result with an upper comparison and two high-phase approximations. The final theorem uses \nolinkurl{Replica.of_two}, which combines the upper phases into a single comparison (\hyperlink{ss9-2}{IX~§2}).

\hypertarget{ss8-6}{}\subsection{6. Endpoint drift and the lower zigzag}\label{aux8-endpoint-drift-and-the-lower-zigzag}

For \(0<\delta\le1/3\) apply \hyperlink{eq3-5}{III~(5)} with the residual weights and use the median-root inversion of \hyperlink{ss4-4}{IV~§4}, now directly at the truncated root. This gives the upper and lower window exponents \((1-\delta)/2\) for the chromatic number by (1).

At either endpoint the upper window follows from independent vertex batches as in \hyperlink{ss4-5}{IV~§5}. For the lower window fix deterministic \(K\) anywhere in the bracket and plant a uniform independent \(b\)-set by removing its edges. The density ratio relative to the original graph law is \(|Y|/m\). Its variance is exactly the average of \(2^{\binom{|S\cap T|}{2}}-1\) over two independent uniform \(b\)-sets \(S,T\), by counting shared edge variables. By \hyperlink{eq12-1}{XII~(1)} this average is at most \(n^{-1+o(1)}\), since \(m=n^{1+o(1)}\) and the \(R\) of XII is \(n^{-1/2+o(1)}\). Cauchy--Schwarz bounds the total variation distance by \(n^{-1/2+o(1)}\). The planting never decreases \(F_K\). On the event in §2 of \(bs=o(n)\) for all actual matchings and \(|Y|\le 2m\), a fresh uniform \(b\)-set is disjoint from any particular such matching with probability \(n^{-o(1)}\) or greater, and is already known with probability at most \(2m/\binom nb=n^{-\omega(1)}\). The cutoff has room for one insertion, and its weight ratio is at least \(n^{-o(1)}\) uniformly by \hyperlink{eq4-5}{IV~(5)}. Averaging over the current weighted matching law therefore gives \[
       \mathbb E[\min(1,F_K^{\rm planted}-F_K)\mid G]\ge n^{-o(1)}.
\] Indeed for each new label the eligible fraction of matching mass is in \([0,1]\), and the extra terms from adjoining that label are distinct. Apply this drift to the clipped function \(s\mapsto\min(h+1,(s-z)_+)\), whose change for \(F_K\in[z,z+h]\) is at least the displayed truncated increment. Total variation bounds the expected change by \((h+1)n^{-1/2+o(1)}\). Hence the maximum interval mass tends to zero for \(h=n^{1/2-\epsilon}\), any fixed \(\epsilon>0\). Root inversion by the upper slope and (1) yield the endpoint lower windows.

This proves both sides for every limiting phase in \([0,1/3]\cup\{1\}\) without using a black-box colouring comparison. Parts IX--XI treat the remaining phases.

\clearpage
\hypertarget{part9}{}\section{The largest classes in the upper phases}\setlength{\parskip}{.18em}\setlength{\abovedisplayskip}{8pt}\setlength{\belowdisplayskip}{8pt}\label{aux9-zigzag-ix.-the-largest-class-menu-in-the-ordinary-graph}

We give a direct route to the two high-phase windows motivated by \href{https://hexagonmath.org/pdf/2611.00582v1\#page=11}{HHKK §§4--5}. This part treats the root, the exclusion below it and the interface for transferring positive constructions. Instead of planting in a no-large-set background, take a \textbf{fresh product graph} and use the monotone conditional repair from \hyperlink{ss7-5}{VII~§5}. In particular a fluctuation read out on the fresh graph can still be used for the graph with the exact list of largest classes. The positive second moments are separate.

\hypertarget{ss9-1}{}\subsection{1. Scales}\label{aux9-scales}

Write \(p=q=1/2\), \(L=\log n\), \(A=2/\log2\), and take a deterministic sequence with \(\phi=\{\alpha_0\}\to\delta\in(1/3,1)\). Use \(a=\lfloor\alpha_0\rfloor\), \(b=a-1\), \[
 \mu=\mu_a(n)=n^{\delta+o(1)},\qquad M=\mu_b(n)\asymp n\mu/a.
\] Let \(K_0\) be the real cap-\(b\) root of \(L_0(n,K_0,b)=0\) near \(n/K_0=u_0(n)\), with the notations of \go{4}{IV} and \go{6}{VI}. Its existence and slopes follow as in \hyperlink{ss8-1}{VIII~§1}. Let \(k_0=K_0\pi_b\) be the smooth top-class count at that root and set \[
 S_0=k_0^2/M=n^{1-\delta+o(1)},\quad
 d_n=aL,\quad w_b=\sqrt{S_0}/d_n,\quad w_a=(1-\phi)\sqrt\mu/a.
                                                                    \tag{\hypertarget{eq9-1}{1}}
\] Let \(\mathcal A\) be the actual independent \(a\)-sets of the graph, with \(T=|\mathcal A|\). For \(N_s\) matchings of size \(s\) in this menu put \[
 \begin{split}
 H_K(s)&=L_0(n-as,K-s,b)-S_0/2,\\
 F(K,\mathcal A)&=\log\sum_s N_s\exp H_K(s).
 \end{split}                                                       \tag{\hypertarget{eq9-2}{2}}
\] In particular the correction \(S_0\) is frozen once, not differentiated at a changing residue. Let \(K_\mathcal A\) be the root in \(|K-K_0|\le R_n=(\mu+S_0)L^3\), extended arbitrarily on exceptional events.

Uniformly throughout this bracket, \(0\le s\le 2\mu\), with \(x=n-as\), \(j=K-s\), \[
 \begin{gathered}
 \partial_K H_K=(1+o(1))d_n,\qquad
 H_K(s+1)-H_K(s)=(1-\phi+o(1))L,\\
 \frac{k^2}{\mu_b(x)}=S_0+O(n^{\max(0,1-2\delta)+o(1)})
                                  =S_0+o(\sqrt{S_0}),              
 \end{gathered}\tag{\hypertarget{eq9-3}{3}}
\] for \(k\) the rounded top count at \((x,j)\) in VI. Indeed \(x/j=u_0(x)+o(1)\) and the upper profile range of VI holds. The bounded centered tilt and the first derivative in \hyperlink{ss4-2}{IV~§2} apply. The insertion ratio for \(a\) is comparable to \(j/\mu_a(x)\) with \(\mu_a(x)=(1+o(1))\mu\). For the top count, the mean changes by \(O(L^2 R_n/n)\) and the tilted variance is bounded below, so \(|k-k_0|=O(L^2R_n)\), also for the smooth count. Finally \(|\mu_b(x)/M-1|=O(a^2\mu/n)\). These give (3) since \(\delta>1/3\). All estimates remain true using \(M\) in place of \(\mu_b(x)\) in the last line.

\hypertarget{ss9-2}{}\subsection{2. A deterministic center and random root}\label{aux9-a-deterministic-center-and-random-root}

The full family of size-\(a\) indicators admits a coupling to independent Bernoulli indicators of the same marginals with failure probability \(o(1)\). Indeed, take the indicator of any family event in \hyperlink{eq13-1}{XIII~(1)}. Its mixed differences have absolute value at most two. Hence the total variation distance is at most \(2\sum_{i<j}\operatorname{Cov}(I_i,I_j)\), where \(I_i\) indicates that the \(i\)-th candidate is independent. Use maximal coupling. Covariances vanish for pairs sharing no edge variable, and the sum of neighboring joint probabilities is at most \[
                n^{2\delta-2+o(1)}+n^{\delta-1+o(1)}=o(1)
\] by the intersection calculation of \hyperlink{ss3-2}{III~§2}, now with both sizes equal to \(a\). The two extreme intersections, \(2\) and \(a-1\), contribute the two displayed powers, respectively. In particular \(T\) is asymptotically standard normal after centering by \(\mu\) and scaling by \(\sqrt\mu\) (use the binomial central limit theorem); conditional sampling in the independent model is uniform without replacement and can be replaced by iid labels by the birthday bound. There are no larger independent sets with high probability by \(\mu_{a+1}(n)=n^{\delta-1+o(1)}\).

With high probability all incidence components have bounded size and distinct labels meet in at most one point. For the first statement, conditional on \(T\le2\mu\) in the iid model, the probability of the adjacencies of any fixed tree on \(l\) indices is at most \((a^2/n)^{l-1}\) by successively removing leaves. The union bound \(O_l((2\mu)^l(a^2/n)^{l-1})\) tends to zero for large enough fixed \(l\). The second follows already from the joint-probability estimate. Write \(H\) for all pairs in the labels. Thus \(\Delta_H=O(a)\), an exterior vertex has bounded adjacency into a base (one \(a\)-set), and common neighbors outside supporting bases are bounded, since there are boundedly many bases in the component and distinct ones have intersections of size at most one.

Let \(K_n\) be the zero of \(\mathbb E F(K,\mathcal A_{\lfloor\mu\rfloor})\) where the argument is an iid list of the indicated size. This and \(K_\mathcal A\) exist uniquely in the bracket whenever the list has at most \(2\mu\) entries: use the empty term, at most \(2^{2\mu}\) terms, and (3). Then \[
           K_\mathcal A=K_n-w_a(T-\mu)/\sqrt\mu+o_{\mathbb P}(w_a). \tag{\hypertarget{eq9-4}{4}}
\] Indeed replacing one label changes the log by \(O(L)\) by deletion, and by zero if both realizations are isolated from all the other labels. Thus at each fixed count \(t\le2\mu\) the variance is \(O(t^2 a^2 L^2/n)=o(\mu L^2)\) by Efron--Stein. Adding an isolated label raises the log by \((1-\phi+o(1))L\) by adjoining it to every previous matching. The exceptional probability \(O(ta^2/n)\) and the \(O(L)\) bound give the same drift in expectation. Telescope to any count within a fixed multiple of \(\sqrt\mu\) at \(K_n\), use tightness of the count and then the slope. This proves (4).

When \(\delta\le1/2\) there is also a single matching approximation. Select a maximum matching deterministically from the list, of size \(s_*\). The pair expectation gives \(T-s_*\le n^{o(1)}\) with high probability since \(\mu^2a^2/n\le n^{o(1)}\). Uniformly in the bracket, \[
              0\le F(K,\mathcal A)-H_K(s_*)\le n^{o(1)}.           \tag{\hypertarget{eq9-5}{5}}
\] Indeed the virtual full value \(H_K(T)\) differs from \(H_K(s_*)\) by \(n^{o(1)}\) and the sum over all subsets, ignoring feasibility, exceeds its exponential by a factor at most \((1+n^{-1+\delta+o(1)})^T\) by (3). For \(\delta>1/2\) we will keep the entire menu.

\subsubsection{Direct concentration and interval bounds for the corrected log sum}\label{aux9-direct-concentration-and-interval-bounds-for-the-corrected-log-sum}

The following route avoids the deterministic center calculation (4). It works with the actual largest-set graph throughout. Write \(F_0(K,G)\) for the \emph{uncorrected} truncated log sum over \(a\)-matchings with \(20as\le n\), and take deterministic \(\eta=n^{-\delta+o(1)}>0\) and \(z\). Set \[
 X(K,G)=F_0(K,G)+\eta X_b(G)+z,\qquad
 R=\max(\sqrt\mu,\eta\sqrt M)=n^{\gamma(\delta)+o(1)}.
\] The candidate for application to (2) is \(\eta=k_0/M\), \(z=-\eta M-S_0/2\). The following properties are independent of this choice. Fix any deterministic \(K\) in the bracket \(2\le a-n/K\le5\).

\begin{itemize}
\tightlist
\item
  For any \(q>\gamma(\delta)\), \(|X-\mathbb E X|\le n^q\) with high probability. Indeed a single insertion changes \(F_0\) by at most \(L_*=n^{o(1)}\) by the same upper ratio as VIII. Both \(L_* T + F_0\) and \(L_* T - F_0\) are decreasing functions of the graph edge set. Their covariance is nonnegative by the product inequality, proved by induction over coordinates. Expanding it gives \(\operatorname{Var}F_0\le L_*^2\operatorname{Var}T\). Each count has variance at most twice its mean by the pair estimates here for \(a\) and in \hyperlink{ss9-5}{IX~§5} for \(b\). Apply the square inequality to the sum and then Chebyshev.
\item
  Every interval of length \(o(R)\) has probability \(o(1)\), uniformly in its position. If the second term controls \(R\), plant an independent \(b\)-set. This increases the score by at least \(\eta\) unless that label was already present. The planting argument applies directly to \(X/\eta\). If the first term controls \(R\), plant an independent \(a\)-set. With high probability \(20(T+1)a^2\le n\), so at least half the possible plantings avoid all current labels. On such plantings every matching permits insertion with weight ratio at least one, since the ratio lower bound has order \(n^{1-\delta+o(1)}\). Hence the truncated score increment is bounded below by a positive constant on at least half the plantings. The clipped drift argument again applies. At \(\delta=1/2\) one may take both bounds at twice the interval length scaled by the corresponding fraction of \(R\), covering switches between the two scales.
\end{itemize}

\href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Menu.lean}{Menu.lean} proves both assertions as \nolinkurl{Replica.Menu.concentrates} and \nolinkurl{Replica.Menu.spread}. They do not use a normal approximation. Comparison with the ordinary chromatic number is a separate step.

\href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Inversion.lean}{Inversion.lean} gives a sufficient comparison for the high-phase window (\texttt{Menu.window}). Suppose that with high probability \(2\le a-n/\chi\le4\) and \(|X(\chi,G)|\le r_n\) for deterministic \(0\le r_n=o(R)\). Evaluate the score at a deterministic median of \(\chi\), clipped to the larger bracket. On the good event where this score deviates from its mean by at most \(n^{\gamma(\delta)+\epsilon/2}\) and the comparison holds, any two graphs with chromatic numbers bracketing the median have chromatic numbers within \(2(n^{\gamma(\delta)+\epsilon/2}+r_n)\) of each other by the unit lower slope. Both halves have good representatives, yielding the upper window. For the lower window clip the interval's left endpoint instead. The upper slope \(n^{o(1)}\) puts the score there within \(r_n+n^{\gamma(\delta)-\epsilon+o(1)}=o(R)\) of zero on every good graph in the interval. Use the preceding interval bound. The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/proofs/zigzag/ZigzagMenuFinish.lean}{final assembly} applies \texttt{of\_two} with \texttt{AboveComparison} for the lower phases and endpoints and \texttt{MenuComparison} for the upper phases.

\hypertarget{ss9-3}{}\subsection{3. What the holes can change}\label{aux9-what-the-holes-can-change}

Let \(D\) be avoidance of all further \(a\)-labels in the product law after forcing \(H\) absent. All estimates in this section hold uniformly on the preceding good menu event, which also requires \(T\le2\mu\). Write \(h_U=|H[U]|\) and \(Q_i=\binom i2\). The following three bounds will be used: \[
 \begin{split}
 \sum_{|U|=a,\ U\notin\mathcal A}q^{Q_a}(2^{h_U}-1)&=o(1),\\
 \sum_{|U|=b}q^{Q_b}(2^{h_U}-1)&\le n^{\delta+o(1)}=o(\sqrt M),\\
 \log\mathbb E_\pi 2^{|H\cap I_\pi|}&\le n^{o(1)}.                 
 \end{split}\tag{\hypertarget{eq9-6}{6}}
\] In the last line \(\pi\) is a uniform placement of any cap-\(b\) profile on a residue of order \(x=n-O(a\mu)\) with \(O(n/a)\) classes, \(I_\pi\) its internal pairs.

For details, expand in nonempty marked subsets of \(H\) as in \hyperlink{ss5-2}{V~§2} and \hyperlink{ss8-4}{VIII~§4}. For one test set of size \(u=a,b\) the placement factor of a connected support of \(i\) points is \((u)_i/(n)_i\); for the partition use \(O(n/a)(b)_i/x^i\). The latter denominator can be used jointly with a factor \((1+o(1))\) \textbf{per support}, since at most \(aT\) points participate: \(x^z/(x)_z\le\exp(O(zaT/n))\) and \(i\le b\). Disjoint test-set inclusion costs are submultiplicative.

There are at most \(aT(4\Delta_H)^{i-1}\) possible connected supports. For bounded \(i\) the summed test-set activity is at most \(n^{\delta-i+o(1)}\) and the partition bound has one further factor \(n^{1+o(1)}\). For growing \(i\) with largest base intersection \(j\le.55a\), the common-neighbor estimate of V gives at most \(.55i+o(i)\) additional exponent. For \(j>.55a\) use the inside costs \[
        T\binom aj (u)_j 2^{\binom j2}/(n)_j
 \quad\text{or}\quad
        O(n/a)\, T\binom aj (b)_j 2^{\binom j2}/x^j
\] respectively. Extra \(r=i-j\) points cost at most \((O(ia\Delta_H/n)\,2^{r/2+O(1)})^r\), since each sees boundedly many points in that base. Each downward step from the largest \(j\) gains a power of \(n\), the first one \(n^{-1+o(1)}\). At size \(u=a\) the top \(j=a\) is excluded for a nonlabel, and the \(j=a-1\) activity is at most \(n^{-1+o(1)}\). At size \(u=b\) the top \(j=b\) costs at most \(n^{o(1)}T/M=n^{-1+o(1)}\). The partition top activity is at most \(n^{1+o(1)}T/\mu_b(x)=n^{o(1)}\). Summing the exponential series (minus the empty term for the first two bounds) proves (6).

The first line gives \(\Pr(D)\ge e^{-\mu-o(1)}\) by Harris: the sum of individual probabilities is at most \(\mu+o(1)\) and the sum of their squares is \(o(1)\) by the same estimate. On the other hand every neutral \(a\)-set, avoiding a given graph of \(O(nL)\) pairs, has full product probability and these neutral sets retain total mean \(\mu-o(1)\) by symmetry. The relevant avoiding graph below is \(H\cup I_\pi\).

\hypertarget{ss9-4}{}\subsection{4. Negative comparison at a count cutoff}\label{aux9-negative-comparison-at-a-count-cutoff}

\subsubsection{A weighted deletion bound on the exact fibre}\label{aux9-a-weighted-deletion-bound-on-the-exact-fibre}

There is a direct alternative to estimating the probability of \(D\) separately. Let \(\mathcal G_Y\) be the graphs with exact \(a\)-menu \(Y\), and let \(E\) be the pairs required absent for a given partition. Take any family \(U\) of \(b\)-labels whose internal pairs lie in \(E\). Set \(J\) equal to all \(b\)-labels avoiding \(E\cup H\) in pairs. Write \(q_i=2^{-Q_i}\), \(p_u=2^{-|I_u\setminus H|}\) for \(I_u\) the internal pairs of \(u\), and \(j(s,t)=|s\cap t|\). For \(\eta\ge0\), let \(\lambda=1-e^{-\eta}\) and set \[
 B_s=\sum_{u\notin Y,\ |u|=a,\ j(s,u)\ge2} p_u 2^{Q_{j(s,u)}}
  + \eta \sum_{t\ne s,\ |t|=b,\ j(s,t)\ge2}q_b 2^{Q_{j(s,t)}} .
\] For \(b\ge2\), \[
 \sum_{G\in\mathcal G_Y,\ G\cap E=\varnothing}e^{-\eta X_b(G)}
 \ \le\ |\mathcal G_Y|\,2^{-|E\setminus H|}
 \exp\left(-\eta |U|+\lambda q_b\sum_{s\in J}(B_s-1)\right).
\]

Indeed \(U,J\) are disjoint, and the labels in \(U\) are present on the event in the sum. For \(J'\subseteq J\) weight graphs by \(W(G)=1_{G\in\mathcal G_Y}\exp(-\eta X_{J'}(G))\), with total mass \(m\). Erasing any set \(A\) of pairs outside \(H\) can only decrease this weight. Each graph with \(A\) absent has \(2^{|A|}\) preimages, so their mass is at most \(2^{-|A|}m\). Use this for \(E\setminus H\) after processing all labels.

For \(s\in J\setminus J'\) erase \(I_s\) instead and bound the loss of weight. Leaving the fibre creates a new \(u\) from the first sum of \(B_s\), with all pairs in \(I_u\setminus(H\cup I_s)\) already absent. Its contribution is bounded by the corresponding summand times \(m\). Otherwise, if \(d\) new labels in \(J'\) appear, the fractional loss is at most \(\eta d\), with each new label covered by the second sum by the same argument. Thus graphs with \(s\) present have mass at least \(q_b(1-B_s)m\). Including \(s\) in \(J'\) costs a factor at most \(1+\lambda q_b(B_s-1)\), proving the bound by induction. \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Laplace.lean}{Laplace.lean} proves this finite inequality as \nolinkurl{Replica.Laplace.forced}.

\subsubsection{Count cutoff}\label{aux9-count-cutoff}

Write \(Y_b=(X_b-M)/\sqrt M\) for the standardized size-\(b\) count on the \textbf{actual} graph. For fixed \(z\in\mathbb R\) and \(\epsilon>0\), \[
      \Pr\{Y_b\le z,\quad \chi\le K_\mathcal A-(z+\epsilon)w_b\}
                                                             =o(1). \tag{\hypertarget{eq9-7}{7}}
\] Use the integer part of the threshold, denoted \(K\). Given the exact menu, fix a matching of size \(s\) and a residual profile with \(l\) top classes. Put \(\eta=l/M\), and \(h=|I_\pi\cap H|\). On \(Y_b\le z\) bound the indicator by \(e^{\eta(M+z\sqrt M-X_b)}\). Once the partition is proper, the \(l\) top classes contribute exactly the factor \(e^{-\eta l}\) in this upper bound. In the unconditioned product calculation after forcing \(H\cup I_\pi\), retain only the neutral \(a\)-avoidance constraints and neutral \(b\)-sets with private tags of probability \(1-e^{-\eta}\). These depend on unforced coordinates. Their joint avoidance log is at most minus their summed means plus their adjacent joint-probability sum by the ordered hazard bound of \hyperlink{ss5-3}{V~§3}.

The total neutral tagged mean is \(M(1-e^{-\eta})+O(L^C)\), using \(M\eta=O(n/a)\) and symmetry. All adjacent costs are \(O(L^C)\) for a fixed constant \(C\): the intersection-two costs are bounded by \((M\eta+\mu)^2 n^{-2}O(L^C)\), equal-size near-containments by \((M\eta^2+\mu)n^{-1}O(L^C)\), and mixed containments by \(a\mu\eta\). Intermediate intersections are no larger up to a log factor by the consecutive ratio in III. Dividing by \(\Pr(D)\) and using (6) therefore gives the uniform upper bound \[
 q^{f-h}\exp\left\{-\frac{l^2}{2M}+\frac{zl}{\sqrt M}
                                   +O(L^C+M\eta^3)\right\}.
\] This uses the actual count, including all planted labels; a top class touching a supplied pair still counts once. Placement averaging costs only \(\exp(n^{o(1)})\) over \(q^f\) by (6).

To sum profiles write \(k'=j\pi_b\) for the smooth top count at \((x,j)\), \(x=n-as\), \(j=K-s\). The profile KL loss is at least \(2(l-k')^2/j\) by binary projection and Pinsker. Completing the square against the displayed quadratic correction costs \(O(j^3/M^2+j/M)\) for fixed \(z\), which like \(M\eta^3\) is \(o(\sqrt{S_0})\) since \(\delta>1/3\). By (3) and the \(\exp(O(L^2))\) profile bound, the sum over all matchings is at most \[
                    \exp\{F(K,\mathcal A)+z\sqrt{S_0}
                                              +o(\sqrt{S_0})\}=o(1)
\] by the slope. Any colouring with at most \(K\) colours gives one with exactly \(K\) by refinement; all its size-\(a\) classes are captured, and larger classes are absent with high probability. This proves (7).

\hypertarget{ss9-5}{}\subsection{5. The fresh graph and the two counts}\label{aux9-the-fresh-graph-and-the-two-counts}

Independently of \(\mathcal A\) take a fresh product graph \(G^0\) on the same \(n\) vertices. Use \hyperlink{ss7-5}{VII~§5}'s uniform-coin construction forcing \(H\) absent and avoiding the remaining \(a\)-sets on all other pairs. Its output \(G\) has the exact conditional graph law and hence the correct ordinary marginal. Write \(X_b^0\) for the count before this repair. Then \[
                  X_b(G)=X_b^0+o_{\mathbb P}(\sqrt M).              \tag{\hypertarget{eq9-8}{8}}
\] In fact outside \(H\) all changes are to present edges. On a good menu the conditional expected positive part of the increase is bounded by the second line of (6). On bad menus its unconditional expectation is \(o(\sqrt M)\) by Cauchy--Schwarz applied to the two \textbf{centered} counts, since both marginal variances are \(O(M)\) and the bad probability tends to zero. The unconditional expected decrease equals the expected increase. This proves (8) in mean absolute error as well.

For completeness the standardized product count is asymptotically standard normal. The sum of neighboring joint probabilities is at most \(M(Mn^{-2+o(1)}+n^{-1+o(1)})=o(M)\) by the intersection bound, giving the variance estimate used above. If \(\psi(t)\) is the characteristic function of the standardized count, in each summand of its derivative remove all neighbors of the distinguished indicator \(I_i\) from the exponential, leaving \(I_i\) itself. The total error for bounded \(t\) is at most \(|t|\sum_{i\sim j}\mathbb E[(I_i+p_i)I_j]/M=o(1)\). The remaining factor not using \(I_i\) is independent of it. Its expectation differs from \(\psi(t)\) by at most \(|t|(p_i+\sum_{j\sim i}p_j)/\sqrt M\) uniformly, using the original constant centering. Now \(\mathbb E[(I_i-p_i)e^{it I_i/\sqrt M}]=p_i(1-p_i)(e^{it/\sqrt M}-1)\). Hence \(\psi'(t)=-t\psi(t)+o(1)\) uniformly on compact sets, which yields the normal limit. By independence before repair and (8), the two counts \[
                    (T-\mu)/\sqrt\mu,\qquad Y_b                    \tag{\hypertarget{eq9-9}{9}}
\] converge jointly to independent standard normals.

For any single residue selected from the menu alone, \(x=n-O(a\mu)\), the fresh count there, centered by \(\mu_b(x)\) and scaled by \(\sqrt{\mu_b(x)}\), differs from the full standardized fresh count by \(o_{\mathbb P}(1)\). Indeed the count of sets lost has variance at most \(M-\mu_b(x)+o(M)=o(M)\) using the same joint sum. This statement is for the selected residue, not necessarily simultaneously over the full menu.

\hypertarget{ss9-6}{}\subsection{6. Transferring a colouring to the conditional graph}\label{aux9-transfer-interface-for-a-positive-construction}

For fixed good \(\mathcal A\), suppose a nonnegative sum \(Z\) over matching and partition pairs on \(G^0\) satisfies \[
     \mathbb E\big[(Z/C_0-\mathbf1_B)^2\mid\mathcal A\big]=o(1),
          \qquad \Pr(B\mid\mathcal A)\ge c_0>0 .                    \tag{\hypertarget{eq9-10}{10}}
\] Here \(C_0>0\) is deterministic given the menu, and \(B\) may be the entire space. Each retained term is supported on a proper residual partition. Assume the uncut sum, before count, truncation and witness restrictions, has first mean \(O(C_0)\), and for each matching its placements have equal expectation. Conditional on a chosen uncut term, assume the probability of absence of any specified \(O(a^2)\) remaining pairs outside the partition is at most \((1+o(1))\) times their fair product probability. This last condition holds also for a mixture of present-edge tilts \(O(L^C/n)\) of either sign followed by increasing reweighting, by Harris.

Bias the fresh law by \(Z\) and choose a term proportionally, generating uniforms conditional on the fresh bits as in \hyperlink{ss7-5}{VII~§5}. Its graph marginal is \(o(1)\) in total variation from the product law conditional on \(B\), by (10). To bound the nonnegative damage on the joint term law, drop the restrictions, costing only a bounded ratio of first means. The raw-uniform repair argument of \hyperlink{ss7-5}{VII~§5} now applies with label size \(a\), cap \(b\). In (9) there the first sum is at most \(\mu+n^{o(1)}O(T)=n^{\delta+o(1)}\) by (6) and the known labels. For a fixed \(a\)-set the slot cost is \(n^{-1+o(1)}+n^{1+o(1)}/\mu_b(x)\) by the same group calculation as \hyperlink{eq5-9}{V~(9)}; at the large endpoint \(b\) there is one exterior vertex. Thus the expected number of damaged pairs is \(n^{o(1)}\). In particular any fixed positive power of \(n\) dominates the repair cost with probability tending to one. Appending the matching yields the actual colouring, except for this many extra colours, on \(B\) up to probability \(o(1)\) in the joint fresh/actual coupling. We do not condition the sequential repair kernel on \(B\); only its input distribution is compared.

\clearpage
\hypertarget{part10}{}\setlength{\parskip}{.35em}\setlength{\abovedisplayskip}{11pt}\setlength{\belowdisplayskip}{11pt}\section{The one-count comparison above half phase}\label{aux10-zigzag-x.-a-sparse-tag-formula-and-the-menu-above-half-phase}

We use the fresh graph, notation and repair interface of \go{9}{IX}. This is an alternative to the upper-interior comparison in \href{https://hexagonmath.org/pdf/2611.00582v1\#page=11}{HHKK §4}. Only §1 here is also needed in the two-count range. In particular no background probability for avoiding all largest sets enters these positive second moments.

\hypertarget{ss10-1}{}\subsection{\texorpdfstring{1. Tag formula for \(\delta>1/3\)}{1. Tag formula for \textbackslash delta\textgreater1/3}}\label{aux10-tag-formula-for-delta13}

Let \(R\) consist of the internal pairs of one or two cap-\(b\) partitions of possibly different residues of size \(x=n-O(a\mu)\) (the same profile when there are two). Write \(Q=\binom b2\), \(M=\mu_b(n)=n^{1+\delta+o(1)}\) as in IX. Use deterministic present-edge fields \(|t_e|\le n^{-1+o(1)}\), of either sign. On the \(b\)-sets \(U\) take deterministic tag exponents \(0\le\gamma_U\le n^{-\delta+o(1)}\), probabilities \(z_U=1-e^{-\gamma_U}\) and \[
                    J=\sum_U q^Q z_U,\qquad
                    J_e=\sum_{U\supset e} q^Q z_U .
\] Write \(I_U\) for the indicator of independence in the product graph and \(X_e\) for its present-edge bit. If \(\mathcal F\) is the collection of fully forced \(b\)-sets, then \[
 \begin{split}
 \log\mathbb E\left[\mathbf1_{R\ {\rm absent}}
       \exp\{\sum_e t_e(X_e-p)-\sum_U \gamma_U I_U\}\right]
 \le{}&|R|\log q-J-\sum_{U\in\mathcal F}\gamma_U\\
 &-p\sum_{e\in R}(t_e+J_e/q)
                +\tfrac{pq}2\sum_e(t_e+J_e/q)^2+o(1).             
 \end{split}\tag{\hypertarget{eq10-1}{1}}
\] This holds with equality to the indicated precision for a single partition, and also for two partitions \textbf{if the left-hand side omits the tags of sets with at least two forced pairs that are not fully forced}, leaving the right-hand side unchanged. The latter is a pointwise upper envelope of the original nonnegative integrand. Fully forced sets are precisely the distinct top classes as in VII. No estimate of the number of independent omitted sets is used in (1).

Here are all changes to the hazard proof in \hyperlink{ss7-2}{VII~§2}. The intensity \(M\max z_U\) is now at most \(n^{1+o(1)}\), so the two-forced-pair baseline error and Taylor remainder are at most \(n^{-1+o(1)}\). For the retained generic events (at most one forced pair), the summed adjacent joint probabilities are at most \(n^{o(1)}\); their size-two covariance calculation again changes by \(o(1)\) upon discarding candidates touching a forced pair in that calculation. Intersections from three to \(b-1\) cost at most \(n^{-1+o(1)}+n^{-\delta+o(1)}\) by the two endpoints with these new parameters. The two-seed extension proof of \hyperlink{ss7-2}{VII~§2} gives at most \(n^{-1+o(1)}+n^{-\delta+o(1)}\) additional conditional mean for a third retained candidate, including the \(\sum b^{2l}q^{l^2}=n^{o(1)}\) bound when the seeds are almost equal. The signed odds tilt changes each bounded collection of candidate probabilities by a relative \(n^{-1+o(1)}\) or less. Thus all errors in \hyperlink{eq7-5}{VII~(5)} tend to zero. In the single case the non-fully-forced omitted active mean is bounded by \[
       n^{1+o(1)}\left(n^{-2}+\frac n{\mu_{b-1}(x)}\right)=o(1),
\] using \hyperlink{eq5-9}{V~(9)}'s group sum, since \(\mu_{b-1}(x)=n^{2+\delta+o(1)}\). For two partitions with the indicated omissions no restoration step is needed. This proves (1). In particular there is no Taylor truncation of \(J\) itself in this lemma.

\hypertarget{ss10-2}{}\subsection{\texorpdfstring{2. Positive comparison for fixed limiting phase \(\delta>1/2\)}{2. Positive comparison for fixed limiting phase \textbackslash delta\textgreater1/2}}\label{aux10-positive-comparison-for-fixed-limiting-phase-delta12}

For the remainder of this part suppose \(1/2<\delta<1\). Fix \(\epsilon>0\). At \(K=\lceil K_{\mathcal A}+\epsilon w_a\rceil\) select a size \(s\) maximizing \(N_s e^{H_K(s)}\) over the entire actual menu in IX. Take the rounded cap-\(b\) profile on \(x=n-as\), \(K-s\) classes. Write \(P,f,E=Pq^f\) as in VI, \(k=k_b\), \(N=\binom x2\), \(m_x=\mu_b(x)\), and \[
    \beta=k/m_x,\quad S=k^2/m_x,\quad B=pf^2/(qN),\qquad T_0=f/(qN).
\] Then \[
           \log(N_sE)-S/2\ge c_\epsilon\sqrt\mu\, L                 \tag{\hypertarget{eq10-2}{2}}
\] for large \(n\) on the good menu event: the \(K\)-slope of IX gives an increase \((1+o(1))\epsilon(1-\phi)\sqrt\mu\, L\) over the root, grouping by size costs \(O(L)\), and VI rounding and \hyperlink{eq9-3}{IX~(3)} cost \(O(L^3)+o(\sqrt{S_0})=o(\sqrt\mu\,L)\). No deficit bound for nearly maximal matchings is needed.

On the fresh graph use VII's product weight with the top size now \(b\): \[
 W_V=\exp\left\{\frac{f-kQ}{qN}(M_V-pN)-\beta(X_b(V)-m_x)\right\},
\] where \(M_V\) is the number of present edges in \(V\). Equations (2) and (3) of VII hold with the present parameters and \(T_0\) in place of \(T\). In fact (1) above supplies the avoidance estimate. The effective fields equal the corresponding sums of \(T_0\) up to \(O(\beta L/n)\), and \(m_x\beta^3=n^{1-2\delta+o(1)}=o(1)\) gives the same count terms. In particular the untruncated single mean summed over placements is \((1+o(1))E e^{-(B+S)/2}\).

Choose constants \((1-\delta)/2<\eta<\delta/2\) and \(1-\delta<\zeta<1/2\). Impose \hyperlink{ss6-2}{VI~§2}'s two one-sided restrictions as before, and truncate each term at \(\log W_V\le n^\eta\). The loss is \(o(1)\) relatively by the single-power calculation at \(u=1+1/\sqrt S\): the log moment ratio is \((B+S)/(2S)+o(1)\), whereas the cutoff pays \(n^\eta/\sqrt S\to\infty\). Middle and near pairs cost \(o(1)\) in the normalized second moment by \hyperlink{ss6-5}{VI~§5} as in \hyperlink{eq7-8}{VII~(8)}, with cutoff \(n^\eta\), single price \((B+S)/2\), and (2).

For clarity we check the \textbf{two different residues} in the sparse part, whose identical classes cover less than \(x/L^3\) vertices. Use a cutoff \(n^\zeta\) on all nontrivial cell points. The large-occupancy proof of \hyperlink{ss7-3}{VII~§3} applies with \(b\) the top size and largest summed activity \(n^{1-\delta+o(1)}\) at that size; size \(b-1\) costs \(n^{-\delta+o(1)}\). Thus the tail \(\exp(-n^{\zeta-o(1)})\) suffices even with the crude extra factors \(\exp(O(S+L^2))\). In the small part use the same notation \(C=V\cap V'\), \(f_{i,C},k_{i,C},g,j\) as in \hyperlink{eq7-3}{VII~(3)}. Uniformly \[
 \begin{split}
 k_{i,C}&=k+O(a\mu),\\
 -\beta(k_{1,C}+k_{2,C})+\beta^2\mu_b(|C|)&=-S+O(L^C)
 \end{split}                                                       \tag{\hypertarget{eq10-3}{3}}
\] where in an error term \(L^C\) denotes a fixed power of \(L\). Indeed \(|V\setminus C|\le 2a\mu\), \(\beta=O(1/\mu)\) and \(\mu_b(|C|)/m_x=1+O(a^2\mu/n)\). Also \(\beta j=o(1)\) in the small part.

Take \(1/2<\sigma<\delta\). Under uniform placement, the local counts differ from \(k\mu_b(|C|)/m_x\), \(f\binom{|C|}2/N\) by at most \(n^\sigma\) except on probability \(\exp(-n^{2\sigma-1-o(1)})\), by transpositions. To bound their exceptional \textbf{weighted} contribution, condition on the offending placement and use the same small-cell sum as \hyperlink{ss7-3}{VII~§3} for the other one. Its size-\(b\) activity is at most \(S+o(1)\), since \(\beta S=o(1)\), and size two costs \(O(L^2)\). Thus (3) cancels the \(S\) even on exceptional placements; only a fixed log power remains in the exponent. This avoids requiring \(\sigma\) so large that it is incompatible with \(\beta n^\sigma=o(1)\).

On typical placements substitute the two expectations. The joint falling denominator is asymptotically its power as \(2\zeta<1\). The size-two activity \(f_{1,C} f/N\) and top activity \(\beta k_{1,C}\) cancel the two remaining corrections in \hyperlink{eq7-3}{VII~(3)}, and the other sizes contribute \(o(1)\). Hence the sparse normalized moment is at most \(1+o(1)\). Together with the first mean this gives \hyperlink{eq9-10}{IX~(10)} with the full event \(B\) there and \(C_0=N_s E e^{-(B+S)/2}\). The composition restrictions can be dropped in the uncut first law, whose free-edge tilt is increasing. The repair conclusion therefore gives, with high probability, \(\chi\le K+o(w_a)\).

Finally \(w_b=o(w_a)\) for \(\delta>1/2\). The lower bound \hyperlink{eq9-7}{IX~(7)}, with fixed large \(z\) and then tightness in \hyperlink{eq9-9}{IX~(9)}, gives \(\chi\ge K_\mathcal A-o_{\mathbb P}(w_a)\). Since \(\epsilon\) was arbitrary, \hyperlink{eq9-4}{IX~(4)} now gives \[
            \chi=K_n-w_a(T-\mu)/\sqrt\mu+o_{\mathbb P}(w_a).        \tag{\hypertarget{eq10-4}{4}}
\] Here \(T=|\mathcal A|\). This proves the one-count normal window directly for every such limiting phase. Nothing here assumes \(w_b=o(w_a)\) when the limiting phase \textbf{equals} \(1/2\).

\clearpage
\hypertarget{part11}{}\section{The two-count comparison across half phase}\setlength{\parskip}{.18em}\setlength{\abovedisplayskip}{8pt}\setlength{\belowdisplayskip}{8pt}\label{aux11-zigzag-xi.-linear-vertex-tags-at-the-exchange-of-the-two-scales}

This is the two-count comparison, for \textbf{any} sequence \(\phi\to\delta\) with \(1/3<\delta\le1/2\). In particular \(\delta=1/2\) allows either approach and repeated crossings. We follow the idea of randomized vertex weights and a count-dependent cutoff in \href{https://hexagonmath.org/pdf/2611.00582v1\#page=14}{HHKK §5}, using instead linear \textbf{tag probabilities}, a separate tilt on each edge, and a common fresh product graph before repair. This removes the no-largest-set conditioning, the containment terms and the spatial covariance remainder. The overlap cancellation and the count cutoff must both still be proved.

\hypertarget{ss11-1}{}\subsection{1. A single residue and its weight}\label{aux11-a-single-residue-and-its-weight}

Use \go{9}{IX}'s notation \((\mu,M,K_\mathcal A,K_n,S_0,w_a,w_b)\). In the good menu choose \textbf{one} maximum matching deterministically, without reading the fresh graph, and use its residue of size \(x=n-as_*\). For fixed \(z\in\mathbb R\), \(\epsilon>0\), test \[
                       K=\lceil K_\mathcal A+(-z+\epsilon)w_b\rceil.
\] Here \(w_b\) uses \(S_0\), not a radius read from a random count. Take the rounded profile of VI at \((x,K-s_*)\) of cap \(b\), with \(k\) top classes, \(P\) placements, \(f\) internal pairs, \(E=P q^f\), \(q=p=1/2\). On this residue abbreviate \[
 \begin{split}
 Q&=\binom b2,\quad N=\binom x2,\quad m=\mu_b(x),\quad
 \beta=k/m,\quad S=k^2/m,\quad R_3=m\beta^3,\quad
 \Lambda=b^2 S^2/x,\\
 T_0&=f/(qN),\qquad B=pf^2/(qN).
 \end{split}
\] Thus \(\beta=n^{-\delta+o(1)}\) and \(S=n^{1-\delta+o(1)}\). Equations (3),(5) of IX and VI's rounding estimate imply \[
                   \log E\ge S/2+(-z+\epsilon/2)\sqrt S              \tag{\hypertarget{eq11-1}{1}}
\] for large \(n\). In particular the \(n^{o(1)}\) log cost of keeping one matching is negligible \textbf{also when \(\delta=1/2\)}. In the rest of this note \(L^C\) denotes an arbitrary fixed power of \(L=\log n\), which can change at each appearance. We use repeatedly \[
         (n\beta^3+m\beta^4)L^C=o(1),\qquad
       (n\beta^2+R_3+\Lambda+1)L^C=o(\sqrt S).                      \tag{\hypertarget{eq11-2}{2}}
\]

For each vertex take an independent mean-zero variable \(\omega_v\) supported on \(-1/(4b),4b\), hence of variance one. For a \(b\)-set \(U\) let \[
 d_U=\sum_{v\in U}\omega_v,\qquad
 z_U=\beta(1+d_U),\qquad \gamma_U=-\log(1-z_U),\quad
                3\beta/4\le z_U\le(1+4b^2)\beta .
\] Use \(J=\sum q^Q z_U\), \(J_e=\sum_{U\supset e}q^Q z_U\) as in \hyperlink{ss10-1}{X~§1}, restricted to the residue. The graph weight is \[
 W=\mathbb E_\omega\exp\left\{
  \sum_{e\subset V}(T_0-J_e/q)(X_e-p)-\sum_U\gamma_U I_U+J
                          \right\}.                                \tag{\hypertarget{eq11-3}{3}}
\] Here \(I_U\) indicates that all its internal edges are absent and \(X_e\) indicates a present edge. Each edge field has absolute value \(O(L^C/n)\); it need not be positive. The remaining factor at a fixed field is increasing in present edges. Thus for an uncut proper-partition term, any specified \(s\) further absences cost at most \(q^s\exp(O(sL^C/n))\). This follows by Harris after the product odds tilt, and remains valid under the posterior mixture of the fields. For \(s=O(b^2)\) the factor over \(q^s\) is \(1+o(1)\), so the relevance restrictions of \hyperlink{ss6-2}{VI~§2} remain valid (use the resulting constant in each witness bound). For \(s=O(nL)\) the log cost is at most a fixed log power, which is harmless in VI §§4--5.

By \hyperlink{eq10-1}{X~(1)} the single mean at any placement \(\pi\) is \[
      \mathbb E[\mathbf1_{A_\pi}W]=(1+o(1))M_1,\qquad
              M_1=q^f e^{-B/2}(1-\beta)^k,                          \tag{\hypertarget{eq11-4}{4}}
\] where \(A_\pi\) is properness. Indeed the effective field is exactly \(T_0\), and the top classes are disjoint so the forced tag factors average to \((1-\beta)^k\). In particular \(P M_1=E\exp(-S+o(\sqrt S))\).

\hypertarget{ss11-2}{}\subsection{2. The pair envelope and its local calculation}\label{aux11-the-pair-envelope-and-its-local-calculation}

For two proper placements let \(g\) count common internal pairs, \(j\) the identical top classes, and \(D\) the number of points in both unions of top classes. Use independent copies \(\omega,\omega'\) in the two weights. Let \(\mathcal F\) be the \(2k-j\) distinct top classes of the pair. Replace the product weight on this pair by the \textbf{envelope} of \hyperlink{eq10-1}{X~(1)}: drop the two negative tags on every \(b\)-set having at least two forced pairs but not wholly forced. All field-dependent centering terms stay unchanged. This increases the unaveraged integrand pointwise. Its expectation including properness, divided by \(M_1^2\), is \[
  2^g\exp(-B+2pT_0g+o(1))\,\mathcal R,\quad
 \mathcal R=\frac{\mathbb E_{\omega,\omega'}\big[
          e^Z\prod_{U\in\mathcal F}(1-z_U)(1-z'_U)\big]}
                    {(1-\beta)^{2k}},\qquad
              Z=\sum_U q^Q z_U z'_U.                               \tag{\hypertarget{eq11-5}{5}}
\] Indeed the joint tag probability is \(z_U+z'_U-z_Uz'_U\). The effective edge field differs from \(2T_0\) by at most \(O(m\beta^2L^C/n^2)\), costing \(o(1)\) in the linear and quadratic terms of \hyperlink{eq10-1}{X~(1)}. This is an equality, to relative error \(1+o(1)\), for the envelope; we will later use this distinction for count events.

We claim, uniformly in both placements, \[
 \begin{aligned}
  \log\mathcal R&=-S+2\beta j-R_3+2\beta^2D-\tfrac52\Lambda+o(1)
                                       &&(j\le 10 S),\\
  \log\mathcal R&\le S+o(S)            &&(\text{all }j).
 \end{aligned}                                                       \tag{\hypertarget{eq11-6}{6}}
\] Let \(c_v\) count the distinct members of \(\mathcal F\) using \(v\). Then \(c_v\in\{0,1,2\}\), \(\sum c_v=b(2k-j)\) and \(\sum c_v^2=b(2k-j)+2(D-bj)\). Set \(s=bS/x=O(\beta)\). Linearity of tag probabilities gives the exact expansion \[
 \begin{split}
 Z={}&S+s\sum_v(\omega_v+\omega'_v+\omega_v\omega'_v)\\
  &+\frac{S b(b-1)}{x(x-1)}
       \left[(\sum_v\omega_v)(\sum_v\omega'_v)-\sum_v\omega_v\omega'_v\right].
 \end{split}                                                       \tag{\hypertarget{eq11-7}{7}}
\] In the forced product expand the logarithms through second order; the total cubic error is \(O(n\beta^3 L^C)=o(1)\). The constant and linear terms from the first order are \(-2\beta(2k-j)\) and \(-\beta\sum c_v(\omega_v+\omega'_v)\). Combine the local random terms into \[
       L_v=(s-\beta c_v)(\omega_v+\omega'_v)+s\omega_v\omega'_v .
\] These are independent, centered, of absolute size \(O(\beta L^C)\). Summing their log exponential moments gives \[
      \sum_v\big[(s-\beta c_v)^2+s^2/2\big]+o(1)
           =\tfrac32\Lambda-2s\beta\sum c_v+\beta^2\sum c_v^2+o(1).
\] The remaining quadratic term from the forced tags contributes \(-\beta^2(2k-j)(b+1)+o(1)\), its original mean, and the off-diagonal line of (7) contributes \(o(1)\).

For precision on these last two assertions, tilt each independent pair \((\omega_v,\omega'_v)\) by \(e^{L_v}\). The density ratio per pair is \(1+O(\beta L^C)\) and the mean of either coordinate is now \(O(\beta L^C)\). The forced quadratic term has coordinate differences \(O(\beta^2 L^C)\), so its mean displacement is \(O(n\beta^3 L^C)\) by telescoping the one-site laws; its centered log exponential moments at any fixed multiples are \(O(n\beta^4 L^C)\) by bounded differences. For (7) the coefficient is \(O(\beta L^C/n)\). The product of sums is bounded by half the sum of squares; each sum has mean \(O(n\beta L^C)\) and centered subgaussian variance proxy \(O(nL^C)\). Thus the log exponential moment of the absolute off-diagonal term at each fixed multiple is \(O((\beta+n\beta^3)L^C)=o(1)\), by integrating the subgaussian tail for the square. The subtracted diagonal is bounded directly. Hölder and Jensen give the asserted \(o(1)\) net log errors.

Finally \(-2k\log(1-\beta)=2S+R_3+o(1)\). For \(j\le 10S\), all \(O(\beta^2 b j)\) terms are \(o(1)\) by (2), while \(s\beta bk=\Lambda\). Substitution gives (6). For general \(j\) the same expansion has main term \(-S+2\beta j\) with error \(O(n\beta^2 L^C)=o(S)\).

\hypertarget{ss11-3}{}\subsection{3. Averaging the sparse envelope}\label{aux11-averaging-the-sparse-envelope}

Use \hyperlink{eq6-3}{VI~(3)}, keeping only pairs satisfying that deterministic consequence of the two one-sided witnesses. In the sparse part, all identical classes together cover fewer than \(x/L^3\) points. We prove that the sum of the pair envelopes over this part is at most \((1+o(1))(P M_1)^2\).

Fix the first placement. Extract the \(j\) identical top cells, paying exactly the following factor in the count with \(2^g\), before excluding further top coincidences: \[
 Q_j=\frac{(k)_j^2(b!\,2^Q)^j}{j!(x)_{bj}}
   =\frac{S^j}{j!}\left(\frac{(k)_j}{k^j}\right)^2
                         \frac{(x)_b^j}{(x)_{bj}} .                 \tag{\hypertarget{eq11-8}{8}}
\] Nontrivial cells remaining have sizes at most \(b-1\). For all \(bj\le x/L^3\), \(Q_j\le(S^j/j!)e^{O(j/L^2)}\). For \(j\le10S\), Taylor expansion of the falling factorials yields \[
       Q_j=\frac{S^j}{j!}
       \exp\left\{\left(\frac{b^2}{2x}-\frac1k\right)j^2+o(1)\right\}.
                                                                    \tag{\hypertarget{eq11-9}{9}}
\] Here \(j/k+b^2j/x=o(1)\) and \(j^3/k^2+(bj)^3/x^2=o(1)\) by \(\delta>1/3\).

For a crude residual bound, the sum of \(2^{g_{\rm rem}}\) over uniform residual placements is at most \(\exp(O(L^2))\) with a tail factor \(\exp(-x^{\zeta-o(1)})\) if the nontrivial residual cell occupancy exceeds \(x^\zeta\). Here \(g_{\rm rem}\) excludes extracted cells, and choose \[
                          1-2\delta<\zeta<\delta .
\] Indeed the activity and falling-denominator proof of \hyperlink{ss7-3}{VII~§3} applies with only sizes through \(b-1\): the top endpoint is \(n^{-\delta+o(1)}\) by \(\mu_{b-1}(x)=n^{2+\delta+o(1)}\). Near-top remaining cells have total size at most \(x/L^3+O(L^4)\) by \hyperlink{eq6-3}{VI~(3)}; the denominator correction from the already extracted points is \(e^{O(i/L^3)}\) per such cell of size \(i\), and all small cells can still use \(e^{O(i)}\). The charge \(e^{i/b}\) gives the tail. Consequently \(j>10 S\) is negligible by (6), (8) and \(S^j/j!\le(e S/j)^j\); the remaining field and edge factors there are bounded by \(e^{S+o(S)+O(L^2)}\). For \(j\le10 S\), (6) and (9) cancel the \(e^S\) scale in the sum over \(j\) up to \(\exp(O(n\beta^2 L^C+L^C))\), so the residual tail is negligible too.

On the remaining range the denominator for assigning \(u\le x^\zeta\) residual witness points is \(x^u(1+o(1))\) since \(u^2/x+bju/x=o(1)\) by the choice of \(\zeta\). As in VII, optionally record each actual size-two cell using \(2=1+1\); record every larger nontrivial residual cell with its full multiplier. Having assigned these groups, upper-bound by dropping the remaining cell restrictions. In the resulting uniform completion the intersection \(D\) of the top unions is a prescribed count plus a hypergeometric variable. Its mean is \((bk)^2/x+O(bj+u)\), since fixing \(bj+u\) points and slots changes this expectation by at most a constant times that number. At argument \(2\beta^2\) the centered exponential moment is \(1+o(1)\) by permutation bounded differences, since \(n\beta^4=o(1)\). Also \(\beta^2(bj+u)=o(1)\). Thus averaging \(e^{2\beta^2D}\) costs \(e^{2\Lambda+o(1)}\) uniformly in these assignments. The size-two activity is at most \(f^2/N+o(1)=B+o(1)\), and larger activities total \(o(1)\). This cancels the edge exponent in (5), since \(T_0 g=o(1)\) on this range, and leaves the bound \[
 \sum_{j\le10S}\frac{S^j e^{-S}}{j!}
  \exp\left\{2\beta j+
       \left(\frac{b^2}{2x}-\frac1k\right)j^2-R_3-\Lambda/2+o(1)\right\}.
                                                                    \tag{\hypertarget{eq11-10}{10}}
\] The expression in braces without \(o(1)\) vanishes at \(j=S\) since \(\beta S=S^2/k=R_3\). Its Lipschitz constant up to \(10S\) is \(O(\beta L^C)\), whose square times \(S\) is \(o(1)\) by (2). Under a Poisson variable of mean \(S\) the exponential of this Lipschitz constant times the absolute centered variable tends to one in mean (use the two signed exponential moments at twice the constant and convergence in probability). This proves the sparse bound.

\hypertarget{ss11-4}{}\subsection{4. The common count event}\label{aux11-the-common-count-event}

On this fresh residue use \(Y=(\sum_{|U|=b} I_U-m)/\sqrt m\). Its ordinary law tends to the standard normal by \hyperlink{ss9-5}{IX~§5}. Under each \textbf{normalized weighted single law} of (4) and each \textbf{normalized pair envelope} remaining after the tails of §3, \[
                         \Pr\{Y\ge z\}=1-\Phi(z)+o(1)              \tag{\hypertarget{eq11-11}{11}}
\] uniformly, where \(\Phi\) is the standard normal distribution function. We give the argument because an upper bound on Laplace transforms of an unnormalized pair sum alone would not establish (11).

First in the pair envelope count only the retained \(b\)-sets (generic or fully forced), still subtracting \(m\); call the statistic \(Y_{\rm ret}\). In a single law count everything. To multiply by \(\exp(-t Y_{\rm ret})\), \(t\ge0\) fixed, add \(\eta=t/\sqrt m\) to each tag exponent in \hyperlink{eq10-1}{X~(1)}, leaving the actual omitted tags omitted on its left. In the single calculation use the equality version with all tags. The overall centering contributes \(+\eta m\). Let \(J_*\) be \(J\) in a single or \(J+J'-Z\) in a pair. Then the effective fields change by at most \(O(\eta m L^C/n^2)\), costing \(o(1)\) since \(\sqrt m L^C/n=o(1)\). The additional log term in the field integral is \[
 \eta m-(1-e^{-\eta})(m-J_*)-\eta|\mathcal F|
              =t^2/2+\eta(J_*-|\mathcal F|)+o(1),                 \tag{\hypertarget{eq11-12}{12}}
\] with \(|\mathcal F|=k\) in a single. Since \(Z\le S L^C\) and \(j\le10S\), both multiplied by \(\eta\) are \(o(1)\). The term \(J-k=(kb/x)\sum_v\omega_v\) and its primed version cost \(o(1)\) in log exponential mean at argument \(\eta\): under the independent local tilts in §2 the sums have means \(O(n\beta L^C)\) and centered variance proxies \(O(n L^C)\), with \(\eta n\beta L^C+\eta^2 n L^C=o(1)\). The error terms controlled under those tilts still cost \(o(1)\) jointly by Hölder and Jensen. For a single the same proof uses just local tilt \(-\beta\mathbf1_{\{v\text{ in a top class}\}}\omega_v\) and the corresponding forced quadratic remainder. The normalized Laplace transforms therefore tend to \(e^{t^2/2}\). This implies weak convergence: exponentially tilt at any fixed strictly negative argument, use convergence of moment generating functions in a neighborhood of zero, and undo that tilt on compactly supported continuous functions. The resulting vague limit has total mass one.

We verify that the omitted count in a proper pair envelope is \(o_{\mathbb P}(\sqrt m)\). Uniformly in both fields, its expected value is at most \(1+o(1)\) times the sum over the omitted \(U\) of \(2^{-Q+|R[U]|}\), since the free odds have field \(O(L^C/n)\) and the retained tag reweighting is increasing. Here \(R\) is the graph of forced pairs. We give a direct bound \(n^{o(1)}\) for this sum.

Use the rows and columns as bases, merging a row and a column into one base when their intersection has size \(>C_1\sqrt L\) as in \hyperlink{eq6-3}{VI~(3)}. Such mergers are disjoint at the class level, and each merged base has size at most \(b+1\). Only \(O(L^3)\) are nonidentical mergers. Sets wholly in one base are fully forced except possibly in a nonidentical merger, which gives \(O(bL^3)\) candidates in all. Otherwise expand over at least two marked edges of \(R[U]\), using \(2^r\le4(2^r-1-r)\) for \(r\ge2\). As in \hyperlink{ss9-3}{IX~§3}, connected supports of size \(i\) pay \((b)_i/(x)_i\) and have at most \(x(8b)^{i-1}\) locations. Distinct bases meet in \(O(\sqrt L)\) points, each point is in at most two bases, and exterior adjacency into a base is \(O(\sqrt L)\) (every edge belongs to a base). The common-neighbor sum for a support with largest base intersection \(h\) now gives \(e_R\le hi/2+O(i^{3/2} L^{1/4})\): each pair has \(O(\sqrt L)\) common neighbors outside supporting bases by their intersections, and pairs with multiple bases have maximum degree \(O(\sqrt L)\). Thus for \(h\le.55b\) the total activity through size two is \(n^{-1+o(1)}\) at size two and at most \(n^{-2+o(1)}\) for all sizes at least three, using the bounded-size estimate directly and the displayed edge bound for growing sizes. For \(h>.55b\) bound the inside contribution by \[
               O(x)\binom{b+1}h (b)_h 2^{\binom h2}/(x)_h .
\] The full size is excluded, and \(h=b-1\) costs \(n^{-1-\delta+o(1)}\); each further downward step gains a power of \(n\). Extra \(r=i-h\) exterior vertices cost \((O(i b^2/x)2^{r/2+O(\sqrt L)})^r\) by connected growth. Therefore two marks cost at most \(n^{-2+o(1)}+n^{-1-\delta+o(1)}\) including the two-pair option. Multiply by \(m\) and add the exceptional mergers to obtain the bound. This proves (11) for the full count by Markov and continuity. All arguments work along arbitrary deterministic sequences of the retained pairs, giving the indicated uniformity.

\hypertarget{ss11-5}{}\subsection{5. A count-dependent upper truncation}\label{aux11-a-count-dependent-upper-truncation}

Choose \(0<\kappa<\epsilon/2\). On \(\{Y\ge z\}\) retain only weights satisfying \[
                    W\le e^{-S/2-z\sqrt S+\kappa\sqrt S}.            \tag{\hypertarget{eq11-13}{13}}
\] This loses \(o(1)\) of the normalized single mean. Indeed, \[
        \mathbb E[\mathbf1_{A_\pi}W^2 e^{\beta(\sum I_U-m)}]/M_1
                             \le e^{-S/2+o(\sqrt S)}.              \tag{\hypertarget{eq11-14}{14}}
\] To see this, in \hyperlink{eq10-1}{X~(1)} the combined exponent of two field copies on one placement is \(\gamma_U+\gamma'_U-\beta\ge\beta/2\). The resulting effective edge field is \(O(L^C/n)\), so all edge corrections cost \(O(L^C)\). For the tag centering use \[
 z_U+z'_U-\big(1-e^\beta(1-z_U)(1-z'_U)\big)-\beta
                   =-\beta^2/2+\beta^2 d_Ud'_U+O(\beta^3 L^C).
\] Summing against \(q^Q\) gives \(-S/2\) plus the bilinear terms of (7) and \(O(R_3 L^C)\). Fully forced tags contribute \(-S-\beta\sum_{v\text{ in top classes}}(\omega_v+\omega'_v)+O(n\beta^2 L^C)\). The local linear and bilinear log moments cost at most \(O(n\beta^2 L^C)\) by the independent tilt calculation in §2; the off-diagonal term again costs \(o(1)\). Division by (4) and (2) give (14). Since \(\beta\sqrt m=\sqrt S\), Markov under the weighted single law on \(Y\ge z\) proves the truncation claim.

\hypertarget{ss11-6}{}\subsection{6. Positive moment, transfer, and all-sequence conclusion}\label{aux11-positive-moment-transfer-and-all-sequence-conclusion}

Let \(Z_0\) sum proper terms with weight (3) after (13), the common condition \(Y\ge z\), and the one-sided restrictions of \hyperlink{ss6-2}{VI~§2}. By (4), (11) and (14), \[
              \mathbb E Z_0/(P M_1)=1-\Phi(z)+o(1).
\] In the sparse pair upper bound we enlarge the integrand to the envelope \textbf{while retaining the actual common count event}. Equations (10) and (11) give a contribution at most \(1-\Phi(z)+o(1)\) to the second moment divided by \((P M_1)^2\); the two discarded upper tails were already \(o(1)\) without this count event.

In the middle and near ranges apply \hyperlink{ss6-5}{VI~§5} with the extra fixed log power allowed in §1. Fixing the first placement, keep its \textbf{uncut} weighted proper law and bound the second weight by (13). This is valid because the surviving pairs still satisfy \hyperlink{eq6-3}{VI~(3)} as a deterministic constraint. The middle contribution is negligible by its \(\exp(-\Omega(n/L^3))\) factor even after \(e^{O(S)}\). For the near range the normalized cost is at most \[
 \frac{\exp(-S/2-z\sqrt S+\kappa\sqrt S+O(L^C))}{P M_1}
       \le\exp\big[-(\epsilon/2-\kappa)\sqrt S+o(\sqrt S)\big]=o(1)
\] by (1). Consequently \[
            \mathbb E\big[(Z_0/(P M_1)-\mathbf1_{\{Y\ge z\}})^2\big]=o(1),
\] since the first sum already vanishes off this event, whose probability tends to \(1-\Phi(z)\). This is precisely \hyperlink{eq9-10}{IX~(10)}, and the uncut law satisfies the required absence comparison. Its repair gives \(\chi\le K_\mathcal A+(-z+2\epsilon)w_b\) except on probability \(o(1)\) on the event \(Y\ge z\).

In the coupling of \hyperlink{ss9-5}{IX~§5} the actual full count \(Y_b\) differs from this single fresh-residue statistic by \(o_{\mathbb P}(1)\). Hence we may replace the cutoff event by \(Y_b\ge z\) at an \(o(1)\) probability cost. Combining with \hyperlink{eq9-7}{IX~(7)} on \(Y_b\le z\), taking a finite grid of \(z\) on each fixed compact interval, and then using tightness and arbitrarily small \(\epsilon\) yields \[
                   \chi=K_\mathcal A-w_b Y_b+o_{\mathbb P}(w_b).
\] More explicitly, the grid need not use different coupled graphs: the chosen matching and the fresh conditional repair kernel depend only on the menu, not on \(K\) or \(z\), and the event comparisons are statements about the actual joint marginal of \(\chi\) and the counts.

By \hyperlink{eq9-4}{IX~(4)} and \hyperlink{eq9-9}{IX~(9)} it follows that \[
 \frac{\chi-K_n}{\sqrt{w_a^2+w_b^2}}\ \Longrightarrow\ N(0,1)
                      \qquad(1/3<\delta\le1/2).                     \tag{\hypertarget{eq11-15}{15}}
\] Indeed the two error terms are \(o_{\mathbb P}(w_a)\) and \(o_{\mathbb P}(w_b)\), each negligible on this scale. For \textbf{every} subsequence the two normalized deterministic coefficients admit a further subsequence converging to a unit vector, and either linear combination of the independent standard normal limits in IX is standard normal. No regularity of the ratio of the two amplitudes, particularly when \(\phi\to1/2\), is needed.

Combining (15) with \hyperlink{eq10-4}{X~(4)} and \go{8}{VIII} completes the argument in \hyperlink{ss4-5}{IV~§5}.

\clearpage
\hypertarget{part12}{}\setlength{\parskip}{.35em}\setlength{\abovedisplayskip}{11pt}\setlength{\belowdisplayskip}{11pt}\section{Counting intersections at the endpoints}\label{aux12-counting-intersections-at-a-peak}

Here is a bound sufficient for the endpoint argument in \hyperlink{ss8-6}{VIII~§6}. It avoids locating the largest term in a hypergeometric sum. Let \(N=\binom nb\), \(B=\binom b2\), \(\mu=N2^{-B}\). Assume \[
 R=\frac{b^2 2^{b/4}}{n+1-b}\le1,\qquad bn\le2^{3b/4-1/2},\qquad 1\le b\le n .
\] For labels \(S,T\) of size \(b\) write \(K(S,T)=2^{\binom{|S\cap T|}2}-1\). Then \[
 \frac{1}{N^2}\sum_{S,T}K(S,T)\ \le\ (b+1)(1/\mu+R^2).                \tag{\hypertarget{eq12-1}{1}}
\]

Fix \(S\). Among the \(N\) choices for \(T\), those meeting \(S\) in exactly \(j\) points number at most \[
 \binom bj\binom{n-b}{b-j}.
\] At \(j=0,1\) the cost is zero. For \(2\le j\le b/2\) this cardinality divided by \(N\) is at most \((b^2/(n+1-b))^j\), by allowing the last \(b-j\) points to be anywhere outside the specified \(j\) points. Multiplying by \(2^{\binom j2}\le(2^{b/4})^j\) costs at most \(R^2\) in total at that \(j\).

For \(j\ge b/2\) there are at most \((bn)^{b-j}\) choices. Since \[
 B-\binom j2=\frac{(b-j)(b+j-1)}2\ge(b-j)(3b/4-1/2),
\] the unnormalized cost at this \(j\) is at most \(2^B\). This includes the diagonal \(T=S\). Sum over \(j\) and average over \(S\). See \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Slice.lean}{Slice}, \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Geom.lean}{Geom} and \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Cross.lean}{Cross}.

\subsection{Endpoints and drift}\label{aux12-endpoints-and-drift}

On sequences with \(\phi\to0\) take \(b=a-1\) and with \(\phi\to1\) take \(b=a\). In both cases \(b/\log n\to2/\log2\) and \(\mu=n^{1+o(1)}\). For the first case use the exact ratio \[
 \mu_{a-1}=\mu_a\,a2^{a-1}/(n+1-a).
\] \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Shift.lean}{Shift} checks both choices with the original floor. Now \(R=n^{-1/2+o(1)}\), while the two sides of the second size condition have orders \(n^{1+o(1)}\) and \(n^{3/2+o(1)}\). In particular the right side of (1) is \(n^{-1+o(1)}\), as proved in \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Bill.lean}{Bill}.

For the \hyperlink{plantbound}{matching interval inequality}, let \(A\) be a set of graphs on which every positive-weight matching has at least \(m\) unused, unseen disjoint candidates, each of which can be inserted with weight ratio at least \(r\in(0,1]\). Write \(d=mr/(2N)\). For a log matching sum \(F\) and a deterministic interval \(I\) of length \(t\), \[
 \Pr(G\in A,\ F(G)\in I)^2
 \le ((t+1)/d)^2(b+1)(1/\mu+R^2).
\] If \(d=n^{o(1)}\) and \(t=n^{\gamma+o(1)}\) for any fixed \(\gamma<1/2\), this vanishes uniformly in the location. See \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Limit.lean}{Limit}. The hypotheses about available insertions and their prices refer to the actual matchings. The final passage to the chromatic number also needs the comparison with the root.

\subsection{How much ground can a matching cover?}\label{aux12-how-much-ground-can-a-matching-cover}

On these same sequences, fix \(\delta>0\) and put \(s=\lfloor\delta n/b\rfloor\). Marking a member of a matching of size \(j+1\) and deleting it maps injectively into matchings of size \(j\) together with a new \(b\)-set on the remaining \(n-jb\) vertices. Each matching of size \(s\) is available with probability \(2^{-sB}\) because its tests use disjoint edge sets. Also \[
 \binom{n-r}b\le\binom nb\exp(-rb/n)
\] by comparing the factors of the falling factorials. Consequently the expected number of available matchings of size \(s\) is at most \[
 \frac{\mu^s}{s!}\exp\{-b^2s(s-1)/(2n)\}.
\] In the log of this bound, division by \(s\log n\) gives an upper limit of at most \(-\delta/\log 2\). Indeed \(\log s/\log n\) and \(\log\mu/\log n\) both tend to one, while \(b(s-1)/n\to\delta\). By Markov's inequality such a matching is absent with high probability, ruling out every larger one by taking subsets. Choosing \(\delta\) slowly decreasing to zero gives a deterministic \(s\) with \(bs/n\to0\) such that with high probability \textbf{every} available matching has fewer than \(s\) labels. The argument uses no conditioning on a chosen matching.

See the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Match.lean}{mark-and-delete injection}, \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Mass.lean}{graph count}, \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/First.lean}{finite moment bound} and \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Rare.lean}{vanishing cutoff}.

\subsection{Unseen candidates}\label{aux12-unseen-candidates}

For the deterministic cutoff just obtained, put \(Q=\binom{n-bs}b\) and \(m=\lceil Q/2\rceil\). Comparing falling factorials gives \[
 \left(\frac{n-bs-b}{n}\right)^b\le Q/N\le1 .
\] Hence \(m/N=n^{o(1)}\). The expected visible count is \(N2^{-B}\), so even the weaker estimate \(2^{-B}\le2^{-b}\) suffices to make \(\Pr(Y\ge m)=o(1)\). Outside the two exceptional events, every visible matching leaves at least \(Q\) disjoint candidates and strictly fewer than \(m\) of these can already be visible. This verifies the availability condition simultaneously for every matching.

\href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Ball.lean}{Windows} now has only deterministic hypotheses on the weights. For any sequence of nonnegative packing weights with positive empty term and with \(w(M\cup\{e\})/w(M)\ge n^{-o(1)}\) for each positive-weight matching \(M\) of sublinear vertex coverage and each new disjoint label \(e\), every interval of length \(n^{\gamma+o(1)}\) for \(\gamma<1/2\) has vanishing probability under the original uniform graph log sum. No typical-graph hypothesis remains in this statement.

\clearpage
\hypertarget{part13}{}\section{Independent replacement by planting one label}\label{aux13-independent-replacement-by-planting-one-label}

This argument shortens the graph comparison in \hyperlink{ss3-1}{III~§1}. It gives the covariance itself as the price of a pair. For the unsmoothed logarithm it also gives a direction of comparison.

\subsection{Finite model}\label{aux13-finite-model}

Let \(T(X)\) be the set of present labels in a finite random environment, with marginal probabilities \(p_i\). Suppose that for each \(i\) there is a planting \(X^{(i)}\) coupled with \(X\) so that \[
  T(X)\subseteq T(X^{(i)}),\qquad
  \mathbb E[\mathbf1_{\{i\in T(X)\}}g(X)]=p_i\mathbb E[g(X^{(i)})].
\] The second identity, valid for all tests \(g\), is the usual size-bias identity. In the uniform simple graph plant an independent vertex set by erasing every edge inside it. All remaining edges retain their original law. Other available labels can only be added. Two labels can interact only when their tests share an edge.

Let \(J\) be the independent family of the same marginals. For a function \(f\) of the set of available labels let \(\Delta_i f(A)=f(A\cup\{i\})-f(A)\). For each distinct pair fix symmetric upper bounds \[
 \Delta_j\Delta_i f(A)\le d_{ij}
\] for backgrounds \(A\) missing both labels. We only need this when planting \(i\) can add \(j\). Then \[
 \mathbb E f(T)-\mathbb E f(J)
    \le \sum_{i<j}d_{ij}\operatorname{Cov}(\mathbf1_{i\in T},\mathbf1_{j\in T}).       \tag{\hypertarget{eq13-1}{1}}
\] If the bounds hold in absolute value, so does (1).

\textbf{Proof.} Keep a set \(S\) of other real labels. Write \(A=S\cap T(X)\) and \(A'=S\cap T(X^{(i)})\). Replacing \(i\) alone by an independent coin changes the mean, in the order real minus independent, by exactly \[
 p_i\mathbb E[\Delta_i f(A')-\Delta_i f(A)] .
\] This remains true after freezing any previously replaced coins. Insert the elements of \(A'\setminus A\) one by one. For each \(j\in S\) the price is its mixed difference bound times \[
 p_i\Pr(j\in A'\setminus A)
  =\Pr(i,j\in T)-p_i p_j .
\] Monotonicity of planting is what permits the subtraction. Sum in any fixed order of replacement. Each unordered pair is paid once.

\subsection{The matching logarithm}\label{aux13-the-matching-logarithm}

Write \(Z(A)=\sum_{M\subseteq A}w(M)\) for nonnegative weights, with \(w(\varnothing)>0\). Assume that no two distinct interacting labels can appear in a positive-weight family. This holds for vertex-disjoint packings of independent sets, even with different sizes and a cutoff on family size.

Let \(F=\log Z\). If the changes on adding \(i\), \(j\) and both are \(a,b,c\), then \[
 e^c=e^a+e^b-1,\qquad 0\le a+b-c\le ab.
\] The first equality counts each feasible family by which of the two labels it uses. For the upper bound use \(e^{(1-a)b}\le e^{e^{-a}b}\le 1-e^{-a}+e^{-a}e^b\) by convexity. The lower bound follows by multiplying the two nonnegative increments of \(Z/Z(A)\).

It follows that \(\mathbb E F(T)\le\mathbb E F(J)\) without any increment bound. If \(a\le D_i\), \(b\le D_j\) and a scalar test \(\psi\) has derivative bounded by \(K\) and Lipschitz with constant \(L\), then use \[
 d_{ij}=(K+L)D_iD_j
\] in the absolute form of (1) for \(\psi\circ F\). Indeed replacing \(c\) by \(a+b\) in the test costs at most \(Kab\). The remaining rectangular difference costs at most \(Lab\) by applying the derivative bound to \(x\mapsto\psi(x+a)-\psi(x)\).

For candidate vertex sets \(B_i\) and \(B_j\) the covariance is exactly \[
 p_i p_j \left(2^{\binom{|B_i\cap B_j|}{2}}-1\right),
 \qquad p_i=2^{-\binom{|B_i|}{2}} .
\] Thus the estimates of \hyperlink{ss3-2}{III~§2} apply directly. For the size-\(b\) and mixed families of III this controls a scalar statistic. The size-\(a\) family alone in \hyperlink{ss9-2}{IX~§2} is sparse enough for (1) to control all events uniformly.

\subsection{Formal results}\label{aux13-formal-results}

The Lean statements use sums over a finite uniform space, so both sides include the same factor equal to its cardinality. \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Palm.lean}{Palm} states the two hypotheses and proves the covariance identity. \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Path.lean}{Path}, \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Replace.lean}{Replace} and \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Compare.lean}{Compare} prove (1). \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Labels.lean}{Labels} supplies the actual graph model. \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Zigzag/Pay.lean}{Pay} proves the direction for \(F\) and the quantitative bound for smooth tests.

\clearpage
\hypertarget{part14}{}\section{The third-order hazard estimate in VII (5)}\label{audit-1.-the-third-order-hazard-estimate-in-vii-5}

All applications first fix a product law, possibly with deterministic odds tilts and certain edge coordinates fixed. Include the independent private tag coordinates. A monomial event \(A_i\) is the conjunction of ones on its support in this law (write absence bits for the graph). Adjacency means intersecting supports. Write \(p_i=\Pr(A_i)\).

Order the events. For event \(i\) let \(T\) be its preceding neighbors, \(U\) the remaining predecessors and \(D_U\) the avoidance of \(U\). Set \[
 a=\sum_{j\in T}p_j,\qquad b'=\sum_{j\in T}\Pr(A_j\mid A_i),\qquad
 u=\Pr(\cup_{j\in T}A_j\mid D_U),\quad
 v=\Pr(\cup_{j\in T}A_j\mid A_i,D_U).
\] The hazard is \(p_i(1-v)/(1-u)\) since \(A_i\) is independent of the joint list \(U\). In the base product measure \(0\le u\le a\), and \[
 a-u\le\sum_{\{j,k\}\subset T}\Pr(A_j A_k)
       +\sum_{j\in T,\ k\in U,\ k\sim j}\Pr(A_j A_k).
\] For the first sum apply Bonferroni and Harris separately on the product space, since intersections of hits are increasing and avoidance is decreasing. For a single \(j\), condition first on avoiding those members of \(U\) independent of its support, preserving its probability, and subtract the remaining hits by the union bound and Harris in the original product law; the denominator is at most one. This gives the second sum. The same inequalities for \(b'-v\) hold with all probabilities conditional \textbf{only on \(A_i\)}, which is a product law on the remaining coordinates because \(A_i\) fixes bits. We never assume the law conditional on \(D_U\) is product.

Multiply by \(p_i\). Every term in both errors is bounded by a connected triple probability: in the first law use positive association with \(A_i\), and in the second law use the definition of conditional probability. With \(a\le1/2\) the quotient error after \(1+u-v\) is at most \(2p_i(a^2+ab')\) in the hazard. Terms with different neighbor indices again cost connected triples; repeated indices cost a constant times \((\max p_i)\Delta_2\) in total. Finally the hazard is at most \(p_i\) by Harris, so passing from hazards to log avoidance costs \(O(\sum p_i^2)\). This proves precisely \hyperlink{eq7-5}{VII~(5)}. In the two-copy field calculation this argument is made for \textbf{fixed} field realizations, before their integration. When the entire exact label family has been revealed, V instead starts from the free product law and divides by the avoidance probability; \hyperlink{eq7-5}{VII~(5)} is not applied as a product identity on that conditioned space.

\clearpage
\hypertarget{part15}{}\section{The law of a chosen term during repair}\label{audit-2.-the-generalized-single-term-in-the-repair}

The following describes both \hyperlink{ss7-5}{VII~§5} and \hyperlink{ss9-6}{IX~§6}. Fix the actual largest-label menu and its hole set \(H\). Take iid uniforms, whose threshold-\(p\) bits form a fresh graph. The deterministic sequential repair map forces \(H\) absent. On the remaining pairs in order, given its own generated past, it uses the threshold \(p/(1-q\eta_e)\) from \hyperlink{ss7-5}{VII~§5}. This is the inverse-transform sampler for the \textbf{target conditional law} under unbiased uniforms. The future product probabilities entering \(\eta_e\) are the sampler's transition numbers; they are not computed under a weighted law or after conditioning on a count cutoff. Past histories of probability zero for the unbiased sampler also have probability zero under the absolutely continuous biases below.

Suppose the retained count is \(Z=\sum_\pi w_\pi\) with terms indexed also by the matching. Let \(w_\pi^+\ge w_\pi\) be the corresponding uncut term still supported on properness. \hyperlink{eq9-10}{IX~(10)} and the uncut first-mean bound imply, for every nonnegative damage functional \(D_\pi\), \[
 \mathbb E_{\rm chosen}D_\pi
 =\frac{\sum_\pi\mathbb E[w_\pi D_\pi]}{\mathbb E Z}
 \ \le\ \frac{\sum_\pi\mathbb E w_\pi^+}{\mathbb E Z}
            \mathbb E_{\rm uncut}D_\pi,\qquad
 \frac{\sum_\pi\mathbb E w_\pi^+}{\mathbb E Z}=O(1).
\] The retained graph marginal is \(o(1)\) in total variation from the fresh law conditional on the specified event, or the whole fresh law for VII. Conditional uniforms given the bits are unchanged by these biases. Thus any statement about successful repair with probability \(1-o(1)\) under that marginal transfers to the same sampler applied to the fresh input on the specified event. No independence of the selected term and the fresh graph is being asserted.

In an uncut term, an internal free pair \(e\) already has its fresh bit fixed absent. Its uniform on \([p,1]\) is independent of all other uniforms, since the term depends only on bits. Thus its addition probability given the previous generated positions is at most \(C\eta_e\). For each further candidate label \(U\) through \(e\), other required free absences in the \textbf{past} imply the corresponding fresh absences since thresholds only increase off \(H\). Their probability under the uncut term is bounded by \((1+o(1))q^{r_{\rm past}}\) for the \(r_{\rm past}\) pairs outside the partition. This uses the increasing reweighting of an odds-tilted product law at a fixed field and then its posterior mixture, with fields of size at most \(O(L^C/n)\); only \(O(L^2)\) pairs are tested. The future factor \(q^{r_{\rm future}}\) is an upper bound inside the sampler's \(\eta_e\), by Harris in its product completion, counting even just the future pairs outside the partition. The two factors are combined by conditional expectation, not by factoring an adaptively conditioned law. Summing over the possible damaged pair \(e\) gives the summand \[
       O(1)q^{\binom{|U|}2-|H[U]|}\,
                 R_\pi(U)2^{R_\pi(U)}
\] of \hyperlink{eq7-9}{VII~(9)}. Here \(R_\pi(U)\) is its internal pair count. Average this under the uncut placements, uniform for a given matching by symmetry. In XI the field need not be positive, but the odds-tilt comparison costs at most \(\exp(O(L^{C+2}/n))=1+o(1)\) on these tests. Thus the same argument applies to the count-cutoff construction as to the full-space one.
\clearpage
\phantomsection
\end{document}